\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Boltzmann's Ergodic Hypothesis Holds for Equal-Sized Hard Balls in Any Roomy Rectangular Box},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\T}{\mathbb{T}}

\newcommand{\RP}{\mathbb{RP}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cF}{\mathcal{F}}

\newcommand{\cK}{\mathcal{K}}

\newcommand{\cD}{\mathcal{D}}

\newcommand{\cE}{\mathcal{E}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\spn}{\operatorname{span}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\intr}{\operatorname{int}}

\newcommand{\proj}{\operatorname{proj}}

\newcommand{\SRt}{\widetilde{\mathcal{SR}}}

\title[Ergodicity of hard balls in rectangular boxes]{Boltzmann's Ergodic Hypothesis Holds for Equal-Sized Hard Balls in Any Roomy Rectangular Box}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25651131}{December 26, 2026, 08:40 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/QVVQK.VCQJS}{mathpreprints.org/QVVQK.VCQJS}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove ergodicity, under a geometric condition, for a gas of $N \ge 2$ hard balls of equal radius $r$ and arbitrary positive masses that move in a rectangular container of dimension $\nu \ge 2$ and collide elastically with each other and with the walls. Each axis of the container is either bounded by two hard walls or periodic, in any combination. We fix the energy, and on the periodic axes we also set the total momentum to zero and factor out common translations. The resulting flow is completely hyperbolic, ergodic, K-mixing and Bernoulli. The condition concerns every system obtained by keeping at least two of the balls and unfolding any subset of the wall axes into periodic ones, including the original system. Its configuration space must have nonempty connected interior, and at each boundary point the inward normals of all active contacts, with balls and with walls, must be positively independent, that is, no nontrivial nonnegative combination of them vanishes. When two balls touch in several ways around the periodic axes, each way counts as a separate contact. The condition holds in every roomy container, by which we mean that every side is longer than $2Nr$.

For hard walls our starting point is the theorem of Simányi (1999) for two balls of equal mass. A wall reverses one velocity coordinate, which destroys a conserved momentum but adds no dispersing curvature. We unfold the walls and follow the induction that Simányi and his collaborators developed for periodic containers. New ingredients are a signed-graph criterion for the sets of collisions that couple all degrees of freedom; finite Fourier tests for collision avoidance in the presence of center-of-mass drift; a proof that a singular flow-out cannot coincide with a set of exceptional neutral rank, for collision words that start in the first free flight after the singularity, by varying the impact times at fixed endpoint velocities; a divergence estimate that controls visits from the singular sections; and a recurrence argument with a fixed time step that excludes a hypersurface separating two ergodic components.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/QVVQK.VCQJS}{mathpreprints.org/QVVQK.VCQJS} and \href{https://github.com/david44hello/paper_hard_balls_rectangular_boxes/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-26, 08:40 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25651131}{doi:10.5281/zenodo.25651131} (latest \href{https://doi.org/10.5281/zenodo.25651130}{25651130}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hard_balls_rectangular_boxes/tree/v1}{GitHub v1}
\item \textbf{2026-12-26, 20:10 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25665141}{doi:10.5281/zenodo.25665141} (latest \href{https://doi.org/10.5281/zenodo.25651130}{25651130}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hard_balls_rectangular_boxes/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean~4 source: \url{https://github.com/david44hello/paper_hard_balls_rectangular_boxes/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and statement}\label{sec:intro}
The Boltzmann--Sinai ergodic hypothesis \cite{Sin1963} predicts ergodicity
for a gas of elastically colliding hard balls after the standard
reductions. Most of the work on it concerns balls on a flat torus.
In a container with hard walls, the reversal of one velocity coordinate at
a wall costs the system a momentum integral but contributes no
dispersing curvature. We prove the hypothesis for $N\ge2$ balls of equal
radius and arbitrary positive masses in rectangular containers of dimension
at least two, under the geometric Hypothesis~(H) stated below.
\begin{enumerate}[label=(\alph*)]
\item Under (H) we establish the Boltzmann--Sinai hypothesis for all $N\ge2$ and all
mixtures of periodic and hard-wall axes. The geometric range includes
every rectangle with sides longer than $2Nr$.
\item For the unfolded collision words we exclude coincidence of
a past singularity with an exceptional neutral rank of a forward
prefix starting on the very first free flight after the event. The proof works directly on a regular chart, also when
the relevant rank minors have multiple zeros.
\item We show how to test avoidance using finitely many translation
characters despite the possible monodromy of a lifted center of mass.
\end{enumerate}

For the periodic problem the program runs from
\cite{Sin1970,SCh1987,KSSz1989,KSSz1990I,KSSz1990II,KSSz1991,KSSz1992}
through \cite{Sim1992I,Sim1992II,SSz1999,SSz2000,Sim2002,Sim2003,Sim2004}
to the conditional ergodicity and non-coincidence results
\cite{Sim2009,Sim2013}. Our induction and treatment of singular
orbits follow that program. For hard walls the starting point is
Sim\'anyi's two-ball theorem \cite{Sim1999}. Its standard model has
unit masses, unit box \emph{center} intervals, walls at $-r,1+r$,
unit periods and $0<r<1/4$. A separate remark after that theorem says that
the proof carries over to unequal side lengths, masses and radii. We use the unfolding
and avoidance ideas of that paper and derive the equal-radius
reduction for the stated lengths and masses here. In our coordinates the physical lengths include
the two wall clearances.

\paragraph{What is taken from earlier work, and what is new.}
The unfolding of the walls and the strategy for excluding balls that avoid each other come from the two-ball paper \cite{Sim1999}. The plan of the induction, the treatment of singular orbits and the use of a thin layer beside a separating hypersurface follow \cite{Sim2009} and the papers on periodic containers cited above; an early case of cylindric billiards is \cite{Sz1994}. The comparison between the velocities reached by physical trajectories and those reached by a free choice of the reflections, which we use in Section~\ref{sec:ansatz}, has a predecessor in \cite[Lemma~3.16 and Key Lemma~3.17]{Sim2002}. That only finitely many collisions occur in bounded time goes back to \cite{Vas1979,Gal1981}; we use the uniform bounds of \cite{BFK1998}. We also use the regularity and local ergodicity theory of \cite{SCh1987,BChSzT2002}, the expansion of flow-invariant hypersurfaces in \cite{ChSim2006}, and the passage to the Bernoulli property in \cite{CH1996,OW1998,Orn1970}.

New are the following parts. Theorem~\ref{thm:onsp} decides by a signed graph which sets of collisions couple all degrees of freedom. Section~\ref{sec:induction} treats clusters with drifting centers of mass, for arbitrary masses, by reversing the internal velocities at fixed drift and testing finitely many Fourier modes. Section~\ref{sec:coercivity} gives a positive lower bound on the largest collision relative speed in any segment whose collision graph is connected and unbalanced on every wall axis. In Section~\ref{sec:ansatz}, Proposition~\ref{prop:multi-bounce} shows that a singular flow-out does not coincide with a set of exceptional neutral rank; the proof varies the impact times at fixed endpoint velocities. It applies to collision words that start in the first free flight after the singularity, and we claim nothing for other words. Lemmas~\ref{lem:stable-div} and~\ref{lem:cut-flux} control the visits of trajectories that start on a singular section. In Section~\ref{sec:mainlemma}, returns sampled at a fixed time step exclude a hypersurface that separates two ergodic components. The global transverseness assumed in part of \cite{Sim2002} fails in the presence of walls (Remark~\ref{rem:no-transverseness}), and we do not use it.

We make no statement about unequal radii, about containers that violate Hypothesis~(H), or about rates of mixing.

\subsection{Model definition, standing hypothesis~(H), and main theorem}
Fix integers $\nu \ge 2$, $N \ge 2$, and $0 \le k \le \nu$, arbitrary positive masses $m_1, \dots, m_N > 0$, a common ball radius $r > 0$, and side lengths $L_1, \dots, L_\nu > 0$ with $L_s > 2r$ for $1 \le s \le k$. Consider the mixed container
\begin{equation}\label{eq:container}
  C = C(L_1, \dots, L_\nu; k) := [0, L_1] \times \dots \times [0, L_k] \times \prod_{s=k+1}^{\nu} (\R / L_s \Z).
\end{equation}
For each box axis $s \in \{1, \dots, k\}$, the ball centers lie in $[r, L_s - r]$; translating by $-r$, we set
\[
  a_s := L_s - 2r > 0 \qquad (s = 1, \dots, k),
\]
so each ball center $q_i = (q_i^{(1)}, \dots, q_i^{(\nu)})$ lies in $\widetilde{C} := \prod_{s=1}^k [0, a_s] \times \prod_{s=k+1}^\nu (\R/L_s\Z)$ subject to $\dist_{\widetilde{C}}(q_i, q_j) \ge 2r$ for all $1 \le i < j \le N$. Denote the periodic axes by $\bar{A} := \{k+1, \dots, \nu\}$ and total mass by $M_{\mathrm{tot}} := \sum_{i=1}^N m_i$. We reduce only the trivial integrals of motion:
\begin{enumerate}[label=(\arabic*)]
  \item total kinetic energy $E := \frac{1}{2}\sum_{i=1}^N m_i \|v_i\|^2 = \frac{1}{2}$;
  \item total periodic momentum $\sum_{i=1}^N m_i v_i^{(s)} = 0$ for every $s \in \bar{A}$;
  \item periodic center of mass, by quotienting the periodic coordinates $(\prod_{s=k+1}^\nu (\R/L_s\Z))^N$ by the diagonal translation action $(q_1^{(s)}, \dots, q_N^{(s)}) \mapsto (q_1^{(s)} + c^{(s)}, \dots, q_N^{(s)} + c^{(s)})$ of $\T^{\nu-k}_{\mathrm{diag}}$ on $\bar{A}$ (leaving the periodic torus compact for arbitrary positive masses, including irrational mass ratios).
\end{enumerate}
The resulting reduced configuration space $Q = Q(N, k; L, m, r)$ has spatial dimension
\[
  d := N\nu - (\nu - k) = (N-1)\nu + k,
\]
with common tangent space
\[
  \cZ := \Bigl\{ w = (w_1, \dots, w_N) \in (\R^\nu)^N : \sum_{i=1}^N m_i w_i^{(s)} = 0 \ \forall\, s \in \bar{A} \Bigr\} \cong \R^d,
\]
equipped with the mass inner product $\langle u, v \rangle := \sum_{i=1}^N m_i \langle u_i, v_i \rangle_{\R^\nu}$. The model uses pairwise center-distance exclusion only, including
for short periods, without imposing a separate self-image constraint.
Whenever we use normalized volume, the interior is nonempty. At regular
collisions identify the incoming and outgoing representatives by the
reflection law, using one-sided charts for differentials. The flow is
defined modulo null sets. At singularities we discuss specified
branches separately. With this convention the fixed-speed phase space $M = Q \times S^{d-1}$ ($\dim M = 2d-1$) carries the elastic billiard flow $\{S^t\}_{t \in \R}$ and normalized Liouville measure $\mu$.

In our double induction on $(N, k)$, restricting to a proper ball cluster $V \subsetneq \{1,\dots,N\}$ ($|V| \ge 2$) reduces $N$, while unfolding a box axis $s \in \{1,\dots,k\}$ replaces $[0, L_s]$ by a periodic circle of circumference $L'_s := 2a_s = 2(L_s - 2r)$ and reduces $k$. We therefore define the finite \emph{inductive family} $\cF(N, k; L, m, r)$ to consist of all reduced hard-ball systems $(V, S)$ indexed by $V \subseteq \{1,\dots,N\}$ ($|V| \ge 2$) and $S \subseteq \{1,\dots,k\}$, with masses $\{m_i\}_{i \in V}$, radius $r$, box axes $\{1,\dots,k\} \setminus S$ of widths $L_s$, and periodic axes $S \cup \bar{A}$ of circumferences $2(L_s - 2r)$ ($s \in S$) and $L_s$ ($s \in \bar{A}$).

\begin{definition}[Standing Geometric Hypothesis (H)]
A configuration space $Q'$ is \emph{non-degenerate (cusp-free)} in the sense of Burago--Ferleger--Kononenko~\cite{BFK1998} and B\'alint--Chernov--Sz\'asz--T\'oth~\cite{BChSzT2002} if at every boundary point $q \in \partial Q'$, the inward unit normals of all active local smooth constraints at $q$ (including walls and
counting distinct minimizing lattice lifts of the same pair separately) are positively independent (no nontrivial nonnegative linear combination vanishes). We say the parameters $(N, k; L, m, r)$ satisfy \emph{Hypothesis~(H)} if every model in the finite inductive family $\cF(N, k; L, m, r)$ has a non-degenerate (cusp-free) configuration space $Q'$ and a nonempty connected interior $\intr(Q')$.
\end{definition}

A flow is called completely hyperbolic if at almost every phase point all
Lyapunov exponents except the one in the flow direction are nonzero.

\begin{theorem}[Hard balls in rectangular containers]\label{thm:main}
Let $\nu \ge 2$, $N \ge 2$, and $0 \le k \le \nu$. Let $m_1, \dots, m_N > 0$ be arbitrary positive masses, $r > 0$ a common ball radius, and $L_1, \dots, L_\nu > 0$ side lengths (with $L_s > 2r$ for $1 \le s \le k$) satisfying Hypothesis~(H). Then the reduced hard-ball billiard flow $(M, \{S^t\}_{t \in \R}, \mu)$ in the container $C = [0, L_1] \times \dots \times [0, L_k] \times \prod_{s=k+1}^\nu (\R/L_s\Z)$ is completely hyperbolic, ergodic, $K$-mixing, and Bernoulli.
\end{theorem}

\begin{proposition}[Explicit Unconditional Criterion for Hypothesis~(H)]
\label{prop:H-criterion}
If $L_s > 2Nr$ for every $s \in \{1, \dots, \nu\}$, then Hypothesis~(H) holds unconditionally for the entire inductive family $\cF(N, k; L, m, r)$.
\end{proposition}

\begin{remark}[Scope of the geometry]\label{rem:cusps}
At width $2mr$ a row of $m$ balls between the opposite walls can
carry a nonzero nonnegative stress if the remaining balls fit.
Even a width of $5r$ leads after unfolding to a circle of length
$6r$, on which three balls can form a closed contact chain.
The family condition tests these periodic reductions as well.
Unequal radii would give distinct reflection periods on the same
axis, which need not be commensurable. The common folding
argument below uses equal radii.
\end{remark}

The signed graph and the induction appear in
Sections~\ref{sec:onsp} and~\ref{sec:induction}. Section~\ref{sec:coercivity}
gives independent velocity and curvature estimates.
Section~\ref{sec:ansatz} treats the Chernov--Sinai Ansatz.
Section~\ref{sec:mainlemma} excludes a wall between components
and completes the induction.

\section{Exact Multi-Sheet Unfolding, Connectedness, and Non-Degeneracy}
\label{sec:unfolding}

For each box axis $s \in \{1, \dots, k\}$, define the $2a_s$-periodic rooftop folding map $\varphi_s : \R/(2a_s\Z) \to [0, a_s]$ and flat circle distance $d_s$ by
\[
  \varphi_s(x) := \dist(x, 2a_s\Z) = \min_{n \in \Z} |x - 2n a_s|, \qquad d_s(x, y) := \min_{n \in \Z} |x - y - 2n a_s|.
\]

\begin{lemma}[Exact Multi-Sheet Non-Intrusion Identity]
\label{lem:non-intrusion}
For every $a_s > 0$ and all $x, y \in \R$,
\begin{equation}\label{eq:non-intrusion}
  |\varphi_s(x) - \varphi_s(y)| = \min_{\eps \in \{+1, -1\},\; n \in \Z} |x - \eps y - 2n a_s| = \min\bigl(d_s(x, y),\, d_s(x, -y)\bigr).
\end{equation}
In particular, for all $x, y \in [0, a_s]$ and all $n \in \Z$, $|x - y + 2na_s| \ge |x - y|$ and $|x + y + 2na_s| \ge |x - y|$.
\end{lemma}

\begin{proof}
Write $x = 2n_1 a_s + \sigma_1 u$ and $y = 2n_2 a_s + \sigma_2 v$ with $n_1, n_2 \in \Z$, $\sigma_1, \sigma_2 \in \{\pm 1\}$, and $u = \varphi_s(x), v = \varphi_s(y) \in [0, a_s]$. Setting $\eps := \sigma_1 \sigma_2$ and $n := n_1 - \eps n_2$ gives $|x - \eps y - 2n a_s| = |\sigma_1 u - \sigma_1 v| = |u - v| = |\varphi_s(x) - \varphi_s(y)|$, proving~$\ge$. Conversely, since $\varphi_s$ is $2a_s$-periodic, even, and $1$-Lipschitz on $\R$, $|\varphi_s(x) - \varphi_s(y)| = |\varphi_s(x) - \varphi_s(\eps y + 2na_s)| \le |x - \eps y - 2n a_s|$ for every $\eps \in \{\pm 1\}$ and $n \in \Z$, proving~$\le$. The specialization to $x, y \in [0, a_s]$ follows immediately from $\varphi_s|_{[0,a_s]} = \id$.
\end{proof}

\begin{corollary}[Unfolded Configuration Space as an Exact Cylindric Billiard]
\label{cor:unfolded-Q}
Define the $d$-dimensional flat torus
\[
  \widetilde{\T} := \Bigl(\prod_{s=1}^k (\R/2a_s\Z)\Bigr)^N \times \bigl((\T^{\nu-k})^N / \T^{\nu-k}_{\mathrm{diag}}\bigr)
\]
with canonical generically $2^{Nk}$-to-$1$ folding map $\Phi : \widetilde{\T} \to (\prod_{s=1}^k [0, a_s])^N \times ((\T^{\nu-k})^N / \T^{\nu-k}_{\mathrm{diag}})$ applying $\varphi_s$ on each box coordinate $s \le k$ and $\id$ on $s > k$. For each pair $1 \le i < j \le N$ and parity vector $\eps = (\eps_1, \dots, \eps_k) \in \{\pm 1\}^k$ (extended by $\eps_s := +1$ for $s > k$), define the open spherical cylinder
\[
  C_{i,j,\eps} := \biggl\{ q \in \widetilde{\T} : \sum_{s=1}^k d_s(q_i^{(s)}, \eps_s q_j^{(s)})^2 + \sum_{s=k+1}^\nu \dist_{\R/L_s\Z}(q_i^{(s)}, q_j^{(s)})^2 < (2r)^2 \biggr\}.
\]
Then the preimage $\widetilde{Q} := \Phi^{-1}(Q) \subset \widetilde{\T}$ satisfies the exact equality
\[
  \widetilde{Q} = \widetilde{\T} \setminus \bigcup_{1 \le i < j \le N} \bigcup_{\eps \in \{\pm 1\}^k} C_{i,j,\eps}
\]
for arbitrary $a_s > 0$ (with no small-radius restriction $a_s > 2r$).
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:non-intrusion},
\[
  \dist_{\widetilde{C}}(\Phi(q)_i, \Phi(q)_j)^2 = \min_{\eps \in \{\pm 1\}^k} \biggl(\sum_{s=1}^k d_s(q_i^{(s)}, \eps_s q_j^{(s)})^2 + \sum_{s=k+1}^\nu \dist_{\R/L_s\Z}(q_i^{(s)}, q_j^{(s)})^2\biggr),
\]
so that the physical distance constraint is equivalent to avoidance
of all parities. In the universal cover each label gives spherical
cylinders of mass-metric radius $2r\sqrt{m_im_j/(m_i+m_j)}$.
For box coordinates represented in $[0,2a_s)$ the sum or difference
has absolute value at most $4a_s$, so only shifts
$|n_s|\le 2+\lceil r/a_s\rceil$ need be checked. For original
periodic coordinates take representatives in $[0,L_s)$ before
the diagonal quotient, giving $|n_s|\le1+\lceil2r/L_s\rceil$.
\end{proof}

\begin{lemma}[Connectedness of $\intr(\widetilde{Q})$ Without Small-Radius Restriction]
\label{lem:connectedness}
For the parameters above with $\intr(Q)\ne\emptyset$,
$\intr(\widetilde Q)$ is connected if and only if $\intr(Q)$ is.
\end{lemma}

\begin{proof}
($\Rightarrow$) Lift two interior points to the unfolded interior,
join them by a path there and fold the path back. There is uniform
positive pair clearance along this compact path. Push each folded
box coordinate slightly inward by a common affine contraction toward
its midpoint. The clearance persists and the short endpoint motions
stay in the physical interior.

($\Leftarrow$) Assume $\intr(Q)$ is nonempty and connected. The folding map $\Phi$ is the quotient by the finite reflection group $G_{\mathrm{deck}} = (\Z/2\Z)^{Nk}$ generated by the single-ball single-wall reflections $\tau_{i,s} : q_i^{(s)} \mapsto -q_i^{(s)} \pmod{2a_s}$ ($1 \le i \le N$, $1 \le s \le k$), fixing the wall hyperplanes $W_{i,s}^{(0)} := \{q_i^{(s)} \equiv 0 \pmod{2a_s}\}$. Fix any $q \in \intr(Q)$ and any box axis $s \in \{1, \dots, k\}$. After an arbitrarily small perturbation in $\intr(Q)$, $u := \min_{1 \le j \le N} q_j^{(s)}$ is attained at a unique index $i_0$. Rigidly translating all $N$ balls by $-u e_s$ yields $q' \in \overline{\intr(Q)}$ with $(q'_{i_0})^{(s)} = 0$, $(q'_j)^{(s)} \in (0, a_s)$ for $j \neq i_0$, and all pairwise distances $> 2r$. Since all balls have the same radius $r$ and diagonal translations commute with $S_N$ (so $(\T^{\nu-k})^N/\T^{\nu-k}_{\mathrm{diag}}$ is $S_N$-invariant for arbitrary masses), swapping labels $i \leftrightarrow i_0$ on $q'$ gives $q'' \in \overline{\intr(Q)}$ with a lift $\tilde{q}'' \in \intr(\widetilde{Q}) \cap W_{i,s}^{(0)}$ avoiding all other wall hyperplanes and all closed cylinders $\overline{C_{a,b,\eps}}$. For every $\gamma \in G_{\mathrm{deck}}$, a small ball $B_\rho(\gamma(\tilde{q}'')) \subset \intr(\widetilde{Q})$ bridges the open chambers $\gamma(\intr(Q))$ and $(\gamma\tau_{i,s})(\intr(Q))$. Since $\{\tau_{i,s}\}$ generates $G_{\mathrm{deck}}$ and $\bigsqcup_{\gamma \in G_{\mathrm{deck}}} \gamma(\intr(Q))$ is dense in $\intr(\widetilde{Q})$, $\intr(\widetilde{Q})$ is connected.
\end{proof}

\begin{proposition}[Isometric Factor, Singularity Classification, and BFK Finiteness]
\label{prop:isometry-bfk}
Let $\widetilde{M} := \widetilde{Q} \times S^{d-1}$ with billiard flow $\{\widetilde{S}^t\}_{t \in \R}$ and normalized Liouville measure $\tilde{\mu}$.
\begin{enumerate}[label=(\arabic*)]
  \item Folding positions and applying the corresponding signs to
  velocities gives an almost everywhere $2^{Nk}$-to-one
  measure-preserving factor map $\pi$ to the physical billiard.
  It is locally isometric off the folds and collisions. An isolated
  wall hit unfolds to free flight. A simultaneous contact of one
  ball with a wall and a second ball gives a double-cylinder corner
  on the stratum where precisely those two lifted contacts occur
  with independent normals. Multiple or dependent contacts must be
  treated on their own strata.
  \item Under Hypothesis~(H), every boundary point of $Q$ (and hence of $\widetilde{Q}$) is non-degenerate in the sense of~\cite{BFK1998}: there exist uniform constants $N_0 \in \N$ and $\eps_0 > 0$ such that among any $N_0$ consecutive collisions on any non-singular trajectory in $\widetilde{Q}$, at least two consecutive collisions are separated in time by at least $\eps_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Off the folds the formulas are Euclidean isometries in the mass
metric, with constant generic multiplicity. At a wall, the change of
sheet implements the reflection law. A collision away from the folds
is carried to the corresponding physical reflection by conjugation.
This proves the factor assertion on the full-measure regular domain.

To check positive independence upstairs, select one incident sheet
and use its signs as coordinates. Each active pair constraint is a
minimizer in Lemma~\ref{lem:non-intrusion}. Off the folds its gradient
is the physical one in these coordinates. At a fold a second minimizing
choice can reverse the corresponding gradient component of the ball
at the wall. The original component points towards the wall or is
zero, so the change adds a nonnegative multiple of the inward wall
normal. If both coordinates are on folds, at the same wall the
component is zero and at opposite walls the same sign check applies
to each separately. Periodic ties correspond to the active physical
lifts. Thus a nonzero nonnegative dependence upstairs would yield one
among pair and wall normals downstairs. This argument uses unnormalized
gradients, so rescaling to the mass metric does not change the test.

For clarity, positive independence gives the metric intersection
estimate used for the collision bound. In a local Euclidean lift
separate zero strictly from the convex hull of the active inward
unit normals. The opposite direction moves into every active
obstacle with signed-distance derivatives bounded above by a
negative constant on a smaller chart. Thus for any subcollection,
moving in that direction by at most a fixed multiple of the
largest distance to the individual closed obstacles reaches their
intersection. Shrink the chart so the whole short segment stays
in the original neighborhood and no other obstacles enter.
The local estimates are uniform by a finite cover, with only
finitely many lifts in each chart. Apply the uniform collision
bound of Burago--Ferleger--Kononenko \cite{BFK1998} (Theorem~2
and Corollary~2.1 of their 1997 preprint)
in the physical domain. For the transfer, a finite regular unfolded
segment can be perturbed to avoid simultaneous wall events and contacts
on folds, by the finite regular charts and codimension of the extra
incidences. All its transverse impacts persist. The perturbed physical
segment has at least as many hits. Taking the length of the tested
interval strictly below the physical bound's time scale transfers
the bound also to the original segment, allowing endpoint perturbations.
\end{proof}

\paragraph{Multiple contacts.}
We record the dimension check used in the singularity arguments.
Any three distinct simultaneous active lifts impose at least three
position conditions, except possibly on strata already of that
codimension. Indeed for a fixed pair the absolute entries of the
contact gradients agree coordinatewise by minimization after folding.
Distinct gradients are not opposite by (H). A third sign pattern
cannot be a new linear combination $a u+b v$ of two independent
ones, since nonzero coordinates of agreement and disagreement force
$|a+b|=|a-b|=1$. Identical gradients from distinct labels require
both centers on the same fold in a changed axis. These two coordinate
conditions and the remaining radius equation have codimension at
least three. For two contacts of one pair and another pair use the
extra vertex. For three different pairs a dependence requires a
triangle with collinear contact vectors at each vertex. Agreement
at a vertex would put the other two folded centers at the same
point. Opposite directions at all three vertices give a positive
dependence. Here one may test covectors before the common periodic
quotient since they annihilate its kernel. A tangency adds a velocity
condition to a double contact. On a single contact zero relative
velocity imposes at least two velocity conditions. Thus the remaining
non-simple incidences have phase codimension at least three before
adding a flight time.

\begin{proof}[Proof of Proposition~\ref{prop:H-criterion}]
Assume $L_s > 2Nr$ for all $1 \le s \le \nu$.
\begin{enumerate}[label=\textbf{Step \arabic*.}, leftmargin=*]
  \item \emph{Closure under unfolding and ball-subsetting:} For any box axis $s \le k$ and $N \ge 2$,
  \[
    L'_s = 2(L_s - 2r) > 2(2Nr - 2r) = 4(N-1)r = \bigl(2N + 2(N-2)\bigr)r \ge 2Nr \ge 2N'r
  \]
  for every $2 \le N' \le N$, and $L_s > 2Nr \ge 2N'r$ for $s > k$. Thus every model $(V, S) \in \cF(N,k)$ with $|V| = N'$ satisfies $L''_s > 2N'r$ in every coordinate~$s$.

  \item \emph{Global non-degeneracy (zero cusps):} Fix any $q \in \partial Q'$ and any connected component $H \subseteq \{1,\dots,N'\}$ of the ball-ball contact graph $\{\{i,j\} : d(q_i, q_j) = 2r\}$. Any two balls in $H$ are joined by at most $|H| - 1 \le N' - 1$ edges of length $2r$, so the diameter of $H$ in each coordinate $s$ is at most $2(N'-1)r < L''_s - 2r$. Lift all contact edges consistently to $\R^\nu$ by starting on a spanning tree. Every simple cycle has length at most $2N'r$, shorter than each period, hence has zero winding. Thus the lifted contact vectors agree also off the tree. Moreover, in each box axis $s \le k'$, $H$ touches at most one of the two opposite walls $\{q^{(s)} = 0\}$ and $\{q^{(s)} = a''_s\}$ (with unique inward normal sign $\sigma_s \in \{\pm 1\}$). Suppose nonnegative multipliers $\lambda_{ij} \ge 0$ ($\{i,j\} \in E(H)$) and $\mu_{i,s} \ge 0$ satisfy the static balance equations
  \[
    \sum_{j \sim i} \lambda_{ij}\frac{q_i - q_j}{2r} + \sum_{s \text{ touched by } i} \mu_{i,s}\sigma_s e_s = 0 \qquad (\forall\, i \in H).
  \]
  Summing over $i \in H$ cancels all internal terms $\lambda_{ij}(q_i - q_j)$ in pairs, leaving
  \[
    \sum_{s \le k'} \sigma_s\biggl(\sum_{i \in H} \mu_{i,s}\biggr) e_s = 0,
  \]
  which forces $\mu_{i,s} = 0$ for all $(i,s)$. Taking the Euclidean inner product of the remaining equation with the lifted position $q_i \in \R^\nu$ and summing over $i \in H$ gives
  \[
    0 = \frac{1}{2r}\sum_{\{i,j\} \in E(H)} \lambda_{ij}\|q_i - q_j\|^2 = 2r \sum_{\{i,j\} \in E(H)} \lambda_{ij},
  \]
  forcing $\lambda_{ij} = 0$ for all $\{i,j\} \in E(H)$. Thus $Q'$ is globally cusp-free.

  \item \emph{Nonempty connected interior.} Work before the periodic
  quotient. Choose a row along axis one with equally spaced slots,
  strictly more than $2r$ apart. For a box axis take the endpoints
  $\eta,a_1''-\eta$ with $\eta>0$ sufficiently small. For a periodic
  axis divide the circle into $N'$ equal arcs. These rows with all
  transverse coordinates equal and interior are admissible.

  Perturb any given interior configuration to have distinct first
  coordinates. Sort them, cutting the periodic circle in any gap,
  and interpolate linearly in this order to the slots. In the periodic
  case use lifts in one period and interpolate both complementary
  arcs of each pair. Each gap or arc is either nondecreasing or stays
  strictly above $2r$, since its final length exceeds $2r$. Thus
  the pair distances remain admissible. Rotate a periodic row to a
  common origin. Align all transverse coordinates at chosen interior
  values, using values close to zero on box axes. To swap neighbors
  lift one along axis two by $2r+\eps'$ and exchange the first
  coordinates along the intervening slot interval, then move it back.
  For a box axis the chosen start and $\eps'>0$ are small enough to
  stay below $a_2''>2r$. For a periodic axis choose
  $0<\eps'<L_2''-4r$, so both arcs exceed $2r$. All other centers
  stay at first-coordinate distance greater than $2r$ from that
  interval. Adjacent swaps give every labeling. Project these paths
  to the quotient.
\end{enumerate}
\end{proof}

\begin{lemma}[Exposed cylinders]\label{lem:forbidden-open}
Under (H), each label $e=(i,j,\eps)$ has a regular relatively open contact
patch in $\partial\widetilde Q$ away from all folds and all other lifted
contacts. Its unit normals range over an open part of the unit sphere of
$L_e$ defined below. Deleting that label therefore admits an open ball of
positions strictly inside the deleted scatterer and outside the closures
of all retained scatterers.
\end{lemma}
\begin{proof}
Start at a physical interior configuration, before dividing by periodic
translations. Keeping the other centers fixed, move the first along a
straight segment toward a point very close to the second. Use lifts in
periodic coordinates and keep the endpoints strictly between the walls.
The segment ends inside an excluded ball. A generic endpoint gives a
transverse first contact with just one sphere. Indeed, in the bounded
region traversed there are only finitely many relevant copies, with
distinct centers. Directions to pairwise sphere intersections and
tangent directions have zero spherical measure. Small changes of the
contact point on the sphere retain strict clearance from every other
sphere. In the positive box chamber each reflected alternative in a
changed coordinate has strictly larger distance by
Lemma~\ref{lem:non-intrusion}, since both coordinates are strictly
between the folds. Thus this is a regular unfolded contact as well.

Permuting labels preserves the set of allowed positions, also after
the diagonal quotient, since the radii agree. Reflecting individual
box coordinates on their doubled circles realizes any prescribed
parity. The mass metric converts the Euclidean relative normal into
the corresponding linear combination of the orthogonal generators
$u_e^{(s)}$ below, all of the same norm. This proves the assertion
on normals. Moving slightly into the excluded side proves the last
assertion.
\end{proof}

\section{ONSP Characterization and Hyperbolicity Without Global Transverseness}
\label{sec:onsp}

For each unfolded cylinder $C_{i,j,\eps}$ ($1 \le i < j \le N$, $\eps \in \{\pm 1\}^k$, $\eps_s = +1$ for $s > k$), the normal subspace $L_{i,j,\eps} \subset \cZ$ with respect to the mass inner product $\langle u, v \rangle = \sum_{a=1}^N m_a \langle u_a, v_a \rangle_{\R^\nu}$ is
\[
  L_{i,j,\eps} = \spn\bigl\{ u_{i,j,\eps}^{(1)}, \dots, u_{i,j,\eps}^{(\nu)} \bigr\}, \qquad u_{i,j,\eps}^{(s)} := \frac{1}{m_i} e_{i,s} - \frac{\eps_s}{m_j} e_{j,s} \in \cZ,
\]
with orthogonal complement (cylinder generator) $A_{i,j,\eps} = L_{i,j,\eps}^\perp = \{ w \in \cZ : w_i^{(s)} = \eps_s w_j^{(s)}\ \forall\, s \}$. Note $\dim L_{i,j,\eps} = \nu \ge 2$.

Given a finite set $T$ of unfolded collision symbols $e = (i, j, \eps)$, let $G(T)$ be the underlying undirected multigraph on $V = \{1,\dots,N\}$. For each box axis $s \in \{1,\dots,k\}$, the signed multigraph $(G(T), \eps_s)$ is \emph{parity-balanced} if there exist vertex signs $\sigma_1, \dots, \sigma_N \in \{\pm 1\}$ with $\eps_s(e) = \sigma_i \sigma_j$ for all $e = (i,j,\eps) \in T$ (equivalently, every closed cycle has product of $\eps_s$-signs $+1$), and \emph{parity-unbalanced} otherwise (contains an odd-parity cycle, possibly a $2$-cycle of parallel edges with opposite signs).

\begin{theorem}[Exact Spanning and ONSP Characterization in Rectangular Boxes]
\label{thm:onsp}
Let $\nu \ge 2$, $0 \le k \le \nu$, and $m_1, \dots, m_N > 0$ be arbitrary positive masses. Let $T$ be a finite set of unfolded collision symbols.
\begin{enumerate}[label=(\arabic*)]
  \item \emph{(Exact ONSP for $N \ge 3$):} For $N \ge 3$, $\{L_e : e \in T\}$ satisfies the Orthogonal Non-Splitting Property (ONSP) in $\cZ$---that is, there is no nontrivial orthogonal splitting $\cZ = B_1 \oplus B_2$ with every $L_e \subset B_1$ or $L_e \subset B_2$---if and only if $G(T)$ is connected and $(G(T), \eps_s)$ is parity-unbalanced for every box axis $s \in \{1,\dots,k\}$.
  \item \emph{(Exact classification for $N = 2$):} For $N = 2$, $\spn_{e \in T} L_e = \cZ$ iff $(G(T), \eps_s)$ is parity-unbalanced in every box axis $s \in \{1,\dots,k\}$ (and $T \neq \emptyset$ if $k < \nu$). When $\spn_{e \in T} L_e = \cZ$, $\{L_e : e \in T\}$ fails ONSP if and only if simultaneously $k = \nu$, $m_1 = m_2$, and all parities in $T$ lie in a single antipodal pair $\{\eps_0, -\eps_0\} \subset \{\pm 1\}^\nu$ (the phenomenon of \cite[Lemma~4.21]{Sim1999}).
\end{enumerate}
\end{theorem}

\begin{proof}
First observe that if $e = (i, j, \eps)$ and $e' = (i', j', \eps')$ share a unique vertex $\{i,j\} \cap \{i',j'\} = \{a\}$, then for every $s \in \{1,\dots,\nu\}$,
\[
  \langle u_e^{(s)}, u_{e'}^{(s)} \rangle = \pm \frac{1}{m_a} \neq 0,
\]
so $L_e \not\perp L_{e'}$ unconditionally.

\smallskip
\noindent\emph{Proof of (1) ($\Rightarrow$):} If $G(T)$ disconnects as $V = V_1 \sqcup V_2$ ($V_1, V_2 \neq \emptyset$): when $k < \nu$, the nonzero vector $w^* \in \cZ$ supported on coordinate $\nu > k$ with $(w_i^*)^{(\nu)} = M_{V_1}^{-1}\mathbf{1}_{i \in V_1} - M_{V_2}^{-1}\mathbf{1}_{i \in V_2}$ is orthogonal to every $L_e$, giving $\cZ = (w^*)^\perp \oplus \R w^*$; when $k = \nu$, $\cZ = (\R^\nu)^{V_1} \oplus (\R^\nu)^{V_2}$ splits every $L_e$. If $(G(T), \eps_s)$ is balanced for some $s \le k$ with vertex signs $\sigma_1, \dots, \sigma_N \in \{\pm 1\}$, then $w^* \in \cZ \setminus \{0\}$ with $(w_i^*)^{(s)} = \sigma_i$ and $(w_i^*)^{(p)} = 0$ ($p \neq s$) satisfies $\langle w^*, u_e^{(s)} \rangle = \sigma_i - \eps_s \sigma_j = 0$ for all $e \in T$, so $\cZ = (w^*)^\perp \oplus \R w^*$ violates ONSP.

\smallskip
\noindent\emph{Proof of (1) ($\Leftarrow$):} Suppose $G(T)$ is connected and $(G(T), \eps_s)$ is unbalanced for every $s \le k$, and let $\cZ = B_1 \oplus B_2$ be an orthogonal splitting with each $L_e \subset B_1$ or $L_e \subset B_2$. Given any $e_1 = (i,j,\eps)$ and $e_2 = (i',j',\eps')$ in $T$: if $\{i,j\} = \{i',j'\}$, then since $N \ge 3$ and $G(T)$ is connected, some edge $e_3 \in T$ joins a third vertex $l \notin \{i,j\}$ to one of $\{i,j\}$, giving $L_{e_1} \not\perp L_{e_3} \not\perp L_{e_2}$; if $\{i,j\} \neq \{i',j'\}$, a shortest path in $G(T)$ between $\{i,j\}$ and $\{i',j'\}$ gives a chain of consecutive edges each sharing an exact singleton vertex. Thus all $L_e$ ($e \in T$) lie in one summand, say $B_1$. Now let $w \in B_2 \subset \bigcap_{e \in T} L_e^\perp$, so $w_i^{(s)} = \eps_s(e) w_j^{(s)}$ for all $e \in T$ and $s \in \{1,\dots,\nu\}$. For $s > k$ ($\eps_s \equiv +1$), connectedness gives $w_1^{(s)} = \dots = w_N^{(s)} = c^{(s)}$ and $\sum m_i w_i^{(s)} = 0 \implies c^{(s)} = 0$. For $s \le k$, traversing an odd-parity cycle in $(G(T), \eps_s)$ forces $w_{i_0}^{(s)} = -w_{i_0}^{(s)} = 0$, and connectedness propagates $w_i^{(s)} = 0$ to all $i$. Hence $B_2 = \{0\}$, proving ONSP.

\smallskip
\noindent\emph{Proof of (2):} The spanning criterion follows by the same coordinate-wise check. For $N=2$, every edge lies on $\{1,2\}$; for two parities $\eps, \eps'$, $\langle u_{1,2,\eps}^{(s)}, u_{1,2,\eps'}^{(s)} \rangle = \frac{1}{m_1} + \frac{\eps_s \eps'_s}{m_2}$. This vanishes for all $s \in \{1,\dots,\nu\}$ iff $k = \nu$, $m_1 = m_2$, and $\eps' = -\eps$, giving the exact antipodal characterization.
\end{proof}

\begin{definition}[Box-Richness / Combinatorial Richness]
\label{def:box-rich}
A finite collision block $\Sigma_0$ is called \emph{box-rich} if its signed multigraph $G(\Sigma_0)$ satisfies the ONSP conditions of Theorem~\ref{thm:onsp} (connected and parity-unbalanced in every box axis $s \in \{1,\dots,k\}$, and not restricted to a single antipodal pair $\{\eps_0, -\eps_0\}$ when $N=2, k=\nu, m_1=m_2$). A symbolic sequence $\Sigma$ is \emph{$M_0$-rich} if it contains at least $M_0$ consecutive disjoint box-rich blocks; an infinite one-sided orbit is \emph{combinatorially rich} if it contains infinitely many disjoint box-rich blocks.
\end{definition}

\begin{remark}[Failure of global transverseness and applicability of \cite{Sim2002}]
\label{rem:no-transverseness}
For $k\ge1$ fix one box coordinate and take all labels positive
there, with all other signs unrestricted. Their span $E^+$ has
codimension one by the coordinate calculation above, so the subsystem
is non-transitive. Every $L_e$ has dimension at least two, and thus
meets $E^+$ nontrivially. In particular $P_{E^+}(A_e)\ne E^+$
for every $e$, violating \cite[Definition~2.3.1]{Sim2002}. We use
the algebraic and combinatorial results
\cite[Corollary~3.24 and Lemma~4.2]{Sim2002}, whose hypotheses
concern the rich word and the transitive family. We do not use
the transverse-system Main Lemma~4.4 of that paper.
\end{remark}

\begin{corollary}[Box-Richness Implies Sufficiency Outside Codimension-$1$ Manifolds]
\label{cor:rich-suff}
There exists $C = C(N, \nu, k, m_1, \dots, m_N) \in \N$ such that if a finite non-singular unfolded trajectory segment $\widetilde{S}^{[a,b]} x_0$ with endpoints in free flight has a $C$-rich symbolic sequence $\Sigma$, then $\Sigma$ is combinatorially rich for codimension one (\cite[Def.~3.26]{Sim2002}). Consequently, there exist an open neighborhood $U \ni x_0$ and a closed proper algebraic subset $F \subset U$ (a finite union of smooth submanifolds of codimension $\ge 1$) such that $\widetilde{S}^{[a,b]} y$ is sufficient (geometrically hyperbolic) for every $y \in U \setminus F$.
\end{corollary}

\begin{proof}
Combine Theorem~\ref{thm:onsp} with~\cite[Lemma~4.2 and Corollary~3.24]{Sim2002} (noting Remark~\ref{rem:no-transverseness}).
\end{proof}

\section{Lexicographic induction and the two tails}
\label{sec:induction}
We order $(N,k)$ lexicographically, first by $N$, then by $k$. We work in the interior of the unfolded phase space, using free-flight charts on either side of a regular collision. Write $\SRt_0^\pm$ for the simple outgoing and incoming singular strata (tangencies and double contacts), $\nu_1$ for their smooth surface measure, and $\mu_1$ for induced hypersurface measure in phase space. A set is \emph{slim} if it is covered by countably many closed sets of topological codimension at least two and zero smooth ambient measure \cite[Definition~2.9]{Sim2009}. This definition alone implies neither $\mu_1$- nor $\nu_1$-nullity. We use locality and the $\sigma$-ideal property \cite[2.10--2.11]{Sim2009}, always taking compact exhaustions in smaller charts when passing from relative to ambient closed sets. The set $\cD_2$ of orbits with more than one singularity or a non-simple singularity is covered by countably many smooth submanifolds of codimension at least two \cite[Proposition~2.16]{Sim2009}.

Our induction hypothesis $\mathrm{IH}(N,k)$ comprises complete hyperbolicity, ergodicity, the $K$ and Bernoulli properties, the Chernov--Sinai Ansatz in both directions and the one-sided exclusion in Lemma~\ref{lem:Q-mono}(3)(a) for the \emph{unfolded reduced flows} of all strictly smaller
systems in the family of hypothesis~(H). Singular sections and
one-sided exclusions here always refer to these unfolded systems.
The physical dynamical conclusions follow by folding. When applying a result below to a strictly smaller system we use its already completed proof, including its own version of Remark~\ref{rem:closed-wall-general}.

\subsection{The base case}
For $(2,0)$ the relative particle moves outside the radius-$2r$ ball on the relative torus. Each regular reflection is strictly dispersing and by itself sufficient. A forward free ray on a torus avoids the interiors of all obstacles only if its velocity belongs to a finite union of proper resonance hyperplanes (see the argument below). Such hyperplanes may contain open sets of collision-free positions, so we make no slimness claim for them. On an outgoing double-contact section velocity is unrestricted apart from inequalities. On a tangency section it is orthogonal to the radius, which varies over an open spherical patch. Each fixed resonance therefore has zero singular surface measure. A last transverse collision cannot be followed by an infinite free ray, by recurrence of straight motion on the torus. Thus the Ansatz follows, using also the absence of subsequent singularities almost everywhere on the outgoing section \cite[Lemma~4.1]{KSSz1990I}. We use the classical strictly dispersing result \cite{Sin1970,SCh1987,BChSzT2002,CH1996,OW1998} under (H). There is no nonempty non-rich alphabet here. Theorem~\ref{thm:master-slim} below is only used for $(N,k)\ne(2,0)$.

\subsection{Exact tail modes and free rays}
Assume $(N,k)\ne(2,0)$ and $\mathrm{IH}(N,k)$. On a regular forward tail there is a finite time after which precisely the symbols occurring infinitely often remain. Denote their set by $\cG_+$. If it is box-rich, successive finite blocks displaying every one of its letters give combinatorial richness. Otherwise form the mode
\[
 \cM_+=\Bigl(\{V_1,\ldots,V_c\},
 \{(B_q,(\sigma_q^{(s)})_{s\in B_q},\mathrm{anti}_q)\}_{|V_q|\ge2}\Bigr).
\]
Here $V_q$ are the graph components, $B_q\subseteq\{1,\ldots,k\}$ consists of all balanced box axes of the component and $\sigma_q^{(s)}$ is the corresponding vertex signing up to simultaneous reversal. In a two-vertex component with equal masses, $k=\nu$, no balanced axis, and only two opposite parities, $\mathrm{anti}_q$ records the antipodal pair. Otherwise this flag is empty. The allowed alphabet $\mathcal A(\cM_+)$ contains all edges internal to the components respecting these signings and flags. The empty alphabet is denoted by $\mathrm A_0$. This construction is monotone under inclusion of symbol sets, since the larger set imposes fewer balance constraints and can only join components. In particular a balanced subgraph inside an antipodal pair with only one parity fixes all signs.

For clarity we use the following closed-set convention. At the start of a regular tail put
\[
 \overline F_+(\cM,0)=\bigcap_{j=1}^\infty
 \operatorname{cl}\{x:\ [0,j]\text{ is regular and has only letters in }\mathcal A(\cM)\}.
\]
Here and below regular means non-singular. The bar is part of the notation. At a regular forward orbit this condition is exactly the alphabet restriction, by persistence of each finite transverse collision. At cuts it means approximation on every finite interval. In particular, if the dynamics retaining just the allowed scatterers is regular up to a specified time and enters a forbidden open region, continuity excludes membership, also at limits. For positive onset $T$ we pull this set back in a fixed regular prefix chart and denote it by $\overline F_+(\cM,T)$. We do not transport a chart through a singularity. For a branch with one singularity we start anew beyond it, on its own outgoing flow-out. Define $F_+(\cM,T)$ by additionally requiring a regular tail with exact mode $\cM$. Use the reversed convention in the past. Rational onset times strictly between collisions suffice throughout. On flow boxes one may move either onset a little within its free flight without changing the regular-tail condition.

Every nonempty non-rich exact mode has strictly smaller factors. Indeed $(|V_q|,k-|B_q|)\prec(N,k)$ unless the sole component is antipodal, in which case we use the two dispersing factors, keeping track of the finite covering in \S\ref{subsec:reduced-dynamics}. Each factor has a rich tail by Theorem~\ref{thm:onsp}, since all its recurrent symbols recur after every time. In the antipodal case both parities recur. Singletons have no internal factor.

\begin{lemma}[Free rays for three or more balls]
\label{lem:no-coll-slim}
For $N\ge3$ the regular half-orbits with only finitely many ball collisions, in either direction, lie in a finite union of velocity subspaces of codimension at least two. This gives both ambient slimness and hypersurface nullity. The same free-tail exception is $\nu_1$-null on the outgoing singularity section in the forward direction.
\end{lemma}
\begin{proof}
A last regular collision would leave a straight ray whose backward extension just before contact penetrates the obstacle. Positive times approximate this penetration by recurrence on the compact torus. Thus the whole regular half-orbit is free. For any pair and parity the straight relative motion avoids a fixed open ball. To see finiteness of the resonance list, choose a nonnegative continuous bump supported there with positive Haar mean and approximate it uniformly by a trigonometric polynomial to within one quarter of that mean. If no nonzero frequency of the polynomial annihilated the velocity, its time average would equal its constant coefficient, an impossibility. This also proves the resonance assertion used in the base case and is the argument of \cite[Lemma~4.1]{Sim1999} in rectangular coordinates.

For pair $(1,2)$ the equations obtained take the form
\[
 \sum_{s\le k} n_s(\eps)\frac{v_1^{(s)}-\eps_s v_2^{(s)}}{2a_s}
 +\langle P_{\bar A}(v_1-v_2),z(\eps)\rangle=0,\qquad (n,z)\ne0.
\]
If some $n_s(\eps)\ne0$, reverse just this parity. The second form either vanishes on that coordinate plane or restricts to the independent opposite-sign form. Otherwise use pair $(2,3)$ as well. If neither pair gives two independent equations by a flip, the two periodic difference functionals are independent even after momentum reduction, since both relative velocities can be prescribed independently before subtracting the common mean. These finite subspace conditions cut a null set on any hypersurface by dimension. At an outgoing double collision velocity ranges over an open spherical sector, and at tangency it satisfies only one extra linear equation at fixed position. A codimension-two velocity subspace is null on either section by disintegration.
\end{proof}

\subsection{Reduced dynamics and avoidance on fixed velocity leaves}
\label{subsec:reduced-dynamics}
Fix a nonempty non-rich mode $\cM=\cM_+$. In the reduced flow $S_*^t=
\widehat S^t_{\cM}$, retain exactly the scatterers with labels in
$\mathcal A(\cM)$. This enlarges the configuration domain. The retained
collisions act independently in the different clusters. On balanced
coordinates of $V_q$ first apply the prescribed signs to positions and
velocities. Then its balanced coordinates are periodic with periods
$2a_s$, and the other box coordinates are still unfolded with all
parities. Write $\widehat C_{B_q}$ for this smaller container.

For an ordinary non-singleton cluster divide out its common translations
along $B_q\cup\bar A$ and subtract the corresponding mean velocity.
The resulting factor is the \emph{unfolded} reduced billiard for that
cluster. Fix its positive internal energy $E_q$, the signed momenta
$b_{q,s}=\sum_{i\in V_q}m_i\sigma_i^{(s)}v_i^{(s)}$ on $B_q$, and
the periodic momentum $P_{\bar A}(V_q)=\sum_{i\in V_q}m_iP_{\bar A}v_i$.
Fix each singleton velocity too, subject to the original momentum and
energy constraints. The omitted zero internal velocities lie in linear
subspaces of codimension at least two.

A cylinder label may have several local contact branches,
distinguished in the singularity strata even when the label agrees.
In an antipodal cluster $(a,b)$ use the two relative coordinates
\[
 x_\pm=q_a\pm\eps_q q_b\pmod{(2a_s)_s},
 \qquad u_\pm=v_a\pm\eps_q v_b,
\]
with coordinatewise signs. Fix both positive energies. The two forbidden
conditions retained here are $|x_\pm|_{\T}<2r$, where $|\cdot|_{\T}$
denotes distance to zero. Equality of the masses makes the two rows
orthogonal with equal scaling. Each collision acts just in its own row.
The map \emph{to} the two relative tori has kernel the simultaneous
half-period shifts and degree $2^\nu$. Thus we project onto two copies
of the $(2,0)$ relative billiard for the fully unfolded pair. This is
the sum and difference construction of \cite[Appendix]{Sim1999} with
no division of these coordinates by two. We only use the projection
and its local inverses, without assuming connectedness of the cover.

Denote the full manifold with these integrals fixed by $M_{\rm vel}$,
its normalized smooth measure by $\mu_{\rm vel}$, and the product of all
the internal phase spaces by $M_{\rm base}$. Each internal factor is
run at its prescribed positive speed. By induction the factors are
weakly mixing, hence so is the product with product Liouville measure.
There is one flow direction per factor. In adapted orthogonal coordinates
the measure on $M_{\rm vel}$ is locally the product of those measures,
translation Haar measure and uniform counting on any finite sheets,
up to a constant normalization. This follows from the linear splitting
of position and the spherical polar decompositions of the internal
velocities. It also gives smooth disintegration over the variable
integrals away from zero internal energies.

\paragraph{An ambient target.}
Choose a missing label and a small open ball of positions $O$ with
closure strictly inside its forbidden region and strictly inside the
retained domain, using Lemma~\ref{lem:forbidden-open}. The choice
depends only on the mode. If an antipodal cluster is present, choose
a missing mixed parity of that pair and use instead the inverse image
of a small ball in its two relative coordinates. Indeed the mixed
relative vector uses some coordinates of $x_+$ and the rest of $x_-$,
so penetration is decided on the base itself. Projecting the exposed
ball gives the required open set, and we shrink it with closure inside
that set. In this case almost every point on each $M_{\rm vel}$ visits
$O$ in positive time by ergodicity on the base.

\paragraph{Reversal on the full translation group.}
Suppose now there is no antipodal factor. Number the $m$ non-singleton
clusters first, and write $c$ for the number of all clusters. The
projection to $M_{\rm base}$ is a principal bundle for
\[
 \mathbb A=
 \prod_{q=1}^m\prod_{s\in B_q}\T_{2a_s}
 \ \times\!
 \prod_{q=m+1}^{c}\prod_{s=1}^{k}\T_{2a_s}
 \ \times\!
 \big((\T^{\nu-k})^{c}/\T^{\nu-k}_{\rm diag}\big).
\]
Here $\T_l=\R/l\Z$ and the periods in $\T^{\nu-k}$ are the original
periods. The action $T_a$ is by rigid translations in signed coordinates.
It is free and transitive on the fibers. Local sections can be made
by fixing a reference center in each translated coordinate. Let
$b\in\operatorname{Lie}(\mathbb A)$ be the projection of the velocity
onto translation directions, i.e.\ the cluster mean velocities in those
coordinates, with singleton velocities and the common periodic quotient
understood. Write $tb$ for the corresponding group element.

Let $R$ fix position and $b$, negating all internal velocities. This
measure-preserving involution commutes with $T_a$. We have
\[
 S_*^tT_a=T_a S_*^t,\qquad R S_*^t=T_{2tb}S_*^{-t}R .
\]
Indeed $T_{-tb}S_*^t$ removes the common drift and is reversed by $R$.
All scatterer normals are perpendicular to the translations, so these
identities hold across reflections too. This argument requires no
globally defined lifted center of mass.

For invariant $f\in L^2(M_{\rm vel})$ take its $\mathbb A$-Fourier
projection $F_\chi(z)=\int_{\mathbb A}\overline{\chi(a)}f(T_a z)\,da$,
with probability Haar measure. It is invariant, transforms by $\chi$,
and its modulus descends to an invariant function on the base.
Consequently a nonzero projection has constant positive modulus almost
everywhere. In that case $F_\chi(Rz)/F_\chi(z)$ descends to a
unit-modulus function on the base which under time $t$ is multiplied
by $\chi(2tb)$. Weak mixing forces
\[
 F_\chi\ne0 \quad\Longrightarrow\quad \chi(tb)=1\quad(t\in\R).
\]
All equalities here hold in the relevant function spaces for each
fixed $t$. In particular the trivial projection is the constant
$\int f\,d\mu_{\rm vel}$. We need only finitely many other projections.

In a position trivialization choose a product of nonempty open patches
$D\times B\subset O$, $B\subset\mathbb A$. Include all internal
velocity directions over $D$. There is a real trigonometric polynomial
$P\le\mathbf1_B$ of strictly positive mean, by uniformly approximating
a continuous bump $0\le g\le\mathbf1_B$ of positive mean and subtracting
the error bound. For every nontrivial frequency in $P$ exclude the
hyperplane $\lambda_\chi(b)=0$, where $\chi(tb)=e^{it\lambda_\chi(b)}$.
These are proper linear hyperplanes of $\cZ$ since projection onto the
translation space is surjective. If $\mathbb A$ is trivial take $P=1$.

Let $f$ be the indicator of never visiting $O$ in positive time. It is
invariant mod zero by forward invariance and finiteness of measure,
and is zero over $O$ by continuity of positions. Off the excluded
frequencies every nonconstant mode in $P$ pairs to zero with $f$ on
almost every fiber, also in the chosen trivialization. Hence
\[
 0\ \ge\ \int_{D\times\mathbb A} f(z) P(a(z))\,d\mu_{\rm vel}(z)
 = \mu_{\rm base}(D)\int_{\mathbb A}P\,da
                \int f\,d\mu_{\rm vel}\ \ge\ 0.
\]
Thus the avoiding set is null on every such fixed velocity leaf.
In particular the conclusion is unaffected by resonances at any of
the infinitely many frequencies not tested here.

\paragraph{The finite exceptional arrangement $\cP_0$.}
Take the union of the preceding hyperplanes for all modes, the
hyperplanes $b_{q,s}=0$ for all signed balanced momenta, and the
free-ray hyperplanes $\cP_0^{\rm pair}$ from the proof of
Lemma~\ref{lem:no-coll-slim} for every pair and parity, including
purely periodic pairs. Include also the inverse images of the
arrangements of all smaller internal models under the indicated
linear velocity projections for every choice of signs. Take the
free-ray list in the base case $(2,0)$. All these projections are
surjective onto the reduced velocity spaces (extend a reduced velocity
by zero on the other clusters). Unit normalization has no effect on
a homogeneous equation. The recursion is finite by the strict decrease
of $(N,k)$ and the finiteness of the geometric family. We view $\cP_0$
as a subset of interior phase space and suppress repeated hyperplanes.
A leaf $M_{\rm vel}$ meeting its complement avoids all the relevant
drift resonances for this mode since $b$ is fixed there.

\paragraph{Closed avoidance and local graphs.}
In the retained domain let $F'_+(\cM,0)$ be the complement of the
open set of starting points reaching $O$ at a positive time by a
regular segment in each internal factor. Independent simultaneous
impacts in different factors commute. This closed set contains
$\overline F_+(\cM,0)$ by the finite-window convention, and is null
on every $M_{\rm vel}$ meeting the complement of $\cP_0$ by the
preceding argument and almost sure regularity of the factors. It
is therefore ambient null as well. Use time reversal for $F'_-$.

In counting the continuous translation directions for a mode with
antipodal factors use the same formula for $\mathbb A$, omitting
those factors. They have only a finite kernel and $k=\nu$.
Here is the graph construction used below. At points with local strong
stable plaques in the factors take their product in horizontal lifts
(local coordinates of constant lifted cluster means), saturate by
small independent time intervals of the drift-free factor flows and
by small balls in \emph{all} translations. This gives the local
center-stable graph $\widetilde\Gamma^s_+(z)$ within the smooth leaf
$\cF_+=M_{\rm vel}$. The tangent in position and velocity variables
has the form $(\delta q,B_s\delta q)$ with $B_s\le0$, the orthogonal
sum of the stable operators extended by zero on the individual flow
and translation directions. Indeed each internal factor of dimension
$d_q$ in position contributes $(d_q-1)+1$ directions and the remaining
$\dim\mathbb A$ are translations, totaling $d$. An antipodal pair
contributes two factors of position dimension $\nu$ each. The analogous
past graph $\widetilde\Gamma^u_-$ has $B_u\ge0$ at its own starting
time. Local absolute continuity in smooth product coordinates follows
from that of the factor plaques, Fubini, and smooth time and translation
coordinates. Energy changes rescale the internal speeds.

For clarity, take all plaque lengths in the position metric. The
forward images of paths in a strong stable plaque have nonincreasing
position length, by the semidispersing Jacobi inequality with
nonpositive curvature on that plaque, including unsynchronized
collisions as in \eqref{eq:unsync-q}. Horizontal paths have the same
bound upstairs because the translational velocity is fixed and the
local horizontal distribution is the same constant orthogonal
complement in every lift. Time shifts move positions by at most the
speed times the shift, and rigid shifts have constant size. Choose
these position bounds with sum less than the positive distance from
$\overline O$ to the full admissible domain, using the corresponding
relative-coordinate metric in the antipodal case. Thus if
$z\notin F'_+$, every point on the resulting graph also penetrates a
deleted scatterer on a finite regular factor segment, so the graph
misses $\overline F_+$. We use local plaques on which each factor
follows the same regular future continuation, and shorten negative
time shifts within the initial free flight. The size cap for this
argument is fixed on compact interior patches, independently of the
dimension of the drift closure.

\subsection{Conormals, one-sided exclusion and two-sided slimness}
Write $n=(z,w)$ for a conormal to a smooth locally flow-invariant hypersurface $K$, using the mass metric and $z,w\perp v$. Put $Q(n)=\langle z,w\rangle$. Normalize only at the initial point and thereafter use inverse-transpose transport.

\medskip
\noindent\textbf{Finite plaques in the reduced dynamics.}
In this subsection we may use finite-time graphs in place of the
infinite stable and unstable graphs in \S\ref{subsec:reduced-dynamics}.
We prove the specific form of the tail estimate we need. The argument
uses the expansion and disjointness principles of
\cite{SCh1987,KSSz1990I,KSSz1990II,BChSzT2002}, with times sampled
in free flights. It uses the Ansatz only in strictly smaller factors.

In one factor at unit speed take a relatively compact chart $U$ with
a common regular sufficient forward window $[0,L]$. Take positive
initial and terminal free margins, also on a slightly larger chart.
Use terminal horizons $T>L+1$ at which the center returns to $U$.
We may take these arbitrarily large at almost every center by
recurrence at integer times. Fix a small radius cap. At $x=(q,v)$
on a regular branch through $T$ take the local manifold on which
the terminal velocity is fixed. This is a smooth graph over initial
position: a pure initial velocity variation ending in a zero velocity
variation would have zero initial and final Jacobi pairing, impossible
by the strictly positive initial free length. The graph has slope
$-B^{(T)}$ as in Theorem~\ref{thm:closed-wall}, extended by zero
in the flow direction. Its orthogonal front through the center
is cut out by fixing also the terminal longitudinal coordinate
in a local lift; equivalently its tangents have
$\langle v,\delta q\rangle=0$ at the initial end, since this
pairing is preserved. The local construction only needs terminal
charts a fixed distance from the obstacles.

Lift radial lines in $v^\perp$ from the center to this front by
orthogonal projection of initial position onto $v^\perp$.
The initial slope bound by reciprocal free time, uniform over
the slightly enlarged initial chart, allows lifts of spatial
length at most twice their projected length up to the cap or a
singularity. Indeed the normal velocity direction changes by at
most the slope bound times the length, so the projection stays
invertible with inverse norm below two. Lifts depend smoothly on
the target as long as regularity persists. At a first finite loss
of continuation the initial state has a limit by the same length
bound. Its first singularity has time $s\le T$, since regular
histories persist and contact exactly at $T$ is precluded by
\eqref{eq:unsync-q} and the terminal clearance of the center.
If all radial lifts exist through a disk, adding small flow shifts
gives a graph on a full position ball of comparable radius.
Indeed the transverse front is a graph of small slope, the free
shift has longitudinal derivative close to one and its transverse
derivative is small. The derivative of this position parametrization
in the transverse and flow variables is uniformly close to the
identity on a small disk times interval, by the initial slope
bound. The shifts cost a constant multiple in position distance.
We can impose the uniform cap to preserve the two free margins.

Write $r_s(x)$ for the capped infimum of these available radii
over integer return horizons, allowing the fixed comparison factors.
These tests are measurable: existence through a compact radial
disk in a given regular word with free endpoints is open by
compactness and continuous dependence. Disregard the null set of
singular or nonrecurrent centers. We claim that for fixed $C>0$
\begin{equation}\label{eq:pesin-tail}
 h^{-1}\mathbf1_{\{r_s<Ch\}}\,d\mu,\qquad h\downarrow0,
\end{equation}
has locally bounded mass, with every weak limit carried by the
countable union of finite future cuts. The reversed claim holds
for $r_u$ and past cuts.

Here are the bounds. A failure at scale $h$ yields a lifted path of
length $\le C_2h$ with limiting initial state $p$ singular at $s$.
The interior of the path belongs to a single regular graph through
its return horizon. Bounded $s$ contributes only within $O(h)$
of a finite union of future cuts, of volume $O(h)$ by the
semialgebraic tube estimate in Step~4 of
Theorem~\ref{thm:closed-wall}. For large $s$ use Step~3 of that
theorem with just the two trajectories $x,p$. There is a common
free interval of length $\Delta_0$ in
$[s-(N_0+2)\eps_0,s-\eps_0/8]$ on which $p$ has the indicated
bounded history to the singularity. Choose a sample time $j a$
in its middle half, with fixed $0<a<\Delta_0/4$.
Then $p_{ja}\in\cK$ of Step~4.

Count visits of $x$ to $U$ at sampled times from $0$ through $ja$,
including the initial visit, and write $l$ for this number.
Apart from a bounded number too near $ja$, a proportion bounded
below of these visits can be retained with the windows $[0,L]$
translated to them disjoint and completed before the common interval.
At each retained time, all points of the lifted path are in the
slightly enlarged chart. Indeed their positions are within $C_2 h$
of the center by \eqref{eq:unsync-q}. On a short following free
interval the center is uniformly away from every contact, and
\eqref{eq:ff-tri} controls velocities too. The sufficient window
contracts the spatial norm of every orthogonal tangent of our graph
by a uniform factor $\theta<1$. To verify this, the slopes at its
start are uniformly bounded. Equality of endpoint spatial norms for
a limiting unit vector would force constant norm on every flight,
hence zero velocity variation and zero kicks, contradicting
sufficiency and orthogonality. Compactness gives the strict factor.
Nonincrease between retained windows and the free interval estimate
therefore give constants $C_3<\infty$, $0<\rho<1$ such that
\[
 \dist(x_{ja},p_{ja})\le C_3 h\rho^l .
\]
For fixed $l$ the images under the time-$ja$ maps of the sets with
exactly $l$ visits are disjoint as $j$ varies. Looking backwards,
the $l$-th sampled visit counting the present if applicable determines
$j$ uniquely. Thus for any Borel target at the sample time the
measure of possible starting points with this $l$ is bounded by its
volume. We need no measurable choice of a failed lift. Using tubes
of $\cK$ and summing the geometric bound proves the mass assertion.

For the concentration assertion it remains to treat fixed $l$ and
$s$ tending to infinity. At almost every point $w$ of $\cK$ for
its surface measure there is a regular sufficient window containing
$w$ and ending strictly before its impending singularity, by the
backward Ansatz and the submersion in Step~4. In particular the
window can extend \emph{after} $w$. Choose a compact subset $K_g$
of such points whose relative interior in $\cK$ misses surface
measure less than $\eta$. This is possible by openness of the
witness on the regular history strata and compact exhaustion.
Use \eqref{eq:cad-collar} for the compact leftover to bound its
contribution by $O(\eta h)$ for small $h$.

For $p_{ja}$ in $K_g$, a finite cover provides uniformly bounded
regular windows $[ja-b,ja+b']$, free at the ends, with backward
spatial expansion of orthogonal fronts as follows. Every point of
the lifted path has phase at $ja$ uniformly close to $p_{ja}$
as $h\to0$: use the position estimate and a short uniform free
interval at $p_{ja}$ on this compact set. Hence the windows are
regular on the whole path, with the same finite margin before
the cut and before the terminal horizon. At the start of the window
the positive operator obtained by pulling a flat terminal front
back from its end is bounded below on the orthogonal space by
$\kappa I$, $\kappa>0$, by sufficiency, compactness and the
zero-kick test. The actual backward slope dominates this operator.
For a variational tangent with initial spatial length at most one,
let $p(t),u(t)$ be its position and velocity components. Then
$-\langle p(t),u(t)\rangle$ is nonnegative and nonincreasing and
\[
 2\int_0^{ja-b}-\langle p(t),u(t)\rangle\,dt
 \le1,\qquad
 \|p(ja-b)\|^2\le (2\kappa(ja-b))^{-1}.
\]
This bounds the spatial length of the entire path at $ja-b$ by
$O_{K_g}(h/\sqrt{s})$. The bounded slopes there and regular
transport to $ja$ give the same bound for phase distance to the
limiting endpoint. Thus for $s>S$ the sampled image is in a tube
of radius $O_{K_g}(h/\sqrt S)$ of $\cK$. Disjointness at fixed
$l$, followed by $S\to\infty$ and then $\eta\to0$, gives a vanishing
scaled remote contribution. Summing first over bounded $l$ and using
the geometric tail proves the claim about weak limits.

Apply this to each normalized factor separately. The other factors,
speeds, time coordinates and translations are smooth product
variables on relatively compact charts; projection to any one
factor is a submersion. This gives the same estimate for the minimum
of the factor radii by a finite union bound and Fubini. The graph
used for a center outside $F'_+$ can be taken with \emph{any}
sufficiently large return horizon in each factor, beyond a witness
visit to $O$, allowing for speed changes and short flow shifts.
Its small pieces miss the closed mode by the same position argument
as in \S\ref{subsec:reduced-dynamics}. No consistent selection of
terminal times across centers is needed. In a comparison with a fixed
finite curvature approximation below choose horizons beyond that
approximation too. Fixed regular changes of chart, including the
middle transport, cost only a constant factor in available radius:
the transported convex graphs remain convex in forward time, the
position projection of each tangent does not shrink and the slopes
are bounded by the final free margin. Lift straight position lines
by this projection up to a fixed fraction of the available radius.

The radii $r_s,r_u$ in both comparisons below are the capped
infima just constructed. Choose the actual horizons arbitrarily
late beyond the sufficient windows, target witnesses and any
finite approximations in use, leaving room for all local shifts.

For the signs of the finite cuts, at a first future tangency or edge take a normal $a$ to the tangent face or a combination of the edge normals orthogonal to velocity. At time $s>0$ before that event its conormal is $(a,sa)$, by differentiating the incidence constraint and eliminating the time variable. Further regular backward transport only increases $Q$, as computed below. Singularities of higher codimension and the boundaries of the strata are taken separately. The normalized factor projection preserves this sign: a flow-invariant factor conormal has both entries perpendicular to factor velocity, so its velocity entry simply acquires a positive inverse-speed multiplier. These descriptions also follow by stratifying the finitely many algebraic incidence conditions at each finite horizon.

\begin{lemma}[Conormal monotonicity and exclusion of hypersurface patches]
\label{lem:Q-mono}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item On regular segments $Q$ is non-increasing. Free flight over $s$ sends $(z,w)$ to $(z,w-sz)$. At a regular reflection $R$ with nonnegative curvature kick $\Theta$,
\[
 w^+=Rw^-,\quad z^+=Rz^--\Theta w^+,\qquad
 Q(n^+)=Q(n^-)-\langle\Theta w^+,w^+\rangle .
\]
\item If $Q<0$, $K$ is transverse to every concave position graph with symmetric slope $B_s\le0$. For $Q>0$ the analogous assertion holds for convex graphs.
\item Under $\mathrm{IH}(N,k)$:
\begin{enumerate}[label=(\alph*)]
\item No open patch of $K$ outside $\cP_0$ with $Q\le0$ at the start of a regular prefix can be contained in a closed non-rich forward mode after that prefix. The same conclusion holds starting at the onset itself. Reverse time and sign for past modes.
\item On a regular middle chart with the two onset images outside $\cP_0$, no open patch of $K$ is contained in the intersection of a closed forward and a closed backward non-rich mode.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
The formulas in (1) follow by pairing with the Jacobi transformations $\delta q^+=R\delta q^-$, $\delta v^+=R\delta v^-+\Theta\delta q^+$. The free-flight decrease is $s\|z\|^2$. Containment of a graph tangent space in $TK$ would imply $z=-B_sw$, hence $Q\ge0$ in the concave case. This proves (2).

\emph{A hyperplane pullback.}
Consider the pullback of a velocity hyperplane $H$ with normal $w_H$ across a regular word from a chart outside $H$. Take the last symbol with $a=P_L w_H\ne0$ for its collision space $L$. Such a symbol exists, since otherwise the defining linear functional is conserved. Immediately after it the conormal is $(0,w_H)$. Backward transport gives strictly positive $Q$ unless $\Theta w_H=0$. For a cylinder with unit normal $e$, the latter condition requires
\[
 a-\frac{\langle w_H,e\rangle}{\langle v^+,e\rangle}P_L v^+=0,
 \quad\text{hence}\quad
 \langle\langle w_H,e\rangle a-\|a\|^2e,v^+\rangle=0.
\]
The coefficient in the scalar test is perpendicular to $w_H$ and nonzero except when $e\parallel a$. In collision coordinates the normal ranges over a spherical patch and the outgoing velocity over an open part of the unit sphere in $w_H^\perp$, subject only to open restrictions. Thus the exceptional set has empty interior and is analytic of positive codimension in the pullback. In particular a patch with $Q\le0$ initially cannot be mapped into $H$. The argument works for every nonzero normal and, by reversal, in the other direction.

\emph{Proof of (3)(a) for $Q<0$.}
Shrink to a strict patch and transport to the onset. A finite future cut has no interior there by the opposite sign, and higher-codimension strata have none by dimension. The same applies to later preimages of the exceptional hyperplanes, by the pullback argument, and to zero factor energies (at least two independent velocity equations). Free tails have no interior by Lemma~\ref{lem:no-coll-slim} or by the two-ball resonances. Among the finitely many smaller allowed alphabets choose a minimal one admitting a relatively open patch at some later onset. When changing onset take a regular subpatch and avoid the hyperplanes as just proved. The exact regular tails for the chosen mode are residual on this patch: the other possibilities are covered by the countably many cuts and the relatively closed later restrictions for stricter alphabets, all with empty interior. Here and below regular finite words are treated in countably many relatively compact charts.

There is a nonempty open subpatch on which each factor has a regular sufficient forward window. To see this, project separately to each normalized factor, including each member of an antipodal pair. Where the restriction to the patch is a submersion, the open full-measure set of regular forward sufficiency in that factor has dense open preimage. Full measure follows by recurrence and the induction hypothesis. If the restriction has deficient rank throughout some open patch, the ambient projection is a submersion and its kernel is tangent there. Thus the patch is locally the full inverse image of a hypersurface $K'$ in that factor, by the constant rank theorem. Flow invariance descends, and $Q'<0$ by the positive-speed scaling above.

Suppose an open piece of $K'$ contains no point with a regular sufficient forward segment. In the smaller system, finite future cuts have empty interior there by their sign, and non-rich regular tails have empty interior in each closed mode by the smaller version of (3)(a), after excluding the finitely many velocity hyperplanes. Free tails are handled as above, including $(2,0)$. Thus a residual subset has a rich regular future. By Corollary~\ref{cor:rich-suff} it is covered by countably many closed pieces of finite-window rank-deficiency sets. Use the actual vanishing of the maximal minors defining non-sufficiency on each regular word. These are proper analytic sets by that corollary. Baire's theorem gives an open piece in one such set. Stratify it and discard strata of ambient codimension at least two. At a regular point of a top-dimensional stratum away from the other strata's closures, the rank-deficiency set is locally exactly this smooth hypersurface, which agrees there with $K'$. Off it the chosen window is sufficient, and on it no forward window is sufficient by the supposition. This contradicts Remark~\ref{rem:closed-wall-general} in the strictly smaller system. Hence forward sufficiency is dense open also in this case. Applying the argument to each factor successively proves the assertion.

On this subpatch choose a compact subset of positive surface measure avoiding all finite reduced future cuts, possible by their sign and stratification. For a fixed sufficiently large $C$, the ambient volume of points within $h$ of that compact set with $r_s<Ch$ is $o(h)$ by \eqref{eq:pesin-tail}: otherwise a weak limit would charge the compact set. The $h$-neighborhood has volume at least a positive constant times $h$ by normal coordinates. Almost every center lies outside $F'_+$, so there is a center with a plaque crossing the patch. For precision, on a sufficiently small chart the derivative of a defining function along the graph over the fixed spatial direction $w$ of a reference conormal is strictly negative, uniformly by $Q<0$, $B_s\le0$ and bounded slopes. A length $Ch$ therefore suffices. Such a plaque cannot meet the closed mode by the forbidden-region margin of \S\ref{subsec:reduced-dynamics}. This contradiction uses no disintegration of ambient null sets onto the hypersurface.

\emph{The case $Q\le0$.}
If strict negativity occurs on any regular continuation, the preceding proof applies after transport and the hyperplane argument. Otherwise $z=0$ throughout every regular prefix by (1), and $K$ locally has all positions free. Make the same minimal choice of mode. A residual set has rich regular factor tails as before. A proper finite-window non-sufficiency locus of a factor cannot contain an open part of the patch. Indeed, at a smooth top-dimensional point of coincidence its normal is $(0,w)$ supported in that factor and transverse to its velocity. Vanishing of every curvature kick on the transported $w$ makes $w$ neutral for the window. Varying velocity in this neutral direction, then normalizing, preserves the rank condition. Explicitly, on each intervening flight the relative projection of the transported neutral vector is parallel to the relative velocity at the next hit. The perturbed ray therefore meets the same generator with a changed time, and the reflected vectors are transported by the same reflection. The spaces of relative directions, and hence the linear neutral equations, are unchanged. Thus $(0,w)$ is tangent, a contradiction. Lower-dimensional strata have no interior. Baire's theorem now gives a patch with a sufficient window in every factor. On it the conormal has zero spatial part and velocity part in the sum of the free translation space and the individual factor velocity lines, by the kernel formula for a sufficient window. It annihilates the full tangent space of each $M_{\rm vel}$. The patch therefore contains a relatively open subset of such a leaf, contradicting nullity of $F'_+$ on every one of these leaves. This proves (a).

For (b), take the conormal at the middle of the regular prefix chart. If it is negative somewhere use (a) forward on a smaller patch, and if positive somewhere use (a) backward. If it vanishes in the quadratic form throughout, either direction applies by (1) and the hypothesis at the corresponding onset.
\end{proof}

\begin{proposition}[Signs of singular flow-outs]
\label{prop:sing-normal}
At positive free time $s$ on a regular outgoing flow-out of a simple singularity, a unit conormal is $(a,-sa)/\sqrt{1+s^2}$ with $a$ a unit radius normal at tangency or a unit combination of the two contact normals perpendicular to the outgoing velocity at a double collision. Thus $Q=-s/(1+s^2)<0$. On an incoming flow-out at time $-s$ the sign is positive.
\end{proposition}
\begin{proof}
Differentiate $q_s=q_0+sv$ allowing $s$ to vary. Pairing $\delta q_s-s\delta v$ with $a$ kills both the contact displacement and the change of time. The regular parameterizations have full hypersurface rank on the simple strata, and the incoming formula follows by reversal.
\end{proof}

\begin{theorem}[Two-sided slimness]
\label{thm:master-slim}
For $(N,k)\ne(2,0)$ under $\mathrm{IH}(N,k)$ there is a slim $F_\sigma$ set $S_1$ in $\intr\widetilde M\setminus\cP_0$ such that outside $S_1$ in this open set there is at most one singularity, simple if present, and every branch is combinatorially rich in at least one direction.
\end{theorem}
\begin{proof}
\emph{Reduction to regular charts.}
First discard $\cD_2$. On a simple singular flow-out use just the tail going away from the event, starting strictly beyond it on that same side. On each smooth free-flight patch of that branch the conormal has strict sign by Proposition~\ref{prop:sing-normal} and Lemma~\ref{lem:Q-mono}(1). Every later hyperplane pullback is transverse by this sign. On the complement of those intersections, any fixed closed non-rich mode with a regular prefix has empty relative interior by Lemma~\ref{lem:Q-mono}(3)(a), reversing time on an incoming branch. A relatively closed set of empty interior in a hypersurface has ambient codimension at least two by \cite[Proposition~2.15]{Sim2009}, and is ambient-null since it lies in the hypersurface. Countably many charts and onset times suffice. This handles each side without differentiating through the singularity.

On entirely regular trajectories the free rays are disposed of by Lemma~\ref{lem:no-coll-slim} and the resonance hyperplanes. Fix two nonempty non-rich modes, rational onsets, and a regular middle chart between them with fixed word $\Sigma_0$. Write $E_\pm$ for the closed mode restrictions and $S=E_+\cap E_-$. It suffices to cover the points of $S$ realizing this pair of \emph{exact} modes. If an onset is on a hyperplane of $\cP_0$, its pullback has strict sign toward the opposite tail except on a slim analytic set, by the hyperplane calculation above. Thus on that pullback $S$ has empty relative interior by (3)(a), and this part is slim. Vanishing factor energies impose at least two velocity equations and may likewise be discarded.

Henceforth both onset images avoid $\cP_0$. By richness in each exact factor and Corollary~\ref{cor:rich-suff}, failure to have a regular sufficient factor window places the point in a countable union of analytic rank-deficiency sets. Their codimension-one regular parts are locally flow-invariant, since changing the endpoints within their free flights leaves the neutral rank unchanged. By (3)(b) their intersections with $S$ are slim. The remaining points admit smaller charts on which finite sufficient windows persist for both reduced tails. We prove slimness of the \emph{whole} closed intersection on these charts, with no restriction on the exactness of nearby points.

\emph{Two distributions on the middle chart.}
Use coordinates at the forward onset. Denote by $D_+$ the tangent distribution to the $M_{\rm vel}$ foliation there and by $D_-$ its past counterpart transported across $\Sigma_0$. Both are analytic. The augmented stable and unstable graphs have tangent planes $P_s\subset D_+$ and $P_u\subset D_-$ with slopes $B_s\le0$ and $B_u\ge0$. They satisfy
\begin{equation}\label{eq:joint-spanning}
 P_s+P_u=D_++D_-,\qquad
 P_s+(P_u\cap D_+)=D_+,\quad P_u+(P_s\cap D_-)=D_-.
\end{equation}
Indeed a common annihilator $(a,b)$ of the two symmetric graphs satisfies
$a=-B_sb=-B_ub$, hence $a=0$ and both curvatures kill $b$. The same holds for the finite-window curvatures obtained with flat terminal data, by monotonicity. At the forward onset the finite stable kernel consists precisely of translation directions and the individual factor velocity lines: the Jacobi quadratic form has zero net change only for zero velocity variation with zero curvature kicks, and the internal windows are sufficient. Thus $(0,b)$ annihilates $D_+$. Transport it back to the past onset. There it annihilates the finite convex graph, so $Q\le0$, whereas monotonicity from that time to the present gives $Q\ge0$. Equality gives zero spatial component and the past kernel condition, proving annihilation of $D_-$. The reverse inclusion is automatic. The other identities follow by intersecting with $D_\pm$.

The same argument applies to any pair in the closed cones of bounded symmetric slopes with these finite-window bounds and the indicated tangent inclusions. In particular the spanning is uniform on compact constant-rank patches, also for planes at sufficiently close distinct points after smooth chart identifications, by compactness. The uniform slope bounds follow from a fixed collision-free interval around each onset and regular transport through the fixed word.

Write $\cD$ for the distribution generated by $D_\pm$ and all iterated brackets of their local analytic frames. Pass to patches of constant ranks for $D_++D_-$ and $\cD$. It is enough to take finitely many brackets giving the maximal rank at one point and retain their full-rank locus, using analytic frames in the chart. To ensure local flow invariance of the exceptional set, use frames on a transverse section extended by the regular middle flow. Both distributions are preserved by local flow translation since a small change of the onset within free flight preserves the defining integrals. Thus the ranks and the chosen minors' degeneracy sets are transported from the section. Stratifying on the section and extending by the flow makes every hypersurface stratum eligible for (3)(b). Its intersection with $S$ is slim, as are all lower strata.

\emph{Comparing nearby centers.}
On a small constant-rank patch, take an arbitrary smaller open box $G$ and suppose $G\setminus S$ is the disjoint union of two nonempty open sets. Let $f$ be the indicator of one of them. By \S\ref{subsec:reduced-dynamics}, $S$ is null and almost every center is outside both enlarged avoiding sets $E'_\pm$ (the respective transports of $F'_\pm$). The stable graph of such a center misses $E_+$, the unstable graph misses $E_-$. On compact subsets of $G$ we can therefore compare $f$ at two such centers by joining them along intersecting graph pieces lying inside $G$.

For two centers on the same local $D_+$ leaf at distance $h$, stable and unstable pieces of radii $Ch$ from the respective centers intersect, with $C$ locally uniform. The following detail also permits unequal radii. The submersion defining the $D_+$ leaves has constant rank on each $D_-$ leaf by the rank of $D_++D_-$. Its restriction to an unstable plaque has that same rank, by \eqref{eq:joint-spanning}. Thus its level through the second center cuts out a smooth submanifold of the plaque tangent to $P_u\cap D_+$. In coordinates on the common $D_+$ leaf, the difference map from the stable plaque times this level set to the coordinate space has surjective derivative with uniformly bounded right inverse for nearby pairs by \eqref{eq:joint-spanning}. Lift the straight segment from the initial coordinate difference to zero by the least-norm right inverse. The lift has length at most a constant times the initial difference and continues until zero if this length is smaller than the available margins: the plaques are graphs on position balls and the level condition is closed there. This argument needs only continuous right inverses and local existence of integral curves, with compact continuation. It also works starting at any intermediate points of the two pieces. The same reasoning holds interchanging signs. We use no absolute continuity on intersections of plaques.

\emph{Distributional derivatives.}
For a smooth bounded field $Y$ in either $D_\pm$ with local flow $\phi_h$, the preceding comparison applies to $x,\phi_h x$ off a null set. On a fixed compact subchart,
\[
 |f(\phi_h x)-f(x)|\le
 \mathbf1_{\{r_s(x)<Ch\}}+\mathbf1_{\{r_u(\phi_h x)<Ch\}}
\]
for $h>0$ small (choose the stable piece first on either leaf). Constants may be chosen for a common bound on $|Y|$. Divide by $h$ and test against compactly supported smooth functions. The left signed difference quotient converges distributionally to $Yf$. The two bounds have uniformly bounded mass by \eqref{eq:pesin-tail}, and changing variables by $\phi_h$ does not change their weak limits since its Jacobian tends uniformly to one. Thus $Yf$ is a Radon measure carried by the union of future and past cuts. It charges no smooth stratum of codimension at least two: multiply a test function by cutoffs equal to one on the stratum and supported in tubes of radius $\rho$ with derivative $O(1/\rho)$, then integrate by parts against bounded $f$ and let $\rho\to0$. The same proof for a hypersurface and a field tangent along it gives zero restriction there, since the derivative of the normal cutoff in the field direction is $O(1)$.

It remains to rule out a jump measure on a single future cut $K$, with $Q>0$. Its intersections with past cuts are negligible for these derivatives by opposite signs and the preceding codimension argument. On the complement of the past cuts we approximate the unstable graph by smooth past finite-time graphs in $D_-$. More explicitly, the ambiguity in a nonnegative slope after a regular past interval of length $T$ is at most $1/T$ in operator norm when starting with any nonnegative slope instead of zero. Across a kick the difference is orthogonally conjugated. Between kicks, if $A\ge B\ge0$ and $\lambda$ is the top eigenvalue of $A-B$, the upper derivative of $\lambda$ is at most $-\lambda^2$, since on a maximizing unit vector $e$,
$\langle (A^2-B^2)e,e\rangle=\lambda^2+2\lambda\langle Be,e\rangle$.
This proves the bound, also for arbitrarily large initial slopes. We apply it in the reduced past motion, with translations and flow directions flat, followed by the fixed regular middle transport. Thus the error is at most $C_*/T$ on the smooth domains. On a compact piece of the cut free of all past cuts one can use finitely many such domains for each $T$, choosing terminal times in $(T,T+1)$ away from impacts and taking a smooth partition of unity. The constants in the error and slope bounds do not depend on that cover.

Let $(a,b)$ be a smooth conormal on a small piece of $K$ and extend $b$ smoothly. Use as $Y_T$ the vector on the approximating graph over $b$, with the above partition of unity. It is in $D_-$, uniformly bounded and uniformly transverse to $K$ since $\langle a,b\rangle>0$ and the slopes are nonnegative. Follow the actual unstable plaque from $x$ over position displacement $hb(x)$. The endpoint stays in the same $D_-$ leaf and differs from $\phi_h^{Y_T}x$ by at most $C_*'h/T+o_T(h)$, by integrating the slope estimate along that plaque and using smoothness of the fixed approximation. The comparison just proved, now from this intermediate point, needs unstable radius $Ch$ at $x$ and stable radius only $Ch/T$ at $\phi_h^{Y_T}x$ for small enough $h$ depending on $T$. Hence
\[
 |Y_T f|\le \lambda_-+\lambda_{+,T},\qquad
 \lambda_-\text{ carried by past cuts},\qquad
 \|\lambda_{+,T}\|\le C'/T
\]
on the indicated domains, by the same weak-limit argument. The bound follows from \eqref{eq:pesin-tail} at scale $h/T$ on the original compact chart, independently of how many domains were needed.

For any fixed smooth $Y$ in $D_\pm$, subtract a smooth multiple of $Y_T$ to make it tangent along $K$. The multiplier on $K$ is bounded independently of $T$ by uniform transversality. The tangential derivative has zero restriction there. Consequently $|Yf|$ on the chosen compact subset of $K$ is at most $C''/T$ for all large $T$. Inner regularity and reversal of time now give $Yf=0$ on every cut and hence on $G$. Taking brackets as differential operators shows $Yf=0$ for every smooth section of $\cD$.

\emph{Identification of the integral leaves.}
Form the global alphabet from the two allowed alphabets and $\Sigma_0$. Split its span into orthogonal indecomposable factors $E_i$ as in Theorem~\ref{thm:onsp}, including two factors for each antipodal component. Write $E_0$ for the orthogonal complement of the span. The smooth global foliation fixes $P_{E_0}v$ and all $\|P_{E_i}v\|$, leaving \emph{all} positions free. Discard zero energies as before. Its tangent distribution contains $D_\pm$ and hence $\cD$, since each reflection acts in a single $E_i$. We show equality.

A local Frobenius leaf of $\cD$ is saturated by the two smooth foliations, so at either onset it is locally a product of all positions with a velocity manifold. Every conormal is purely velocity-valued at both ends. By (1) of Lemma~\ref{lem:Q-mono}, $Q=0$ throughout the intervening word and each intermediate conormal is again purely velocity-valued on free flights. Thus the intervening pieces are spatial products as well. At a collision of space $L$ the outgoing velocity conormal $w$ satisfies $\Theta w=0$, equivalently $P_L w$ is parallel to $P_L v$. Hence the velocity manifold is tangent to the rotation fields of $SO(L)$. It is locally invariant under these rotations. One may consequently replace the varying reflection by the fixed reflection $R_j^0$ at a reference orbit in transporting that velocity germ: the product of the two reflections is a small rotation in $L$.

At the forward onset the velocity germ is therefore invariant under the local actions of the rotations for the future alphabet, those of each middle collision conjugated by the fixed reflections following it, and those of the past alphabet conjugated by the whole fixed word. In any one $E_i$, an invariant linear subspace for these generators contains or is orthogonal to each final unconjugated rotation space, by irreducibility of the ordinary rotations in dimension at least two. In particular it is preserved by the last fixed reflection. Removing that conjugation and proceeding backwards shows invariance under the original unconjugated generators. Indecomposability forces the invariant subspace to be zero or all of $E_i$. By \cite[Proposition~2.2.3]{Sim2002} the conjugated rotation family acts transitively on the sphere of $E_i$. Different factors act independently. This proves equality of the distributions.

Take $G$ to be any small product box of this global foliation with connected plaques and connected transversal. The equations for $f$ imply by Fubini in straightened coordinates that $f$ is constant almost everywhere on almost every global plaque. Meanwhile $S$ is null on \emph{each} global plaque: it lies in $E_+$, and that plaque is smoothly foliated by the finer forward velocity leaves, on every one of which $E'_+$ is null. In particular the two open sets of the proposed separation project onto open sets covering the transversal. Their projections cannot overlap, since overlap is open and on every plaque in it both sets have positive relative measure. This contradicts connectedness of the transversal, including when it is a point. Thus arbitrarily small boxes have connected complement of $S$. By \cite[Proposition~2.14(iii)]{Sim2009} and ambient nullity, $S$ is slim. Taking the countable covers described at the start and a slim $F_\sigma$ envelope finishes the proof.
\end{proof}

\section{Box Relative-Velocity Coercivity and Appendix~II Contraction}
\label{sec:coercivity}

In~\cite[Appendix~II]{Sim2009}, the uniform lower bound on relative velocities at collisions along a connected collision graph relies on momentum conservation inside every subcluster, which fails in rectangular boxes because wall reflections flip velocity signs. We overcome this via an exact semi-barycentric kinetic energy conservation law for signed clusters.

\subsection{Semi-barycentric kinetic energy conservation and Box Coercivity}
At a hit $\sigma_\ell=(i_\ell,j_\ell,\eps_\ell)$ write
\[
 a_\ell=\|\tilde v_{i_\ell}(t_\ell^-)-D_{\eps_\ell}
                     \tilde v_{j_\ell}(t_\ell^-)\|,
 \qquad D_{\eps}=\operatorname{diag}(\eps_1,\ldots,\eps_k,1,\ldots,1).
\]
At regular folded hits this equals the physical relative speed.
An untilded velocity difference in this section always refers to
physical velocities, or to the signed difference above up to a
coordinate reflection. Individual speed norms are unchanged by folding.
Only the box axes can be unbalanced.
Let $\emptyset \neq C \subseteq V = \{1,\dots,N\}$ be a ball cluster with total mass $M_C := \sum_{p \in C} m_p$ and $m_{\min}(C) := \min_{p \in C} m_p$. Let $\Sigma = (\sigma_1, \dots, \sigma_n)$ be a finite sequence of non-singular collisions internal to $C$ ($\sigma_\ell = (i_\ell, j_\ell, \eps_\ell)$ with $i_\ell, j_\ell \in C$). Let $U \subseteq \{1,\dots,k\}$ be the set of box axes in which $(G(\Sigma), \eps_s)$ is parity-unbalanced on $C$, and let $B_{\mathrm{ax}} := \{1,\dots,\nu\} \setminus U$ be the complementary set of balanced axes (always containing $\bar{A} = \{k+1,\dots,\nu\}$). For each $s \in B_{\mathrm{ax}}$, fix vertex signs $\tau^{(s)} : C \to \{\pm 1\}$ satisfying $\tau^{(s)}(i_\ell)\tau^{(s)}(j_\ell) = \eps_\ell^{(s)}$ for all $\ell$ (with $\tau^{(s)} \equiv +1$ for $s > k$), and define the signed velocities and barycentric signed velocities
\[
  w_p^{(s)}(t) := \tau^{(s)}(p)\,\tilde{v}_p^{(s)}(t), \qquad \bar{w}_C^{(s)}(t) := \frac{1}{M_C}\sum_{p \in C} m_p w_p^{(s)}(t).
\]
Define the \emph{semi-barycentric velocity vector} $\hat{w}_{p, (C, U)}(t) \in \R^\nu$ ($p \in C$) coordinate-wise by
\[
  \hat{w}_{p, (C, U)}^{(s)}(t) := \begin{cases} \tilde{v}_p^{(s)}(t) & \text{if } s \in U, \\ w_p^{(s)}(t) - \bar{w}_C^{(s)}(t) & \text{if } s \in B_{\mathrm{ax}}, \end{cases}
\]
and the \emph{semi-barycentric kinetic energy}
\[
  \cE_{C, U}(t) := \frac{1}{2}\sum_{p \in C} m_p \|\hat{w}_{p, (C, U)}(t)\|^2.
\]

\begin{lemma}[Exact Conservation of Semi-Barycentric Kinetic Energy]
\label{lem:semi-bary}
Suppose that on $[t_0, t_f]$, the balls in $C$ have no collisions with $V \setminus C$, and every internal collision $\sigma_\ell = (i_\ell, j_\ell, \eps_\ell)$ satisfies $\tau^{(s)}(i_\ell)\tau^{(s)}(j_\ell) = \eps_\ell^{(s)}$ for all $s \in B_{\mathrm{ax}}$. Then:
\begin{enumerate}[label=(\arabic*)]
  \item For every $s \in B_{\mathrm{ax}}$, $\bar{w}_C^{(s)}(t)$ is constant on $[t_0, t_f]$.
  \item $\cE_{C, U}(t) = \frac{1}{2}\sum_{p \in C} m_p \|\tilde{v}_p(t)\|^2 - \frac{1}{2} M_C \sum_{s \in B_{\mathrm{ax}}} (\bar{w}_C^{(s)}(t))^2$ is constant on $[t_0, t_f]$.
  \item If $\|\hat{w}_{p, (C, U)}(t_*)\| \le \Lambda$ for every $p \in C$ at some $t_* \in [t_0, t_f]$, then we have $\|\hat{w}_{p, (C, U)}(t)\| \le \sqrt{M_C / m_{\min}(C)}\,\Lambda$ for every $p \in C$ and all $t \in [t_0, t_f]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~In unfolded coordinates, wall reflections leave every $\tilde{v}_p(t)$ invariant. At an internal collision $\sigma = (i, j, \eps)$ and $s \in B_{\mathrm{ax}}$, $m_i \Delta\tilde{v}_i^{(s)} + m_j \eps^{(s)}\Delta\tilde{v}_j^{(s)} = 0$; multiplying by $\tau^{(s)}(i)$ and using $\tau^{(s)}(i)\eps^{(s)} = \tau^{(s)}(j)$ gives $m_i \Delta w_i^{(s)} + m_j \Delta w_j^{(s)} = 0$, so $\bar{w}_C^{(s)}$ is invariant.

(2)~Expanding $(w_p^{(s)} - \bar{w}_C^{(s)})^2$ and using $(w_p^{(s)})^2 = (\tilde{v}_p^{(s)})^2$ and $\sum_{p \in C} m_p w_p^{(s)} = M_C \bar{w}_C^{(s)}$ gives the Pythagorean identity; both total cluster energy and $\bar{w}_C^{(s)}$ are constant.

(3)~For any $t \in [t_0, t_f]$ and $p \in C$, $\frac{1}{2} m_{\min}(C)\|\hat{w}_{p,(C,U)}(t)\|^2 \le \cE_{C,U}(t) = \cE_{C,U}(t_*) \le \frac{1}{2} M_C \Lambda^2$.
\end{proof}

\begin{theorem}[Box Generalized Proposition~A.9]
\label{thm:box-propA9}
Let $m_{\min} := \min_{1 \le p \le N} m_p$, and $\mu_{\mathrm{ratio}} := \sqrt{M_{\mathrm{tot}}/m_{\min}} \ge 1$. Define $\{K_D\}_{D \ge 1}$ recursively by $K_1 := 0$ and $K_D := \mu_{\mathrm{ratio}}(3K_{D-1} + 1)$ ($D \ge 2$), so that
\[
  K_D = \mu_{\mathrm{ratio}}\,\frac{(3\mu_{\mathrm{ratio}})^{D-1} - 1}{3\mu_{\mathrm{ratio}} - 1} \le (3\mu_{\mathrm{ratio}})^{D-1}.
\]
Let $\emptyset \neq C \subseteq V$ and $U \subseteq \{1,\dots,k\}$. Suppose an isolated orbit segment of $C$ on $[t_0, t_f]$ has a non-singular internal collision sequence $\Sigma = (\sigma_1, \dots, \sigma_n)$ that is connected on $C$, has unbalanced box-axis set $U$, and satisfies $a_\ell \le a$ for all $\ell = 1,\dots,n$. Then with $D := |C| + |U|$,
\[
  \|\hat{w}_{p, (C, U)}(t)\| \le K_D\, a \qquad (\forall\, p \in C,\; \forall\, t \in [t_0, t_f]),
\]
and at the critical time $t_m^-$ where $(C, U)$ first forms, $\|\hat{w}_{p, (C, U)}(t_m^-)\| \le (3K_{D-1} + 1)\,a$ for all $p \in C$ ($D \ge 2$).
\end{theorem}

\begin{proof}
We induct strongly on the rank $D = |C| + |U| \ge 1$. For $D = 1$, $|C| = 1$ and $U = \emptyset$, so $\hat{w}_{p, (C,\emptyset)} \equiv 0 = K_1 a$.

For $D \ge 2$, we have $|C| \ge 2$ and $n \ge 1$. Let $m \in \{1,\dots,n\}$ be the minimal index such that the prefix $\Sigma_m = (\sigma_1, \dots, \sigma_m)$ is connected on $C$ and has unbalanced box-axis set $U$, with $\sigma_m = (i, j, \eps_m)$ at time $t_m$.

\smallskip
\noindent\textbf{Case 1 ($\Sigma_{m-1}$ is disconnected on $C$):} Then $\Sigma_{m-1}$ has exactly two connected components $C = C_1 \sqcup C_2$ ($i \in C_1, j \in C_2$) with unbalanced box-axis sets $U_1, U_2$ satisfying $U = U_1 \cup U_2$ (as the bridge $\sigma_m$ lies on no cycle) and ranks $D_q := |C_q| + |U_q| \le D - 1$. By the induction hypothesis on $[t_0, t_m^-]$, $\|\hat{w}_{p, (C_q, U_q)}(t_m^-)\| \le K_{D_q} a$ for all $p \in C_q$. Glue $\tau_1^{(s)}, \tau_2^{(s)}$ on $s \in B_{\mathrm{ax}}$ so $\tau^{(s)}(i)\tau^{(s)}(j) = \eps_m^{(s)}$. For any $p \in C_1$ and every coordinate $s \in \{1,\dots,\nu\}$, checking the three axis classes $s \in U_1$, $s \in U_2 \setminus U_1$ (writing $w_{p,C_1}^{(s)} = (w_{p,C_1}^{(s)} - w_{i,C_1}^{(s)}) + (w_{i,C_1}^{(s)} - \tau_1^{(s)}(i)\eps_m^{(s)}\tilde{v}_j^{(s)}) + \tau_1^{(s)}(i)\eps_m^{(s)}\tilde{v}_j^{(s)}$), and $s \in B_{\mathrm{ax}}$ (using $\bar{w}_C^{(s)} = \frac{M_{C_1}}{M_C}\bar{w}_{C_1}^{(s)} + \frac{M_{C_2}}{M_C}\bar{w}_{C_2}^{(s)}$) yields
\[
  |\hat{w}_{p, (C, U)}^{(s)}(t_m^-)| \le |\hat{w}_{p, (C_1, U_1)}^{(s)}| + |\hat{w}_{i, (C_1, U_1)}^{(s)}| + |v_i^{(s)} - v_j^{(s)}| + |\hat{w}_{j, (C_2, U_2)}^{(s)}|.
\]
Minkowski's inequality over $s = 1,\dots,\nu$ gives $\|\hat{w}_{p, (C, U)}(t_m^-)\| \le (2K_{D_1} + K_{D_2} + 1)a \le (3K_{D-1} + 1)a$, and symmetrically for $p \in C_2$.

\smallskip
\noindent\textbf{Case 2 ($\Sigma_{m-1}$ is already connected on $C$):} Let $U' \subsetneq U$ be the unbalanced box-axis set of $\Sigma_{m-1}$, so $D' := |C| + |U'| \le D - 1$ and $\|\hat{w}_{p, (C, U')}(t_m^-)\| \le K_{D'} a$. For every newly unbalanced axis $s \in U \setminus U'$, breaking balance forces $\eps_m^{(s)} = -\tau^{(s)}(i)\tau^{(s)}(j)$, whence $|w_i^{(s)} + w_j^{(s)}| = |\tilde{v}_i^{(s)} - \eps_m^{(s)}\tilde{v}_j^{(s)}| = |v_i^{(s)} - v_j^{(s)}|$. Solving $\bar{w}_C^{(s)} = \frac{1}{2}(w_i^{(s)} + w_j^{(s)}) - \frac{1}{2}\hat{w}_{i,(C,U')}^{(s)} - \frac{1}{2}\hat{w}_{j,(C,U')}^{(s)}$ yields, in every coordinate $s \in \{1,\dots,\nu\}$,
\[
  |\hat{w}_{p, (C, U)}^{(s)}(t_m^-)| \le |\hat{w}_{p, (C, U')}^{(s)}| + \frac{1}{2}|\hat{w}_{i, (C, U')}^{(s)}| + \frac{1}{2}|\hat{w}_{j, (C, U')}^{(s)}| + \frac{1}{2}|v_i^{(s)} - v_j^{(s)}|.
\]
Minkowski's inequality gives $\|\hat{w}_{p, (C, U)}(t_m^-)\| \le (2K_{D'} + \frac{1}{2})a \le (3K_{D-1} + 1)a$.

In both cases, Lemma~\ref{lem:semi-bary}(3) propagates $\|\hat{w}_{p, (C, U)}(t_m^-)\| \le (3K_{D-1} + 1)a$ to $\|\hat{w}_{p, (C, U)}(t)\| \le \mu_{\mathrm{ratio}}(3K_{D-1} + 1)a = K_D a$ for all $t \in [t_0, t_f]$.
\end{proof}

\begin{corollary}[Box Relative-Velocity Coercivity]
\label{cor:box-coercivity}
With the constants of Theorem~\ref{thm:box-propA9}, on any normalized ($E = 1/2$, zero periodic momentum) non-singular orbit segment $\widetilde{S}^{[t_0, t_f]} x_0$ in $C = [0, L_1] \times \dots \times [0, L_k] \times \T^{\nu-k}$ ($L_s > 2r$) whose collision graph is connected and parity-unbalanced in every box axis $s \in \{1,\dots,k\}$, there exists a ball-ball collision $\sigma_\ell = (i_\ell, j_\ell, \eps_\ell)$ at time $t_\ell \in [t_0, t_f]$ with
\[
  a_\ell \ge G(m_1, \dots, m_N; k) := \frac{1}{\sqrt{M_{\mathrm{tot}}}\,(3K_{N+k-1} + 1)} \ge \frac{1}{2\sqrt{M_{\mathrm{tot}}}\,(3\sqrt{M_{\mathrm{tot}}/m_{\min}})^{N+k-2}} > 0.
\]
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:box-propA9} with $C = V$ and $U = \{1,\dots,k\}$ ($D = N + k \ge 2$). Then $B_{\mathrm{ax}} = \bar{A}$ has $\bar{w}_V^{(s)} = 0$, so $\|\hat{w}_{p,(V,U)}\| = \|v_p\|$. If $a := \max_\ell a_\ell < G$, then $\|\hat{w}_{p,(V,U)}(t_m^-)\| < M_{\mathrm{tot}}^{-1/2}$ for all $p$, giving $\frac{1}{2} = \frac{1}{2}\sum m_p \|v_p(t_m^-)\|^2 < \frac{1}{2} M_{\mathrm{tot}} \cdot M_{\mathrm{tot}}^{-1} = \frac{1}{2}$, contradiction.
\end{proof}

\subsection{Box Curvature Kick and Appendix~II Contraction Theorem}
\begin{lemma}[Box Curvature Kick --- Explicit Proof of {\cite[Lemma~A.7]{Sim2009}}]
\label{lem:curv-kick}
Let $x_0 = (\tilde{q}_0, \tilde{v}_0^-) \in \partial\widetilde{M}$ be the incoming representative of a single transverse collision
with exactly one active lift on $\partial C_{i,j,\eps}$ (say $(i,j)=(1,2)$) having a non-singular backward orbit (so its unstable curvature operator $B^u(x_0) \ge 0$ is well-defined), with diagonal parity reflection matrix $D_\eps := \operatorname{diag}(\eps_1,\dots,\eps_k, 1,\dots,1)$, relative velocity $u_{\mathrm{rel}} := \tilde{v}_1^- - D_\eps \tilde{v}_2^-$, outward radial unit vector in relative coordinates $\hat{y} \in S^{\nu-1}$, and acute collision angle $\varphi_0 \in [0, \pi/2)$ between $u_{\mathrm{rel}}^+$ and $\hat{y}$. Choose $\hat{w} \in S^{\nu-1}$ with $\hat{w} \perp u_{\mathrm{rel}}$ and $\hat{w} \in \spn\{u_{\mathrm{rel}}, \hat{y}\}$ when independent (in a head-on collision any perpendicular
unit vector suffices), and set $\delta\tilde{q}_0^- := \Phi_{12}(\hat{w}) := (m_1 m_2(m_1+m_2))^{-1/2}(m_2\hat{w}, -m_1 D_\eps \hat{w}, 0,\dots,0) \in L_{1,2,\eps}$ and $\delta\tilde{v}_0^- := B^u(x_0)\delta\tilde{q}_0^-$. Then $\delta\tilde{q}_0^- \perp \tilde{v}_0^-$, $\|\delta\tilde{q}_0^-\| = 1$, and
\[
  \frac{\langle \delta\tilde{q}_0^+, \delta\tilde{v}_0^+ \rangle}{\|\delta\tilde{q}_0^+\|^2} \ge \frac{\|u_{\mathrm{rel}}\|}{r\cos\varphi_0} \ge \frac{\|u_{\mathrm{rel}}\|}{r}.
\]
\end{lemma}

\begin{proof}
Direct calculation confirms $\Phi_{12} : \R^\nu \to L_{1,2,\eps} \subset \cZ$ is a linear isometry with $\langle \Phi_{12}(\xi), \tilde{v}_0^- \rangle = \sqrt{\mu_{12}}\langle \xi, u_{\mathrm{rel}} \rangle$ ($\mu_{12} := m_1 m_2 / (m_1 + m_2)$). The cylinder has radius $R_{12} = 2r\sqrt{\mu_{12}}$, inner unit normal $\Phi_{12}(\hat{y})$, and collision cosine $\cos\varphi = \sqrt{\mu_{12}}\|u_{\mathrm{rel}}\|\cos\varphi_0 > 0$. Since $|\langle \hat{w}, \hat{y} \rangle| = \sin\varphi_0$, projecting $V\delta\tilde{q}_0^- = \Phi_{12}(\hat{w}) + \frac{\langle \hat{w}, \hat{y} \rangle}{\cos\varphi}\tilde{v}_0^-$ onto $L_{1,2,\eps}$ yields squared norm $1 + \tan^2\varphi_0 = \cos^{-2}\varphi_0$. By the reflection formula~\cite[(A.4)]{Sim2009} and $B^u \ge 0$,
\[
  \langle \delta\tilde{q}_0^+, \delta\tilde{v}_0^+ \rangle \ge 2\cos\varphi \cdot \frac{1}{R_{12}} \cdot \frac{1}{\cos^2\varphi_0} = \frac{2\sqrt{\mu_{12}}\|u_{\mathrm{rel}}\|\cos\varphi_0}{2r\sqrt{\mu_{12}}\cos^2\varphi_0} = \frac{\|u_{\mathrm{rel}}\|}{r\cos\varphi_0}. \qedhere
\]
\end{proof}

We write $\|(\delta q,\delta v)\|_q=\|\delta q\|$.
The stable graph $E^s$ on the orthogonal section is the monotone
limit of the backward flat terminal graphs, as in
Lemma~\ref{lem:duality-ht}. Use the reversed definition for $E^u$.
\begin{theorem}[Box Appendix~II Contraction Theorem]
\label{thm:box-appII}
Under Hypothesis~(H), for every $x_0 \in \intr\widetilde{M}$ whose non-singular forward orbit $\widetilde{S}^{(0,\infty)} x_0$ contains infinitely many consecutive box-rich collision blocks and every $L > 0$, there exist a non-collision time $t > 0$ and a nonzero $(\delta\tilde{q}_0, \delta\tilde{v}_0) \in E^s(x_0)$ with $\|D\widetilde{S}^t(\delta\tilde{q}_0, \delta\tilde{v}_0)\| < L^{-1}\|(\delta\tilde{q}_0, \delta\tilde{v}_0)\|$.
\end{theorem}

\begin{proof}
Time-reverse to $-x_0$, pick a box-rich block before $-T_L$ (with $1 + \frac{T_L}{r} G > L\sqrt{1 + 4\eps_0^{-2}}$), apply Corollary~\ref{cor:box-coercivity} and Lemma~\ref{lem:curv-kick} to obtain curvature kick $\ge G/r$ at $-t_0 \le -T_L$, apply~\cite[Prop.~A.5]{Sim2009} for $q$-expansion $\ge 1 + \frac{t_0}{r}G$, step back within $[-t_0 - N_0\eps_0, -t_0]$ to a time $-t$ at distance $\ge \eps_0/2$ from all collisions (by Proposition~\ref{prop:isometry-bfk}(2), where $\|B^u\| \le 2/\eps_0$), and reverse time back.
\end{proof}

\section{Singular flow-outs and the forward sufficiency problem}
\label{sec:ansatz}

We separate the measure question on the singular section from a finite
word problem. The latter concerns the first rise of a neutral dimension
above its generic value. We exclude coincidence
with a singular flow-out by varying the collision times and comparing
the endpoint velocities.

\subsection{Arbitrary-mass unfolded formalism and exact dual neutral space}
For each unfolded symbol $e_l = (i(l), j(l), \eps(l))$, define the relative velocity projection $R_l : \cZ \to \R^\nu$ by $(R_l w)^{(s)} := w_{i(l)}^{(s)} - \eps(l)_s w_{j(l)}^{(s)}$ ($s = 1,\dots,\nu$) and reduced mass $\mu_l := \frac{m_{i(l)} m_{j(l)}}{m_{i(l)} + m_{j(l)}}$.

\begin{lemma}[Relative lifts and their Gram operators]
\label{lem:iso-lift}
For every $u, w \in \cZ$ and $z \in \R^\nu$:
\begin{enumerate}[label=(\arabic*)]
  \item $\ker R_l = A_{e_l} = L_{e_l}^\perp$, and $\iota_l : \R^\nu \xrightarrow{\sim} L_{e_l}$ defined by $\iota_l(z) := \mu_l \sum_{s=1}^\nu z^{(s)} u_{e_l}^{(s)}$ satisfies $R_l(\iota_l(z)) = z$, $\iota_l(R_l w) = P_{L_{e_l}} w$, and $\langle u, P_{L_{e_l}} w \rangle = \mu_l \langle R_l u, R_l w \rangle_{\R^\nu}$.
  \item Every orthogonal reflection $g_l \in \cP_l \cong \RP^{\nu-1}$ across a tangent hyperplane $H_l \supset A_{e_l}$ with unit collision normal $\omega_l \in S^{\nu-1}$ acts by $g_l(w) = w + \iota_l(\rho_{\omega_l}(R_l w) - R_l w)$ ($\rho_{\omega_l}(z) := z - 2\langle \omega_l, z \rangle \omega_l$). Thus $g_l|_{A_{e_l}} = \id$, and $R_l(g_l w) = \rho_{\omega_l}(R_l w)$ is an ordinary Euclidean reflection in $\R^\nu$ independent of the masses.
  \item \emph{(Coordinate-Diagonal Gram Operator Trichotomy):} For any two symbols $e_a = (i_a, j_a, \eps_a)$ and $e_b = (i_b, j_b, \eps_b)$, the composition $R_b \circ \iota_a : \R^\nu \to \R^\nu$ is coordinate-diagonal:
  \begin{itemize}
    \item If $\{i_a, j_a\} \cap \{i_b, j_b\} = \emptyset$, then $R_b \circ \iota_a = 0$.
    \item If $\{i_a, j_a\} \cap \{i_b, j_b\} = \{p\}$ (distinct pairs sharing one ball), then $(R_b \circ \iota_a)(z)_s = \sigma_{a,b}(s)\frac{\mu_a}{m_p} z_s$ ($\sigma_{a,b}(s) \in \{\pm 1\}$), so $R_b \circ \iota_a = \frac{\mu_a}{m_p} D_\sigma$ ($D_\sigma \in O(\nu)$) is a scalar multiple of an orthogonal map.
    \item If $\{i_a, j_a\} = \{i_b, j_b\} = \{i, j\}$ (same pair), then $(R_b \circ \iota_a)(z)_s = z_s$ when $\eps_a(s) = \eps_b(s)$ and $(R_b \circ \iota_a)(z)_s = \frac{m_j - m_i}{m_i + m_j} z_s$ when $\eps_a(s) = -\eps_b(s)$. In particular, $R_b \circ \iota_a$ is scalar-orthogonal when $\eps_a = \pm \eps_b$ (and vanishes when $\eps_a = -\eps_b, m_i = m_j$), and is non-scalar diagonal with entries in $\{1, \frac{m_j - m_i}{m_i + m_j}\}$ under mixed wall parity $\eps_a \neq \pm \eps_b$.
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
In the mass metric $R_l^*z=\sum_s z^{(s)}u_{e_l}^{(s)}$ and
$R_l R_l^*=\mu_l^{-1}I$. Thus $\iota_l=\mu_l R_l^*$, and it is
$\mu_l^{-1/2}\iota_l$ that is an isometry. Reflection in the hyperplane
normal to $\iota_l(\omega_l)$ gives (2). Computing $\mu_a R_b R_a^*$
coordinate by coordinate gives (3), with indices ordered within each pair.
\end{proof}

Let $\Sigma = (e_1, \dots, e_n)$ be a finite collision sequence on an open ball $U_0 \subset \widetilde{M}$, with virtual velocity space $\cM_n := S^{d-1} \times \prod_{l=1}^n \cP_l$, natural projection $\Pi : U_0 \to \cM_n$, $\Pi(x) = (V_0(x); g_1(x), \dots, g_n(x))$, $G_{a \to b} := g_b \cdots g_{a+1} \in O(\cZ)$, and $V_l := G_{0 \to l} V_0$. For the virtual neutral equations we restrict to nonzero relative
velocities at all listed hits. Following~\cite[\S2]{Sim2013}, for $0 \le m \le n$, define the virtual neutral space $N_0(V_0; g_1,\dots,g_m) := \{w \in \cZ : R_l(G_{0\to l-1} w) \parallel R_l(V_{l-1})\ \forall\, 1 \le l \le m\}$ (with empty-prefix convention $N_0(\emptyset) := \cZ$), its time-$m$ image $N_m(V_0; g_1,\dots,g_m) := G_{0\to m}(N_0(V_0; g_1,\dots,g_m))$, and its pointwise dimension $\Delta_m:=\dim N_m$. At a physical point we write $\Delta_m(x)$, and denote the minimum on a connected regular word chart $U$ by $d_m$. This minimum holds off a proper real analytic subset by the minor description of the neutral equations. We write $N_j^{[m]}$ for the neutral space of the prefix through $m$, measured just after $j\le m$, whenever the prefix is ambiguous.

\begin{lemma}[Exact $K_0$-Splitting and Dual Neutral Subspace Formula]
\label{lem:dual-neutral}
Fix $m \in \{1,\dots,n\}$ and $(V_0; g_1, \dots, g_n) \in \cM_n$ with $R_l(V_{l-1}) \neq 0$ for all $l$.
\begin{enumerate}[label=(\arabic*)]
  \item With $N_* := N_{m-1}(V_0; g_1, \dots, g_{m-1})$ and $K_0 := N_* \cap A_{e_m}$, we have
  \[
    N_{m-1}^{[m]} = K_0 \oplus \R V_{m-1} \qquad \text{and} \qquad N_m(V_0; g_1, \dots, g_m) = K_0 \oplus \R V_m.
  \]
  \item For $V \in \cZ \setminus K_0$ and $g = (g_{m+1}, \dots, g_n) \in \prod_{l=m+1}^n \cP_l$ with nonzero relative velocities throughout the suffix, set $\widetilde{L}_l^{(m)}(g) := G_{m \to l-1}^{-1}(L_{e_l}) \subset \cZ$. Then the suffix neutral space $N_{\mathrm{suf}}(V; g) := N_m^{(m+1..n)}(V; g_{m+1}, \dots, g_n)$ satisfies the exact orthogonal duality
  \[
    \bigl(N_{\mathrm{suf}}(V; g)\bigr)^\perp = W_{\mathrm{suf}}(V; g) := \sum_{l=m+1}^n \bigl(\widetilde{L}_l^{(m)}(g) \cap V^\perp\bigr).
  \]
  Hence $\dim\bigl((K_0 \oplus \R V) \cap N_{\mathrm{suf}}(V; g)\bigr) \ge 2 \iff \sum_{l=m+1}^n P_{K_0}(\widetilde{L}_l^{(m)}(g) \cap V^\perp) \subsetneq K_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~$w \in N_*$ lies in $N_{m-1}^{[m]}$ iff $R_m(w) = \lambda R_m(V_{m-1})$ for some $\lambda \in \R$, iff $w - \lambda V_{m-1} \in K_0$; since $g_m|_{K_0} = \id$, applying $g_m$ yields $K_0 \oplus \R V_m$.
(2)~$u \in N_{\mathrm{suf}}(V; g)$ iff for all $l > m$, $R_l(G_{m \to l-1} u) \parallel R_l(G_{m \to l-1} V)$, iff (by Lemma~\ref{lem:iso-lift}(1)) $G_{m \to l-1} u \perp (L_{e_l} \cap (G_{m \to l-1} V)^\perp)$, iff $u \perp \widetilde{L}_l^{(m)}(g) \cap V^\perp$. Since $V \in N_{\mathrm{suf}}(V; g) \setminus K_0$, $\dim((K_0 \oplus \R V) \cap N_{\mathrm{suf}}(V; g)) \ge 2 \iff K_0 \cap W_{\mathrm{suf}}(V; g)^\perp \neq \{0\} \iff P_{K_0}(W_{\mathrm{suf}}(V; g)) \subsetneq K_0$.
\end{proof}

\subsection{Two distinctions concerning the determination of neutral rank}

The following examples concern inferences that might be drawn from the
critical-index construction of~\cite[\S2]{Sim2013}. Its physical leaves
keep the impact normals and relative velocity directions fixed. In the
virtual space one may instead change individual reflections freely.

\begin{example}[Physical leaves and independent reflections]\label{ce:lemma216}
Take three equal masses on a flat two-torus with word
$(12,13,13,23)$. Write $a=v_{12}(t_1^+)$ and use $v_{ij}=v_i-v_j$.
Generically the neutral dimensions through the first three hits are
$3,2,2$. Indeed after the second hit the neutral space is spanned by
$V_2$ and $(a,-2a,a)/3$, and the third hit fixes this latter vector.
Loss of rank at the fourth hit is the condition
\[
                v_{13}(t_2^-)+v_{13}(t_3^+) \parallel a .
\]
This follows by writing $2v_{23}(t_3^+)=
v_{13}(t_2^-)+v_{13}(t_3^+)-2a$. Varying the third virtual reflection
can change the test. Physically the impact position of the second
hit and the outgoing relative direction already fix the next $13$
reflection on a fixed chart. Thus the third reflection adds no leaf
restriction. This distinguishes two notions of determination and leaves
the strict drop at the physical index in~\cite[Lemma~2.16]{Sim2013}
intact.
\end{example}

\begin{example}[An abstract elimination problem]\label{ce:prop214}
Consider two projections of a two-dimensional parameter $w$, represented
by $w$ and $Mw$ with $M$ an invertible $2\times2$ matrix.
For nonzero $p,q$, existence of $w\ne0$ with $w\parallel p$ and
$Mw\parallel q$ amounts to $\det(Mp,q)=0$. The resulting constraint
need not be linear in a parameter entering both $p$ and $q$.
For example take the quarter-turn for $M$ and
\[
 p=\operatorname{diag}(-1/2,3/2)v-v^+/2,\qquad
 q=\operatorname{diag}(1/2,5/2)v+v^+/2 .
\]
For unit $v=(\cos\theta,\sin\theta)$ and unit $v^+$, the condition
$p\cdot q=0$ reads $4\sin^2\theta=(1+v\cdot v^+)/2$. It holds for
non-head-on reflection with $p,q\ne0$ from a circle of radius $R$ with source $(-2R,0)$ relative
to its center, by the impact parameter formula. This calculation
illustrates the need for further structure in a linearity argument.
It establishes neither realizability of the two projections by a
billiard prefix nor a counterexample to~\cite[Proposition~2.14]{Sim2013}.
\end{example}

\subsection{Reduction at the first exceptional prefix}

\begin{lemma}[Endpoint data on a regular prefix]\label{lem:virt-rank2}
Suppose that $\Delta_j=d_j$ throughout $U$ for $j\le m$.
The endpoint map $E_m=(V_0,V_m)$ has constant rank $2d-1-d_m$
on $U$. In a neighborhood of any given trajectory its image is
the same germ as that of the virtual endpoint map. Both maps are
submersions onto this common germ. The space $N_m$ is determined
smoothly by $E_m$. These statements apply to a prescribed list of
transverse incoming hits with strictly positive intermediate flights.
\end{lemma}
\begin{proof}
One can allow positive speed to vary by homogeneity, then restrict
to unit speed. Use fixed-clock variations in the free flights,
taking one-sided limits at the nominal collision times. Transport
the variational vectors to the initial frame by $G_{0\to j}^{-1}$.
In this frame a flight of duration $s$ and a reflection act by
\[
 (p,u)\longmapsto(p+su,u),\qquad
 (p,u)\longmapsto(p,u+\Theta_j p),
\]
where $\Theta_j$ is symmetric nonnegative with range
$W_j=G_{0\to j-1}^{-1}(L_{e_j})\cap V_0^\perp$. Indeed the curvature
form of a cylinder is positive on the transverse spherical directions,
and projection to the tangent plane along the incoming velocity kills
that form exactly on $A_{e_j}+\R V_{j-1}$ before transport.
This is the usual reflection differential
\cite[Appendix~II, (A.1)--(A.4)]{Sim2009}. The time correction to the contact
variation is included in this projection.

For a pure initial position change, the pairing $\langle p,u\rangle$
starts at zero and increases by $s\|u\|^2$ and
$\langle p,\Theta_j p\rangle$ at the respective operations.
It ends at zero if $u$ ends at zero. Thus
$\ker D_q V_m=\bigcap_{j\le m} W_j^\perp=N_0^{[m]}$.
The range, in the final frame, is $N_m^\perp$ by summing the
velocity increments and counting dimensions. Independent variations
of the virtual normals have the same range at a physical tuple.
At every nearby transverse virtual tuple (nonzero normal relative
speed at each prescribed hit) their range is
$G_{0\to m}\sum_{j\le m} W_j=N_m^\perp$, since the derivative of
$\omega\mapsto \rho_\omega u$ maps the tangent sphere isomorphically
onto $(\rho_\omega u)^\perp$ when $\omega\cdot u\ne0$.

Induct on $m$, starting with the diagonal endpoint map at $m=0$.
Every nearby virtual prefix of length $m-1$ has the same endpoint
data and neutral space as some nearby physical prefix by induction.
The dimension after the next hit is
\[
 d_{m-1}+1-\dim R_m(N_{m-1}),
\]
independent of the new reflection. It is therefore $d_m$ on a whole
virtual neighborhood. The rank formulas above now give equal constant
ranks on both domains, including the $d-1$ independent input velocity
coordinates. The physical map factors through the virtual one.
The constant rank theorem, applied with the input velocity retained,
gives equality of image germs. The orthogonal complement in $\cZ$
of the tangent space to a fixed-input slice of this germ is $N_m$.
This also proves the neutral-space assertion and closes the induction.
\end{proof}

\begin{lemma}[First exceptional prefix]\label{lem:phys-crit}
Suppose a smooth analytic hypersurface $K$ in a regular word chart
is contained in $\{\Delta_n>d_n\}$. After shrinking about a generic
point of $K$, there is an $m$ with $1\le m<n$ such that the preceding
lemma applies through $m$, and $K$ is exactly the locus where
$\dim R_{m+1}(N_m)$ is less than its generic value. In particular
there is a smooth local defining function $F(V_0,V_m)$ on the endpoint
image whose pullback has nonzero differential on $K$.
\end{lemma}
\begin{proof}
Choose $m+1$ to be the first prefix with excess dimension generically
on the patch. The first hit alone has constant dimension. Avoid the
proper rank loci of the earlier prefixes on the patch, and the
lower-dimensional strata and intersections of components of the
exceptional set at $m+1$. Locally this proper analytic set is
then exactly $K$, by analytic stratification and equality of dimensions.
Lemma~\ref{lem:dual-neutral}(1) gives the rank test. By
Lemma~\ref{lem:virt-rank2} the test depends only on the endpoints.
In local submersion coordinates its inverse image is a product, so
restriction to a transverse slice gives a smooth hypersurface in the
image. Take a defining function there. This avoids assuming that any
particular minor has a simple zero.
\end{proof}

\begin{lemma}[Removing irrelevant final reflections]\label{lem:endpoint-truncation}
Suppose the exceptional hypersurface in Lemma~\ref{lem:phys-crit}
coincides with a past singular flow-out in the very first free
flight, before any regular hit. After shrinking, there is
an index $1\le h\le m$ and a smooth defining function $F_h$ on the
image of $E_h$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item $F_h(E_h)=0$ defines the physical hypersurface with nonzero
differential. Its virtual pullback defines the same rank test as at
$m+1$, independently of the omitted reflections.
In particular, any virtual path preserving $(V_h,N_h)$ through a
point of that zero set remains in it.
\item Varying $g_h$ alone gives a nonzero derivative of $F_h(E_h)$
in some direction.
\end{enumerate}
\end{lemma}
\begin{proof}
Begin with $h=m$ and the function of Lemma~\ref{lem:phys-crit}.
The test is identical on the two spaces by
Lemma~\ref{lem:virt-rank2}. At any current length $h$, the derivatives
obtained by changing $g_h$ alone vanish simultaneously precisely when
the second endpoint covector annihilates $L_{e_h}\cap V_h^\perp$.
This depends only on the endpoint pair. If nonvanishing occurs anywhere
on the patch, restrict to a neighborhood of such a point. Otherwise
the simultaneous vanishing holds throughout the virtual hypersurface,
since the physical endpoint map covers the common image germ and
the physical zero set is the full inverse image there.

In this latter case the hypersurface is locally a product with the
last reflection chart. Indeed the coordinate vector fields in that
chart are tangent to it, hence their small flows preserve it.
Fix the last reflection at its reference value $g_h^0$. The function
$F_{h-1}(V_0,V_{h-1})=F_h(V_0,g_h^0 V_{h-1})$ defines the shortened
test. Its differential is nonzero on the new endpoint image, since
the frozen slice is transverse to the old hypersurface and the
virtual map factors through $E_{h-1}$. Its physical pullback is
regular by submersivity. Fixing the entire omitted suffix shows
that preserving $(V_{h-1},N_{h-1})$ preserves the test, by iterating
the neutral equations. Reaching length zero would make the physical
hypersurface depend on velocity alone, contradicting
Proposition~\ref{prop:sing-normal}.
\end{proof}

\begin{lemma}[Constant rank at the retained endpoint]\label{lem:fixed-end-rank}
At a generic point of the patch in Lemma~\ref{lem:endpoint-truncation}
the virtual map $(V_h,N_h)$ has locally constant rank on an ambient
neighborhood.
\end{lemma}
\begin{proof}
The map to $V_h$ is a submersion. Consider the derivative of $N_h$
at fixed $V_h$. Its rank is intrinsic to the endpoint pair, since
$N_h$ is a function of that pair and both endpoint maps are
submersions onto the same image. We show separately that its rank
in virtual coordinates is independent of the last reflection.

Use the initial frame of Lemma~\ref{lem:virt-rank2}. Set
$N=N_0^{[h]}$, and for $y\in N$ put
$R_iG_{0\to i-1}y=c_i(y)R_iV_{i-1}$.
The reflection variations have independent coordinates
$\eta_i=G_{0\to i}^{-1}\dot g_i V_{i-1}\in W_i$.
Keeping $V_h$ fixed means $\dot V_0=-\sum_i\eta_i$.
For a section $y$ of $N$, the derivative of its transported value
$G_{0\to h}y$, written in the initial frame, is
$D=\dot y+\sum_i c_i(y)\eta_i$, since $\dot g_i$ annihilates
$A_{e_i}$. Differentiating the parallelism at $i$ and projecting
perpendicularly to the relative velocity gives
\[
 P_{W_i}\left(\dot y+\sum_{r<i}c_r(y)\eta_r\right)
 =c_i(y)P_{W_i}\left(\dot V_0+\sum_{r<i}\eta_r\right).
\]
Consequently
\begin{equation}\label{eq:fixed-end-kernel}
 P_{W_i}D=P_{W_i}\sum_{r>i}(c_r(y)-c_i(y))\eta_r .
\end{equation}
The Grassmannian derivative is zero precisely when these projections
vanish for all $i,y$, since $\sum W_i=N^\perp$.
The spaces $W_i$, $N$ and forms $c_i$ are determined by $V_0$ and
$g_1,\ldots,g_{h-1}$. Thus the kernel dimension, and hence the rank,
are independent of $g_h$.

On a small connected virtual product chart the maximal rank is attained
on an open dense set by analyticity. By the last independence this
set is a product with the $g_h$ chart. The virtual hypersurface
projects submersively onto the other coordinates by part~(b) of
Lemma~\ref{lem:endpoint-truncation}, so it meets the maximal-rank
set in a relatively open dense set. By the endpoint description these
ranks occur on the physical hypersurface as well, on every smaller
patch. Maximal rank persists in an ambient neighborhood.
\end{proof}

\subsection{Translation of the impact times}

Work at a point given by Lemma~\ref{lem:fixed-end-rank}.
For the rest of the argument relabel the retained prefix length
$h$ as $m$ and write $F=F_h$. All neutral spaces and the forms $c_i$
now refer to this shorter prefix, whose neutral dimension is constant
on an ambient chart. Use a free-flight chart
extrapolated back to the clock time of the reference singularity,
now called time zero. This is a chart of oriented rays, so the
extrapolation imposes no regular continuation across that event.
Let $t_i>0$ be the nominal hit times for $1\le i\le m$. For
$y\in N_0^{[m]}$ define the linear forms $c_i$ by
\[
 R_iG_{0\to i-1}y=c_i(y)R_iV_{i-1}.
\]
A displacement $q\mapsto q+sy$ moves the times to $t_i-sc_i(y)$,
preserving all reflected velocities and all $\Theta_i$.
Indeed the relative position at the changed time is the old one,
and the fixed-clock shift on the next flight is $sG_{0\to i}y$.
The relative directions and thus the neutral equations stay fixed. In the position variation $E_m$ stays fixed,
so the whole short segment lies on $K$.

\begin{lemma}[Constancy of the adjoint impulses]\label{lem:shift-impulses}
There is a linear form $c_*$ on $N_0^{[m]}$ such that the singular
time on this segment is $-sc_*(y)$. For every contact $\alpha$ of
the past singularity,
\[
 R_\alpha y=c_*(y)R_\alpha V_0 .
\]
As in Lemma~\ref{lem:virt-rank2}, $W_i$ and $\Theta_i$ are in the
common initial frame. Write $dF=a\cdot dV_0+b\cdot(G_{0\to m}^{-1}dV_m)$ at the endpoint
pair. Extend $F$ smoothly from the endpoint image to the product of
unit spheres and radially by normalization in each variable. The
radial derivatives vanish, so $a,b$ are perpendicular to $V_0$. Here and below the dot in $\cZ$
denotes the mass pairing. Define $j_i\in W_i$ by backward substitution
\begin{equation}\label{eq:shift-back}
 j_i=\Theta_i\left(b+\sum_{r>i}(t_r-t_i)j_r\right).
\end{equation}
Then $j_i$ are unchanged by any of the above position translations,
$\sum_i j_i\ne0$, and
\begin{equation}\label{eq:shift-balance}
 \sum_i (c_i(y)-c_*(y))j_i=0\qquad(y\in N_0^{[m]}).
\end{equation}
\end{lemma}

\begin{proof}
For the fixed-clock variational equations of
Lemma~\ref{lem:virt-rank2}, dual substitution gives the two entries
of the pullback of $dF$ as
\[
 Z=\sum_i j_i,\qquad D=a+b+\sum_i t_i j_i .
\]
In fact an impulse contributes its pairing with the displaced position
at its own time, hence the coefficient $t_r-t_i$ in
\eqref{eq:shift-back}. On the position segment $a,b$ and all frames
are fixed, so $Z(s),D(s)$ are polynomials by the same recursion with
the changed times. By Proposition~\ref{prop:sing-normal} they satisfy
$Z(s)\ne0$ and $D(s)=\tau(s) Z(s)$ with $\tau(s)$ the singular time
in this chart. Thus $\tau$ is rational. For any one of the contacts,
with lifted center $O_\alpha$, it solves
\[
 \|R_\alpha(q+sy)-O_\alpha+\tau(s)R_\alpha V_0\|^2=(2r)^2 .
\]
Work on the regular simple strata with nonzero relative speeds.
A zero relative velocity at a contact imposes at least two independent
velocity equations even before imposing the contact, so its flow-out
can be discarded in surface measure. The quadratic
has constant nonzero leading coefficient, so a rational root is
polynomial by clearing a reduced denominator. Its degree is at most
one by the leading term, and $\tau(0)=0$. The quadratic coefficient
in $s$ now gives the asserted identity at every contact, including
linearity of $c_*$.

Shift the clock to the new singularity, so
$T_i=t_i-s(c_i(y)-c_*(y))>0$ are increasing for small $s$.
In this clock $a+b+\sum_i T_i j_i(s)=0$. Eliminating $b$ from
\eqref{eq:shift-back} gives on $\bigoplus_i W_i$ the system
\[
 (\Theta_i|_{W_i})^{-1}j_i(s)
 +P_{W_i}\sum_r \min(T_i,T_r)j_r(s)=-P_{W_i}a .
\]
Its matrix is $A+sB$ with $A$ positive definite and $B$ symmetric.
Indeed the second term has quadratic form
$\sum_i(T_i-T_{i-1})\|\sum_{r\ge i}j_r\|^2$, where $T_0=0$.
Conjugating by $A^{-1/2}$ and diagonalizing $A^{-1/2}BA^{-1/2}$
reduces each component of $A^{1/2}j(s)$ to $C/(1+s\lambda)$.
It is polynomial, hence constant. Taking the linear coefficient
of $a+b+\sum_i T_i j_i=0$ proves~\eqref{eq:shift-balance}.
\end{proof}

\begin{proposition}[Non-coincidence]\label{prop:multi-bounce}
No open part of a simple past singular flow-out on a connected
regular word chart can be contained in $\{\Delta_n>d_n\}$,
provided the word starts in the very first free flight after
that singularity, with no intervening hit.
\end{proposition}
\begin{proof}
Suppose otherwise and apply Lemmas~\ref{lem:phys-crit}--\ref{lem:shift-impulses}
with the shortening convention above. Differentiate
\eqref{eq:shift-back} along the position translation by $sy$.
The derivative of each $j_i$ vanishes, and
$\ker\Theta_i=W_i^\perp$. Hence
\[
 P_{W_i}\sum_{r>i}(c_r(y)-c_i(y))j_r=0
 \qquad (1\le i\le m,\ y\in N_0^{[m]}).
\]
By~\eqref{eq:fixed-end-kernel} the virtual variation
$\eta_i=j_i$, $\dot V_0=-Z=-\sum_i j_i$ preserves both $V_m$ and
$N_m$ to first order. By Lemma~\ref{lem:fixed-end-rank} it is tangent
to an actual local fiber of $(V_m,N_m)$. This fiber lies in the
virtual zero set by Lemma~\ref{lem:endpoint-truncation}(a). Therefore
$0=dF=-a\cdot Z$. But pairing the positive definite system in
Lemma~\ref{lem:shift-impulses} at $s=0$ with $j$ yields
\[
 -a\cdot Z=\sum_i j_i\cdot(\Theta_i|_{W_i})^{-1}j_i+
 \sum_i(t_i-t_{i-1})\left\|\sum_{r\ge i}j_r\right\|^2>0
 \qquad(t_0=0),
\]
since $Z\ne0$. This contradiction uses a regular defining function
on the endpoint image, irrespective of the orders of vanishing of
the neutral minors.
\end{proof}

\subsection{Surface measure on the non-rich tails}

Work in countably many regular charts from a simple outgoing
flow-out to a rational onset time for an exact forward mode
$\cM=\cM_+$. By Proposition~\ref{prop:sing-normal} and
Lemma~\ref{lem:Q-mono}(1), the transported hypersurface $K$ is
analytic with strictly negative $Q$. Thus intersections with velocity
hyperplanes or zero internal speeds are surface-null, by transversality
or dimension. We can take all internal speeds positive. The empty
alphabet gives a null set by the free-ray argument of
\S\ref{sec:induction}, including the pair resonances for two balls.
The regular chart maps preserve surface-null sets in both directions.

\begin{lemma}[Projection onto the internal factors]\label{lem:mode-projection}
Suppose the restriction to $K$ of each individual projection onto a
normalized internal factor of \S\ref{subsec:reduced-dynamics} is a
submersion. Then the points in this chart realizing the mode have
surface measure zero in $K$.
\end{lemma}
\begin{proof}
Use the product coordinates of \S\ref{subsec:reduced-dynamics}, with
horizontal local lifts in position, so smooth volume is equivalent to
product volume. By submersivity and the induction hypothesis, at surface
almost every point of $K$ all the normalized factors individually
admit their usual strong stable plaques. The augmented graph there is
transverse to $K$ by Lemma~\ref{lem:Q-mono}(2). Thus a direction in
one of the following spaces is transverse: a translation, a lifted
factor flow or a lifted strong stable tangent space of a single
factor. By the gap between the target and the admissible domain,
a point realizing the mode has every sufficiently small such plaque
in $F'_+(\cM,0)$. Indeed a visit to the target from a nearby point
of the same plaque would force penetration from the given point,
by the forward position bound of \S\ref{subsec:reduced-dynamics}.
For a smooth transverse translation or factor flow, a positive
surface measure set would sweep out positive volume in $F'_+$,
contrary to its ambient nullity.

For a transverse strong stable space, write $x$ for that one normalized
factor and use complementary smooth coordinates $(w,s)$ with $s$ scalar.
The projection to $x$ being submersive, $K$ has local equation
$s=f(x,w)$. Surface measure is equivalent to $dx\,dw$. The scalar
can be a speed parameter: when moving \emph{on} a plaque all
parameters are fixed, and normalization makes the plaque in $x$
independent of them. For almost every $w$, disintegrate $dx$ along
a measurable partition into short stable pieces $P$ in this factor.
We use only absolute continuity of the conditional measures with
respect to plaque volume in the ordinary ambient factor
\cite[Part~II]{KS1986}, applied to the smaller billiard with
singularities as in \cite{CH1996}. Work in countably many local
stable charts and subdivide pieces so that the position bound
holds between any two points on the piece, uniformly on the
relatively compact parameter chart. Restriction to measurable
subsets of the pieces preserves the needed absolute continuity.

Write $\lambda_P$ for the conditional probability on $P$. Fubini
applied to the null set $F'_+$ gives, for almost every $P$,
\[
   \lambda_P\{x'\in P:(x',w,s)\in F'_+\}=0
             \quad\text{for Lebesgue-a.e. }s .
\]
If $(x,w,f(x,w))$ realizes the mode, the left side at $s=f(x,w)$
is one. Hence $f(x,w)$ belongs to a fixed null subset of the line
for this $P,w$. At every point under consideration the derivative
of $f(\cdot,w)$ along the plaque is nonzero, by transversality.
The inverse image of that null set on the noncritical part has zero
plaque volume by the submersion theorem, hence zero $\lambda_P$
measure. Integrating proves the assertion. This uses no absolute
continuity assertion for a foliation restricted to $K$.
\end{proof}

The rank of each restricted projection is maximal off an analytic
surface-null subset unless it is deficient throughout a connected
patch. In the latter case the kernel of the ambient projection is
tangent to $K$. In local product coordinates $K$ is then the full
inverse image of a hypersurface in that one normalized factor, by
the constant rank theorem. This case can occur for at most one
factor, since the corresponding ambient coordinate projections
are independent.

\begin{lemma}[Disconnected tails]\label{lem:disconnected-tail}
If $\cM$ has at least two clusters, the set in $K$ realizing $\cM$
has zero surface measure.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:mode-projection} we need only the full inverse image
case. Denote by $A$ the cluster containing the distinguished factor
and take any other cluster $B$. Undo the overall speed normalization
by adjoining positive scale, and restore the common periodic position
and velocity by adjoining a common translation and a Galilean drift.
These operations preserve collision avoidance up to time rescaling.
They give local product coordinates with smooth positive densities,
by orthogonal splitting and polar coordinates. The equation on the
normalized internal factor of $A$ is unchanged. In particular all
the initial data of $B$ are now free, independently of those of $A$,
up to open restrictions.

Run $A,B$ in isolation with all their own internal collisions allowed.
On a trajectory realizing the mode these motions agree with the
cluster trajectories. We claim that for almost every initial state
of $B$, the positions visit each nonempty open configuration set
with positive time frequency. For a singleton this is the almost
everywhere irrational linear flow on the unfolded torus. Otherwise
use the induction hypothesis for the full isolated $B$ system,
whose number of balls is smaller. At fixed positive internal speed
its base modulo periodic translations is weakly mixing. For almost
every periodic drift the entire extension is ergodic by the reversal
and Fourier argument of \S\ref{subsec:reduced-dynamics}, now using
the countably many nontrivial characters of the common periodic
translation torus. Each excludes one proper hyperplane. For trivial
translation group the base conclusion suffices. Birkhoff's theorem
on a countable basis proves the claim. As the property is invariant
under common positive velocity scaling of $B$, it holds for almost
every choice of positions and unit velocity direction of $B$.

Fix the motion of $A$ and such initial data of $B$ apart from its
speed multiplier $s>0$. Choose times $t_i\to\infty$ at which one
center of $A$ approaches a point $p$ in the folded container.
There is a nonempty open position set of $B$ with some ball within
$r/2$ of $p$. To see this when any speed realizes the mode, take
a regular interior configuration of the whole system at a sufficiently
late $t_i$, and retain $|B|$ centers including the chosen one of $A$.
All radii are equal, so these centers give an interior configuration
for $B$ after relabeling. If no speed realizes the mode there is
nothing to prove. Times can be chosen in free-flight interiors and
off folds, or the configuration perturbed slightly away from folds.

Let $\chi(t)$ indicate this position set for $B$ at scale one and
write $\rho>0$ for its time frequency, taking a basis set inside it.
For any interval $0<u<v$,
\[
 \frac{1}{v-u}\int_u^v\chi(st_i)\,ds
 =\frac{1}{(v-u)t_i}\int_{ut_i}^{vt_i}\chi(t)\,dt
 \longrightarrow \rho .
\]
Every speed counted by $\chi(st_i)$ for sufficiently large $i$
gives strict intercluster overlap in the isolated motions, so it
cannot realize the mode. The realizing speeds thus occupy at most
a fraction $1-\rho$ of every such interval. Lebesgue differentiation
gives nullity in $s$, and Fubini gives the required surface nullity.
\end{proof}

\paragraph{The connected case.}
We now prove the following property of a smaller
system, with velocity normalized in that system and position sets
taken in its admissible interior.
\begin{quote}
$\mathrm{(T)}$ On each simple outgoing singular flow-out, surface-almost
every regular forward orbit with a finite sufficient forward window
visits each nonempty open position set at arbitrarily large times.
\end{quote}
It suffices to test a countable basis. This assertion concerns the
actual flow, without deleting any of its collisions or prescribing a
fictitious history. It is stronger than ambient ergodicity alone.

The next two lemmas prove this property. Compare the transversal
arguments of \cite[proof of Theorem~6.1, pp.~545--546]{Sim1992I}
and \cite[proof of Lemma~5.1]{Sim1999}. We use only finite-time
fields for the trace on the singular surface. The Jacobi length
estimate \eqref{eq:unsync-q} and semialgebraic tube estimate
\eqref{eq:cad-collar} used here and in Section~\ref{sec:induction}
are elementary auxiliary estimates in the proof of
Theorem~\ref{thm:closed-wall}. Neither estimate uses its ergodic
hypotheses or its conclusion.

\begin{lemma}[Divergence on regular forward charts]\label{lem:stable-div}
Let $U$ be a relatively compact free-flight chart on a unit-speed
surface of a semidispersing billiard with finitely many circular
cylinders, positive radii, and the uniform finite-time collision bound.
Suppose $\overline U$ has a common regular sufficient forward window
$[0,L]$ with fixed word and free-flight margins at both endpoints.
Let $e=e(q,v)\perp v$ have bounded $C^1$ norm. For any regular
horizon $T>0$ ending in free flight, let $-B^{(T)}$ be the initial
slope obtained by pulling back the terminal flat graph and put
$X_T=(e,-B^{(T)}e)$. There is one $G\in L^1(U)$ such that on a
full measure subset of $U$
\[
                |\operatorname{div} X_T|\le G
\]
for every such $T$. Divergence is with respect to Liouville volume on
each smooth piece, without the jumps across its boundary.
Furthermore for any graph tangent with spatial component perpendicular
to the velocity, the spatial norm contracts
by a factor at most $\theta<1$ through every complete visit window
$[s,s+L]\subset[0,T]$ with $S^s x\in U$. Here and in the proof
$S$ denotes the flow of the system under consideration.
\end{lemma}

\begin{proof}
Use local Euclidean coordinates in the mass metric. We allow radial
velocity variations in the differential. Free flight and passage
through a transverse hit have the respective matrices
\[
 \begin{pmatrix} I&\ell I\\0&I\end{pmatrix},\qquad
 \begin{pmatrix}R&0\\RK&R\end{pmatrix},
\]
where $R$ is the orthogonal reflection and $K\ge0$ is the kick in
the incoming frame. At a cylinder of radius $\rho$ with normal
space $E$, unit radius normal $n$, and incoming velocity $v^-$, set
$u=P_Ev^-$, $c=-n\cdot u>0$, and
\[
        Y(p)=P_Ep+\frac{p\cdot n}{c}u,\qquad
        p\cdot Kp=\frac{2c}{\rho}\|Y(p)\|^2 .
\]
Here $c$ is the normal speed in unit-speed mass coordinates.
It is the cosine for the full configuration velocity.
The time correction is $(p\cdot n)/c$, and the derivative
of the normal is $Y(p)/\rho$. Differentiating the reflection law
and returning to the fixed clock gives the displayed kick.
In particular $Kv^-=0$ and $\|K\|\le C\|u\|^2/c$.

Positive slopes transported forward and magnitudes of negative slopes
transported backward remain nonnegative. A free flight acts by
$H\mapsto H(I+\ell H)^{-1}$ and a reflection adds a nonnegative
kick after the appropriate frame change. These operations preserve
the order of quadratic forms. In particular a graph pulled back from
a flat terminal graph is everywhere nonpositive up to that horizon.
For its fixed-clock tangent $(p,w)$ the quantity $E_0=-p\cdot w$
is nonnegative and nonincreasing: losses in flight and at reflection
are $\ell\|w\|^2$ and $p\cdot Kp$, respectively. Also
$d\|p\|^2/dt=-2E_0$ in flight and the position norm is continuous
at impacts. On the orthogonal complement of the velocity the
backward flat slope magnitude across $[0,L]$ is uniformly positive
at the start, and the forward flat slope is uniformly positive
at the end. Indeed zero pairing at both ends forces every loss
to vanish, giving a neutral position variation, and compactness
makes the bounds uniform. Comparison on the initial free-flight
margin now gives the claimed contraction for any longer horizon.
For example on a shorter fixed initial subinterval the backward
slope magnitude is at least $\kappa I$ on the transverse space
for some $\kappa>0$, so the spatial norm decays there at least as
fast as $\exp(-\kappa t)$. Orthogonality to velocity is preserved.

\emph{A formula for the divergence.}
Write $V_T$ for the final velocity, $C_T=D_vV_T$, $J_T=|\det C_T|$.
The matrix $C_T$ is invertible: with $p(0)=0$ and $w(T)=0$ the
pairing identity forces the Jacobi field to vanish. Radial variation
$v$ is mapped to $V_T$, and transverse velocity variations to transverse
ones. Thus $J_T$ is also the spherical Jacobian. In coordinates
$(q,V_T)$ Liouville density is proportional to $J_T^{-1}$ and the
field is $(e,0)$. Consequently
\[
 \operatorname{div}X_T
   =\operatorname{tr}(D_q e-D_v e\, B^{(T)})-X_T\log J_T .
\]
The first term is bounded by the initial free-flight margin.
We estimate the second by differentiating the matrix product
one impact at a time, including the changes in both adjacent
flight lengths caused by that impact.

\emph{Contribution of a single hit at time $t$.}
Write $P=D_v q(t^-)$ and $A=(D_v v(t^-))P^{-1}$ for the position
matrix and slope of the incoming point-source front. The first
positive flight makes $P$ invertible, and subsequent flights and
reflections preserve invertibility. Write the terminal velocity
variation from just after the hit as $C(w^++B p^+)$, so $B$ is
the future backward slope magnitude. Put
\[
          D=R^* B R,\qquad H=A+K+D .
\]
Then $C_T=C R H P$. In particular $H$ is positive definite since
$A\ge t^{-1}I$ by comparison with free propagation of the point
source. Use a dot for differentiation along $X_T$, with $\dot t$
the change of this hit time. In this contribution alone the preceding
flight varies by $\dot t$ and the next by $-\dot t$, so
\[
 \dot P=\dot t\, A P,\quad \dot A=-\dot t\, A^2,\quad
 \dot C=-\dot t\,C B,\quad \dot B=\dot t\, B^2 .
\]
For $\Omega=\dot R^* R$ the remaining rotation term in $\dot D$
is $[\Omega,D]$. The contribution to $X_T\log J_T$ is therefore
\begin{equation}\label{eq:det-impact}
 \operatorname{tr}\!\left(H^{-1}(\dot K+[\Omega,D])\right)
       +\dot t\,\operatorname{tr}\!\left(H^{-1}K(A-D)\right).
\end{equation}
Here we combined $\operatorname{tr}(A-D)$ and
$\operatorname{tr}(H^{-1}(D^2-A^2))$ using $H=A+K+D$ and
the zero trace of a symmetric times a skew-symmetric matrix.
In $\dot K,\dot R$ one takes the actual variations of the incoming
velocity and the contact normal. Each matrix factor and each
flight length derivative in the original product is thereby counted
with its full derivative.

\emph{Local bounds.}
Choose $\delta>0$ smaller than both $L$ and the initial free-flight margin, with
the number of hits in any time interval of length $2\delta$
bounded by $M$. On a two-sided regular orbit let $\gamma$ be the
minimum of $1$ and all full normal speeds in $[t-\delta,t+\delta]$.
We have
\[
       \|A\|+\|B\|+\|K\|\le C_1/\gamma .
\]
In the preceding $\delta$ there is a free interval of length at least
$\delta/(M+1)$, after which the forward slope is bounded by its
reciprocal plus at most $M$ kicks. The backward estimate uses the
next $\delta$, or the flat terminal data if closer. Constants in
what follows depend on the chart and the billiard, independently
of the horizon.

Let $s$ be the start of a completed visit window with $s+L\le t$,
or take $s=0$ if none is available. Set $\ell=t-s$ and
$P_0=\|p(s)\|$ for the stable field starting at $X_T$.
Then $\ell\ge\min(L,\delta)>0$, and
\[
 \|H^{-1}|_{(v^-)^\perp}\|\le C_2\ell,\qquad
 \|p(t^-)\|\le P_0,\qquad E_0(t^-)\le P_0^2/(2\ell).
\]
For the first estimate use the positive forward flat slope at the
end of the visit window and compare from there with free propagation.
When $s=0$ use $A\ge t^{-1}I$. The energy bound follows by integrating
the spatial norm identity and using monotonicity. Since
$w(t^-)=-(K+D)p(t^-)$ and the energy covers the kick, these imply
\begin{equation}\label{eq:stable-hit-bounds}
 \|\dot u\|+\|\dot n\|\le C_3 P_0/\sqrt{\ell\gamma},\qquad
 |\dot t|\,\|u\|\le C_3 P_0(1+1/\sqrt{\ell c}) .
\end{equation}
Indeed $\|w(t^-)\|^2\le\|K+D\|E_0(t^-)$,
$\dot n=Y(p(t^-))/\rho$ and $\dot t\,u=Y(p(t^-))-P_E p(t^-)$.

We bound~\eqref{eq:det-impact} by $C_4 P_0\gamma^{-3/2}$.
For clarity, $K,D$ kill $v^-$ and $Av^-=v^-/t$.
The radial diagonal entry of $[\Omega,D]$ is zero, and that of
$\dot K$ vanishes by differentiating
$K v^-=0$. Thus in every trace in~\eqref{eq:det-impact} we may use the transverse bound
on $H^{-1}$. Since
$\|H^{-1/2}M\|\le\sqrt{\|M\|}$ for $0\le M\le H$,
the rotation term is bounded by
$2d\|H^{-1/2}|_{(v^-)^\perp}\|\,\|\Omega\|\sqrt{\|D\|}$
with $\|\Omega\|\le 4\|\dot n\|$.
The time term is bounded by
$d|\dot t|\sqrt{\|K\|}(\sqrt{\|A\|}+\sqrt{\|D\|})$.
Both have the asserted bound by~\eqref{eq:stable-hit-bounds}
and $\sqrt{\|K\|}\le C\|u\|/\sqrt c$.

To bound $\dot K$, take any transverse $z$ with $z\cdot Hz=1$,
held fixed when differentiating. Then $\|z\|\le C\sqrt\ell$,
$\|Y(z)\|\le C/\sqrt c$, and for $\alpha=(z\cdot n)/c$,
$|\alpha|\|u\|\le C(\sqrt\ell+1/\sqrt c)$.
Differentiating $n\cdot Y(z)=0$ and $Y(z)=P_E z+\alpha u$ gives
\[
 \sqrt c\,\|\dot Y(z)\|
 \le \frac{\|u\|}{\sqrt c}\|Y(z)\|\|\dot n\|
       +\left(\frac{\|u\|}{\sqrt c}+\sqrt c\right)|\alpha|\|\dot u\|
 \le C P_0\gamma^{-3/2}.
\]
Here $c\le\|u\|\le1$ and \eqref{eq:stable-hit-bounds} were used.
Also $|\dot c|/c\le C P_0\gamma^{-3/2}$. Differentiating
$2c\|Y(z)\|^2/\rho$ proves the required bound on $|z\cdot\dot K z|$.
Summing on a transverse $H$-orthonormal basis finishes the estimate.

\emph{An integrable bound for the whole sum.}
Fix a sampling time $a>L$ and let $F=S^a$. Set
$g(x)=\sum_{0<t_i\le a}\gamma_i^{-3/2}$, where $\gamma_i$ is the
above local minimum at hit $i$. This belongs to $L^1$:
bound each maximum of inverse powers by a sum over neighboring
hits, count each neighbor at most $M$ times, and integrate the
collision sum on $[-\delta,a+\delta]$ by the usual flux formula.
The angular integral has weight $c\,c^{-3/2}$ against spherical
area, finite at grazing. Singular trajectories are ambient null
and can be omitted.

Write $n_0=0<n_1<\cdots$ for successive visit indices of $F$ to
$U$ from $x\in U$, finite almost everywhere by recurrence.
For a hit in a block $(na,(n+1)a]$, with $n_k\le n<n_{k+1}$,
use $s=n_{k-1}a$ when $k\ge1$, and $s=0$ otherwise. This guarantees
a completed previous window when $k\ge1$ and
$P_0\le\|e\|_\infty\theta^{\max(k-1,0)}$, since all earlier sampled
windows are disjoint and complete.
Thus a constant times
\[
 1+\sum_{k\ge0}\theta^{\max(k-1,0)}
          \sum_{n=n_k}^{n_{k+1}-1}g(F^n x)
\]
dominates all the divergences. By invariance of the induced
return map and the disjoint levels up to first return, the integral
over $U$ of each inner sum is at most $\int g\,d\mu$ for Liouville
measure $\mu$. The geometric sum converges.
\end{proof}

\begin{lemma}[Flux through future cuts]\label{lem:cut-flux}
Work in an unfolded member of the family under (H), with the
simple and higher-codimension incidence strata described in
Section~\ref{sec:unfolding}. Use the chart $U$, window $[0,L]$, contraction factor $0<\theta<1$
and field $X_T=(e,-B^{(T)}e)$ of Lemma~\ref{lem:stable-div}.
Take $e$ to be the orthogonal projection of a fixed spatial vector
onto $v^\perp$. Let $K$ be a smooth patch of a simple outgoing
singular flow-out in $U$, with $Q<0$. For any fixed open position
ball in the interior of the billiard domain, surface-almost every point of $K$ visits that ball arbitrarily
late, provided the ambient flow is ergodic.
\end{lemma}
\begin{proof}
Take Liouville volume in flat mass coordinates times spherical area,
ignoring its constant normalization. For each fixed $T>L$, the
cuts of the regular histories through $T$ have two types:
a first singularity at $0<t\le T$, or a regular collision exactly
at $T$. We include the second type because the flat terminal
condition changes across it. In a bounded time the collision bound
and the finite list of possible lifts give a finite semialgebraic
stratification. At codimension one it is enough to use smooth
portions of those cuts and the two one-sided traces. We first give
a bound on the \emph{absolute} normal flux of each trace of $X_T$.

\emph{A summable weight.}
Parameterize a cut backwards from an incoming state $\zeta$ by
$x=\widetilde S^{-t}\zeta$, using the regular history strictly
before that event. Stop a backward ray at its first earlier
singularity. For as long as this history exists set
\[
 A_\zeta(t)=\int_0^t\mathbf1_U(\widetilde S^{-s}\zeta)\,ds,
 \qquad a=-\frac{\log\theta}{2L}>0.
\]
The position part of the fixed-time image of $X_T$ just before
the event has norm at most
\begin{equation}\label{eq:cut-weight}
 C\exp(-a A_\zeta(t)).
\end{equation}
Indeed group possible starts of full $L$-windows in $U$ along the
regular history into consecutive bins of length $L$, omitting
the final $L$ units. At least $(A_\zeta(t)-L)/L$ bins are occupied.
Taking the more numerous parity of bins and choosing one start in
each gives disjoint window interiors. Use starts strictly before
$t-L$. All finitely many visits so chosen persist on nearby histories
by openness. Between these intervals spatial length does not increase.
To pass to the cut, first transport to a fixed free time just before
the event and then extrapolate in that last free flight to the
nominal event time. Taking the free time to the event proves
\eqref{eq:cut-weight} for either trace, regardless of the continuation
on that side. In particular,
\begin{equation}\label{eq:cut-sum}
 \int_{\{t:\,\widetilde S^{-t}\zeta\in U\}}
       e^{-a A_\zeta(t)}\,dt\le 1/a
\end{equation}
by absolute continuity of $A_\zeta$, also on a finite backward ray.

\emph{Incidence coordinates.}
At a simple singularity $\zeta=(q,v)$ the parameters are $\zeta$
in the incoming codimension-two stratum and the elapsed time $t$.
Write $d\sigma$ for smooth area on that stratum, taken in ambient
position and velocity coordinates. The pullback of absolute flux is
bounded by
\[
 C e^{-a A_\zeta(t)}\mathbf1_U(\widetilde S^{-t}\zeta)
       \,d\sigma(\zeta)\,dt.
\]
To verify this formula at a given parameter value $t_*$, apply the
fixed time-$t_*$ map to the flux determinant, using the smooth
incoming extension of the last flight. This map has volume Jacobian
one. Locally the cut parameters then map to
$(q+(t_*-t)v,v)$. At $t=t_*$ their columns are an orthonormal
frame of the incoming stratum and $(-v,0)$. The area of this frame
is at most one. Its unit normal is $(n,0)$, where $n$ is the unit
contact normal at tangency or the unit combination of the contact
normals perpendicular to $v$ at a double hit. Thus the remaining
column contributes at most the norm in \eqref{eq:cut-weight}.
This uses no division by an incidence cosine. The incoming area
is finite by compact semialgebraic stratification. Pushing the
displayed bound forward to $U$, summing over incoming strata and
allowing for both sides gives, by \eqref{eq:cut-sum}, a single
finite measure $\Lambda$ dominating the singular-cut flux for
\emph{all} $T$. There is no multiplicity from the future after
the first singularity. Each regular prehistory is unique and the
two traces suffice. Furthermore $\Lambda(K)=0$: on every smooth
regular history the future cut has $Q>0$ and meets $K$
transversely, and the incidence parameterization has full
hypersurface rank there. The exceptional strata cost zero area.

For terminal regular collisions one uses the incoming codimension-one
contact section, with area $d\sigma_0$ and fixed $t=T$. The same
volume-preserving change sends the cut to that section, whose normal
is again purely spatial. The total absolute flux of both traces
is therefore bounded by
\[
 H(T)=C\int \mathbf1_U(\widetilde S^{-T}\zeta)
       e^{-aA_\zeta(T)}\,d\sigma_0(\zeta),
\]
taking the integrand zero past the available backward ray.
The section has finite area. By \eqref{eq:cut-sum} and Tonelli,
$\int_L^\infty H(T)\,dT<\infty$. Choose $T_j\to\infty$ with
$H(T_j)\to0$.

\emph{A one-sided trace estimate.}
On a small tubular chart about a point of $K$ take signed distance
$d_K$ with unit conormal $(z,w)$ there. Choose the fixed vector
defining $e$ to be the velocity entry $w$ at the central point.
Then
\[
 X_T d_K\le -c<0
\]
on a smaller tube for all regular $T>L$. At the center this follows
from $\langle z,w\rangle<0$ and $B^{(T)}\ge0$. The extension uses
only the uniform bound on $B^{(T)}$ from the initial free length.
Take $0\le\chi\le1$ smooth with compact support in this tube.

Choose a Lipschitz position bump $0\le g\le1$ supported in the
specified ball and equal to one on a smaller ball. It may be
chosen piecewise polynomial in flat charts. For a fixed integer
$b>0$ and $T>b$ put
\[
 f_T(x)=1-\max_{b\le t\le T}g(q_t(x)).
\]
On each regular cell $f_T$ is locally Lipschitz and
$|X_T f_T|\le C$ almost everywhere, uniformly in $T$.
Indeed along short integral curves of $X_T$ the position variation
is bounded simultaneously at every $t\le T$ by the initial spatial
length, even at unsynchronized regular hits, as in
\eqref{eq:unsync-q}. Taking a maximum preserves this Lipschitz
bound. The product $\chi f_TX_T$ therefore has ordinary divergence
bounded on the cells by $C(1+G)$ for a \emph{single} $G\in L^1(U)$
by Lemma~\ref{lem:stable-div}. Its cut flux is bounded by the
preceding estimates since the scalar traces have magnitude at most one.

For precision, on a smooth cut chart the integration by parts formula
with these traces follows by cutting off in a layer of thickness
tending to zero on each side and using bounded convergence in normal
coordinates. The one-sided limits used here exist almost everywhere:
the fixed-word slopes and the position maximum are semialgebraic on
each cell, and bounded near the cut. The smooth multiplier $\chi$
does not affect this fact. Lower-dimensional strata may first be
removed with cutoffs of derivative $O(1/\eta)$ in their
$O(\eta)$-neighborhoods, which have volume $O_T(\eta^2)$ by the
finite graph argument of \eqref{eq:cad-collar}. Their contribution
vanishes for each fixed $T$ before taking any long-time limit.
Equivalently, the distributional divergence is the cell divergence
plus the signed jumps of normal flux. No bound on derivatives
tangential to the cut is needed.

Integrate on the positive side, with weight
$(1-d_K/\rho)_+$ for $d_K>0$. The boundary flux on $K$ has one
sign. The finite future singular cuts meet $K$ transversely. So
do the regular terminal cuts: their purely spatial normal at the
terminal time need not annihilate the flow, but the terminal hit
time varies with derivative $-1$ along the flow on $K$.
Thus almost every boundary point for fixed $T$ is a regular trace.
One can obtain the boundary term by increasing the weight linearly
from zero to one on $0<d_K<\eta$ and letting $\eta\downarrow0$.
Writing $U_\rho=\{0<d_K<\rho\}$ within the tube, we obtain
\[
 c\int_K\chi f_T\,d\mu_1
 \le C\int_{U_\rho}(1+G)\,d\tilde\mu+
 \frac C\rho\int_{U_\rho} f_T\,d\tilde\mu+
 \Lambda(U_\rho)+H(T).
\]
First let $T=T_j\to\infty$ at fixed $\rho$. The second term
vanishes by ambient ergodicity, recurrence and bounded convergence.
Next let $\rho\downarrow0$. Both remaining terms vanish by
integrability and finiteness. The surface integral dominates the
$\chi$-weighted area of those regular points avoiding the ball
after $b$. A countable choice of charts, cutoffs and $b$ proves
the assertion.
\end{proof}

By a countable cover by regular sufficient windows and a countable
basis of position balls, Lemma~\ref{lem:cut-flux} gives
$\mathrm{(T)}$ in each smaller system under the induction hypothesis.
The free observation time can be chosen in the initial flight
strictly before the first hit of the sufficient window.

\begin{lemma}[Reduction to smaller singular sections]\label{lem:connected-tail}
Assume $\mathrm{(T)}$ for the strictly smaller systems. On a simple
outgoing singular flow-out the set of regular non-sufficient forward
orbits with a connected non-rich exact tail mode is surface-null.
\end{lemma}
\begin{proof}
We may discard a surface-null set so that \emph{each full prefix
starting just after the singularity} has its generic neutral dimension.
In fact on each of countably many regular prefix charts the exceptional
set is given by analytic minors. Positive surface measure would force
identical vanishing on a connected analytic flow-out patch, contrary
to Proposition~\ref{prop:multi-bounce}. This assertion has not been
made for suffixes.

First suppose the exact mode has balanced axes $B\ne\emptyset$.
Use the signs of that mode to make all retained parities positive on
$B$. Let $A$ be the space of common translations in those axes, after
the original periodic reduction. Away from zero internal speed write
$V$ for the velocity at onset. Take a regular tail block starting at
onset long enough to be generically sufficient in the smaller internal
factor. Such a block exists by exactness and
Corollary~\ref{cor:rich-suff}. On a dense open ambient set its neutral
space at onset equals $A+\R V$. The neutral space of the full prefix
ending with that block, measured at onset, is contained in it. This
inclusion persists at our point: the full space varies continuously
there by its generic rank, and $A+\R V$ has constant dimension.
In particular non-sufficiency of the full forward orbit gives a
nonzero $W\in A$ neutral through the whole prefix, since the velocity
itself is neutral.

If $B$ consists of all $\nu$ axes, they are all boxed. The submersive
case is settled by Lemma~\ref{lem:mode-projection}. In the inverse
image case unnormalize the speed, so with the internal motion fixed
we may vary the common drift $b$ freely in $\R^\nu$, with a smooth
positive density. The common position can be fixed in a local lift.
At time $t$ the relative coordinate for the omitted all-negative
parity of balls 1 and 2 is $p(t)+2tb$ on the doubled torus, with $p$
independent of $b$. In every fixed bounded box of drift values, the
fraction placing this coordinate inside a fixed small ball about
zero of radius less than $2r$ tends to the positive Haar fraction of
the ball as $t\to\infty$, uniformly in $p(t)$. Indeed tile the dilated
box by fundamental cells and bound the discarded boundary fraction.
These parameters cannot realize the mode. Lebesgue differentiation
and Fubini prove nullity.

Otherwise every collision has at least one coordinate outside $B$.
We can assume the relative velocity at each of the finitely many
pre-onset impacts has nonzero projection on that coordinate. The
exception is a velocity hyperplane in an adjacent regular flight and
the transported conormal has strictly negative $Q$ there. At the last
such impact $R_i W$ is supported on $B$ and is parallel to the relative
velocity, so $R_iW=0$. The reflection fixes $W$. Iterating backwards
shows that every axis in the nonempty support of $W$ has positive
parity at \emph{every} regular hit since the singularity. Select one
such axis $s$. We can therefore start immediately on the outgoing
flow-out with the larger proper alphabet retaining all positive
parities on $s$ and imposing no other restriction. There are only
finitely many choices. Lemma~\ref{lem:mode-projection} applies also
to this alphabet, since its proof uses only avoidance.

In the deficient projection case this initial flow-out is the full
inverse image of a hypersurface of the smaller system obtained by
making $s$ periodic. Its singular contacts themselves must be retained.
Indeed the spatial conormal annihilates the common shift on $s$.
At a tangency this means that the contact normal annihilates the
shift on an open patch of the position stratum. At a double contact,
fixing the contact position and varying the outgoing velocity makes
the orthogonal combination of the two independent normals range over
an open set of lines in their plane. Thus both normals annihilate
the shift throughout the position patch. In either case the constant
shift field is tangent to the position stratum. Its short translation
segments must stay on each cylinder. The squared distance to the
axis along such a segment has quadratic coefficient $\|R_i W_s\|^2$
for the common unit shift $W_s$, forcing $R_i W_s=0$ for each contact.

Thus the reduced initial singularity is genuine and simple: taking
the orthogonal quotient removes only a common generator, preserving
the contact ranks and the tangency condition. In a local chart the
flow-out is its product with the free parameters, up to a smooth
positive time rescaling. The smaller Ansatz and $\mathrm{(T)}$
give arbitrarily late visits to the base position patch $D$ in
\S\ref{subsec:reduced-dynamics} almost everywhere on this hypersurface.
At such times the target contains a translation interval of fixed
positive length. With internal speed fixed after undoing normalization,
the free drift on $s$ enters the translation coordinate as $tb$ plus
an offset independent of $b$. The same interval differentiation
argument as for the doubled torus excludes avoidance.

Finally suppose the exact mode is antipodal. With the two orthogonal
velocity spaces denoted by $L_+,L_-$, each factor has regular hits.
On taking at least one in each, the neutral space at onset is
$\R P_{L_+}V+\R P_{L_-}V$, because a single dispersing hit suffices.
If a previous mixed parity occurred, consider the last one. Both
individual flow lines transport back unchanged as lines of the
respective current velocities through intervening retained hits.
At the mixed hit the two relative projections have nonempty disjoint
coordinate supports, and both are nonzero off proper velocity
subspaces, excluded as above. They cannot both be parallel to the
total relative velocity. The full neutral dimension would therefore
be one. Thus we may again start on the initial flow-out.

In the inverse image case the initial spatial conormal is now in one
factor $L_+$ or $L_-$. The same constant-translation argument with
the entire orthogonal complement shows every singular contact belongs
to that factor. Consequently this is a genuine simple singular
flow-out there. The smaller Ansatz and $\mathrm{(T)}$ give arbitrarily
late visits to the first member of a product of position patches in
the mixed-parity forbidden region. The other factor has free initial
data. For almost every such choice apart from its speed multiplier,
it visits the second patch with positive time frequency by ergodicity.
Integrating over that multiplier along the first factor's visiting
times, exactly as in Lemma~\ref{lem:disconnected-tail}, proves nullity.
The finite local covering does not affect any of these null statements.
\end{proof}

\subsection{Passage to the singular section}

\begin{theorem}[Forward sufficiency]\label{thm:box-ansatz}
Assume (H) and $\mathrm{IH}(N,k)$, with $(N,k)\ne(2,0)$.
Then $\nu_1$-almost every simple outgoing singular state has a
regular and sufficient forward orbit. The backward assertion
follows by time reversal.
\end{theorem}
\begin{proof}
Use countably many smooth charts of the simple outgoing section,
each with a short positive interval of collision-free times.
The map $(z,t)\mapsto\widetilde S^t z$ onto the corresponding
hypersurface has rank $2d-2$ by Proposition~\ref{prop:sing-normal}.
The section measure times Lebesgue measure is locally equivalent
to the induced surface measure. Thus a positive-measure section
exception persists in a flow-out chart. Finite future cuts on a
regular branch have the opposite conormal sign by
Lemma~\ref{lem:Q-mono}(1) and Proposition~\ref{prop:sing-normal}.
Their intersections with this chart are surface-null, as are the
strata of ambient codimension at least two. A countable cover by
finite words removes all subsequent singularities up to a null set.

By Lemmas~\ref{lem:mode-projection} and~\ref{lem:disconnected-tail}
and Lemma~\ref{lem:connected-tail}, we need only treat rich regular orbits.
Each contains a finite rich block as in
Corollary~\ref{cor:rich-suff}. On a regular chart for the whole prefix
through this block the minimum neutral dimension is one, since adding
hits cannot undo sufficiency. If forward non-sufficiency has positive
surface measure, one such chart has a positive-measure subset where
the neutral equations fail to have maximal rank. Their maximal minors
are analytic. Restricting them to the connected analytic flow-out
patch gives identical vanishing there. This contradicts Proposition~\ref{prop:multi-bounce}.
\end{proof}

\section{Closed-Wall BFK Localization and Completion of the Main Theorem}
\label{sec:mainlemma}

\subsection{Contraction and transversality}
We distinguish contraction along some direction, as in
Theorem~\ref{thm:box-appII}, from contraction per unit displacement
across a hypersurface. This distinction motivates the argument below
in place of directly importing the construction in
\cite[eqs.~(3.8)--(3.9) and Corollary~3.20]{Sim2009}.

\begin{lemma}[Exact Duality Formula for Stable Contraction Transverse to $J$]
\label{lem:duality-ht}
Let $J$ be a smooth locally flow-invariant hypersurface in the
interior. At hits take the indicated one-sided differentials.
At a regular forward orbit take the nonnegative curvature magnitude $B$ as the increasing limit of backward flat terminal slopes (bounded by the reciprocal initial free time). Let $x_0 \in J$ have non-singular forward orbit $\widetilde{S}^{(0,\infty)} x_0$, unit normal $n_0 = (z_0, w_0)$ with $Q(n_0) \le -c_1 < 0$, and evolved normal $n_t = (z_t, w_t) = (D_{x_t}\widetilde{S}^{-t})^*(n_0)$ (\cite[(2.1)]{ChSim2006}). Define $h_t := z_t - B(x_t) w_t \in v(x_t)^\perp$, where $B(x_t) \ge 0$ is the curvature operator of $E^s(x_t) = \{(\delta q, -B(x_t)\delta q)\}$. Then:
\begin{enumerate}[label=(\arabic*)]
  \item Between collisions $\dot{h}_t = B(x_t) h_t$, and at collisions $h_{t_k}^+ = g_k h_{t_k}^-$. Hence $\|h_t\|$ is monotonically non-decreasing in $t \ge 0$, with $\|h_0\| \ge c_1 > 0$.
  \item With $\Psi_t : v(x_0)^\perp \to v(x_t)^\perp$ the $\delta q$-component of $D\widetilde{S}^t|_{E^s(x_0)}$, we have $\Psi_t^* h_t \equiv h_0$, and for every $t \ge 0$,
  \[
    \inf_{\xi \in E^s(x_0) \setminus T_{x_0} J} \frac{\|D\widetilde{S}^t(\xi)\|_q}{|\langle n_0, \xi \rangle|} = \frac{1}{\|h_t\|}.
  \]
  \item Consequently, $\lim_{t \to \infty} \|h_t(x_0)\| = \infty \iff E^{ss}(x_0) \not\subset T_{x_0} J$, where $E^{ss}(x_0) := \{\xi \in E^s(x_0) : \lim_{t \to \infty} \|D\widetilde{S}^t(\xi)\|_q = 0\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Between collisions, $\dot{z}_t = 0$, $\dot{w}_t = -z_t$, and $\dot{B}_t = B_t^2$ give $\dot{h}_t = -\dot{B}_t w_t - B_t \dot{w}_t = B_t(z_t - B_t w_t) = B_t h_t$. At a collision, $w^+ = R w^-$, $z^+ = R z^- - 2\cos\varphi\, V_1^* K V_1 R w^-$, and $B^- = R B^+ R + 2\cos\varphi\, R V_1^* K V_1 R$ give $R h^- = h^+$. Finally $-\langle h_0, w_0 \rangle = -Q(n_0) + \langle B_0 w_0, w_0 \rangle \ge c_1 \implies \|h_0\| \ge c_1$.
(2)~For $\xi_0 = (\delta q_0, -B_0\delta q_0) \in E^s(x_0)$, $\langle \xi_0, n_0 \rangle = \langle (\delta q_t, -B_t \delta q_t), (z_t, w_t) \rangle = \langle \Psi_t \delta q_0, h_t \rangle$; Cauchy--Schwarz gives the exact infimum $1/\|h_t\|$, attained at $\delta q_t = h_t/\|h_t\|$.
(3)~Since $M_t := \Psi_t^*\Psi_t \searrow M_\infty \ge 0$ with $\ker M_\infty = E^{ss}_q(x_0)$, $\lim_{t \to \infty} \|h_t\| = \infty \iff \ker M_\infty \not\subset h_0^\perp \iff E^{ss}(x_0) \not\subset T_{x_0} J$.
\end{proof}

\begin{example}[A contraction in a tangent direction]\label{ex:product-ce}
Take the product of a planar dispersing Sinai billiard and a free
particle on a two-torus, at fixed separate positive speeds. Take
a regular hyperbolic trajectory of the first factor with a contracting
stable vector. In local coordinates $(q,v)$ of the free factor let
$J$ be the product with the hypersurface
$q_1v_2-q_2v_1=0$, restricted to a small patch with $q\cdot v>0$.
It is locally flow-invariant. Its unit conormal in that factor is
$(v_2,-v_1,-q_2,q_1)/\sqrt{\|v\|^2+\|q\|^2}$, since the velocity
entry is perpendicular to $v$ on $J$. Its $Q$ equals
$-q\cdot v/(\|v\|^2+\|q\|^2)$ and is bounded away from zero on a
smaller compact patch. On the product of the contracting graph
in the first factor and the flat parallel graph in the second,
all vectors with spatial norm tending to zero have zero free
component and are tangent to $J$. This example separates the two
linear requirements. It has a free factor and does not test the
full hypotheses of the hard-ball ergodicity theorem.
\end{example}

\subsection{Localization at a singularity}
\begin{theorem}[Exclusion of a separating wall]\label{thm:closed-wall}
Write $\widetilde M^\#$ for the points having infinitely many non-tangential collisions in both time directions on the branches considered. Assume the uniform collision bound of Proposition~\ref{prop:isometry-bfk},
almost sure sufficiency, the two-sided Chernov--Sinai Ansatz and
local ergodicity at sufficient points with at most one simple
singularity in $\widetilde M^\#$. There is no smooth locally
flow-invariant hypersurface patch $J$ in the interior with unit
conormal $n=(z,w)$ satisfying $Q(n)\le-c_1<0$ and with different
open ergodic components on its two sides.
\end{theorem}

\begin{proof}
We use a layer near $J$ as in \cite[\S3]{Sim2009}. We sample returns
at a fixed time step, and locate the layer points near a bounded-time
singularity set \emph{before} their first sampled return.
All position distances are in the ambient flat torus in the mass
metric and phase distances are in the product with the velocity
sphere. We use ordinary charts with velocities kept separate at
the boundary for compactness.

\paragraph{Step 1. The closed set.}
Take maximal open representatives of the positive-measure ergodic
components by taking unions of all open sets belonging to them modulo
zero. These are countably many disjoint open sets with full-measure
union by local ergodicity, almost sure sufficiency and almost sure
regularity. Write $F$ for their closed complement, including boundary
states. In a small two-sided chart $U$ we have $F\cap U=J$. If a
regular segment from $x\in J$ ends in the interior, its endpoint is in
$F$: the inverse of a regular local time map cannot take a neighborhood
in one component to a neighborhood meeting both sides. Fix a signed
distance $d_J$ in a tubular chart, positive on one side. Shrink the
chart with compact closure in the original one and at position distance
at least $r_0>0$ from the billiard boundary. Use the original wall for
distance near the new chart.

\paragraph{Step 2. Short transverse curves and long returns.}
For a regular orbit write $-B^{(T)}(x_t)$ for the slope at time $t$
of the backward image of a flat orthogonal front at time $T>t$.
Here $x_t=\widetilde S^t x$ and the superscript is an absolute
terminal time. The operators $B^{(T)}\ge0$ increase in Loewner order
with $T$, by the order-preserving backward operations
$B\mapsto B(I+sB)^{-1}$ and $B\mapsto R(B+\Theta)R$.
At an endpoint collision use one-sided values, the earlier terminal
value for a lower bound. Choose
$0<\eps_1<\min(\eps_0/32,r_0/8)$, with freedom to decrease it later.
On segments regular through $T+\eps_1$ set
\[
 \overline B^{(T)}(x_t)=\int_0^{\eps_1}\varphi(s)B^{(T+s)}(x_t)\,ds,
 \qquad 0\le\varphi\in C_c^\infty(0,\eps_1),\quad\int\varphi=1 .
\]
At fixed regular observation times this is smooth locally. Split at
the finitely many smooth collision times. The terminal operator
between consecutive collisions is constant as a function of the
terminal time, and the integrated weights are smooth even at entry
and exit from the averaging interval. All the initial slopes at time
$t$ are bounded by the reciprocal of the next free length, truncated
at the terminal horizon. Propagating $-\overline B^{(T)}$ forward
keeps it between the two endpoint slopes through time $T$, by the
forward Riccati comparison $A\mapsto A(I-sA)^{-1}$ for slope $-A$
and $A\mapsto RAR-\Theta$. The larger terminal horizon prevents
blow-up. Thus a path tangent to this averaged graph at a fixed
observation time $u$ has nonincreasing spatial differential in forward
time through $T$:
\begin{equation}\label{eq:unsync-q}
 \dist(q_t(x),q_t(y))\le \ell_q(\gamma_u)
 \qquad(u\le t\le T).
\end{equation}
Here $\gamma_u$ joins $x_u$ to $y_u$. On flights
$d\|\delta q\|^2/dt=-2\langle A\delta q,\delta q\rangle\le0$.
At a transverse hit the two fixed-time derivatives are related by
reflection, because the hit-time derivative is
$-\langle n_{\rm hit},\delta q^-\rangle/\langle n_{\rm hit},v^-\rangle$.
At a fixed observation time position is locally Lipschitz on the
parameter interval, with the two smooth extensions agreeing at
impact and obeying the same differential bound there. Integration
gives \eqref{eq:unsync-q} also for unsynchronized hits.

Transport the unit conormal of $J$ without renormalizing. At regular
free times $0<t<T$ put
\[
 \Phi_t^{(T)}
 =\frac{-\langle z_t-B^{(T)}(x_t)w_t,w_t\rangle}{\|w_t\|},
 \qquad C'=\sqrt{1+64/r_0^2},\qquad M_0=32C'.
\]
The denominator is positive by monotonicity of $Q$. There are two
cases, chosen independently of $\eps_1$.

\emph{Case I.} Some regular finite segment from the patch has
$\Phi_{t_*}^{(T_*)}>M_0$ at free times $t_*<T_*$. Shrink once around
that point so both times are uniformly away from collisions and the
segment is regular. Put $u=t_*$. At nearby points of the tube use
the transported differential of $d_J$, restricted to orthogonal
Jacobi vectors at time $u$. Equivalently project its two entries to
$v_u^\perp$ and denote the result by $(Z,W)$. On the wall these
entries agree with $(z_u,w_u)$. After shrinking,
$W\ne0$ and $-\langle Z-B^{(T_*)}W,W\rangle/\|W\|>16C'$.

\emph{Case II.} Otherwise $\Phi_t^{(T)}\le M_0$ everywhere it is
defined on the patch. Put $u=0$ and take $(Z,W)$ by the same
projection at zero. Shrinking the tube gives
$\langle Z,W\rangle/\|W\|\le-c_1/2$.

In either case, for $T$ above the fixed thresholds $T_*$ (if used)
and $u+r_0$, start at $y_u$, $0<d_J(y)<\delta$, and integrate
\[
 \dot\gamma=(\widehat W,-\overline B^{(T)}\widehat W),
 \qquad \widehat W=W/\|W\| ,
\]
pulling back by the regular time-$u$ chart. Stop on reaching $J$ or
leaving the open domain of regularity through $T+\eps_1$. The derivative
of $d_J$ along the pullback is
$\langle Z-\overline B^{(T)}W,\widehat W\rangle$, bounded above by
$-16C'$ or $-c_1/2$, respectively. Thus the spatial length at $u$
is at most $c_4\delta$, where $c_4=1/(16C')$ or $2/c_1$, respectively.
The phase length at zero is at most $C_1\delta$, with $C_1$ independent
of $T,\eps_1$, by the uniform initial free length at $u$ and the fixed
regular pullback. We start over a compact subpatch so exit through
the outer chart is impossible for small $\delta$. The vector field
is locally Lipschitz on its domain, and the bounded speed and finite
length give a unique limiting endpoint. An endpoint on a cut, even
if on $J$, counts as failure. All such cut endpoints have a first
singularity by the indicated horizon by persistence of regular
segments. The following choices are pointwise witnesses only.

For later use, if both endpoints travel freely on a common interval
of length $\Delta$ with positions at distance $\le l$ throughout,
$l$ below one fourth the injectivity radius, then
\begin{equation}\label{eq:ff-tri}
 \|v_1-v_2\|\le 2l/\Delta .
\end{equation}
Indeed the nearest lifts have affine difference on the whole interval.

Let $R$ be a return time of $y$ to the layer over the compact subpatch,
again with $\delta/2<d_J(y_R)<\delta$. Require $R>c_3$ for a large
constant $c_3$ specified below. At $T=R-\eps_1$ the curve must fail.
Otherwise it ends over $x\in J$ regular through $R$. From
\eqref{eq:unsync-q} the positions of $y,x$ stay within $c_4\delta$
on $[u,T]$. Both are free on $[R-r_0/2,R]$, since $y_R$ is at
distance $\ge r_0$ from the boundary and the two positions are close
at $T$. Applying \eqref{eq:ff-tri} on $[R-r_0/2,R-r_0/4]$ and
continuing freely gives phase distance at $R$ at most $4C'c_4\delta$
for small $\delta$ (the spherical distance is at most twice the
chord). In Case I this is less than $\delta/2$, impossible by
Step~1. In Case II, $x_R\in U$ and Step~1 maps a whole neighborhood
of $x$ in $J$ into $J$ under that time map. Thus the transported
conormal is a multiple of a unit conormal there. Since
$d\|w_t\|^2/dt=-2Q(n_t)\ge2c_1$ in flight and $\|w\|$ is unchanged
at hits, for $T'>R$ sufficiently close we obtain
\[
 \Phi_R^{(T')}\ \ge\ -Q(n_R)/\|w_R\|
 \ \ge\ c_1\|n_R\|\ \ge\ c_1\sqrt{2c_1R}>M_0
\]
if $c_3>M_0^2/(2c_1^3)$. This contradicts Case II.

\paragraph{Step 3. A common free interval.}
Take $c_3$ also larger than the thresholds for $T$ by
$(N_0+4)\eps_0+2r_0$. We first work with a point $y$ as above whose
closed $C_1\delta$-ball has regular forward segments through
$c_3+\eps_1$. Start with the failure at $T=R-\eps_1$ and let $t_0$
be the first singular time of its limiting endpoint $p$ at time zero.
Thus $c_3+\eps_1<t_0\le T+\eps_1$. Try the curve with horizon
$t_0-3\eps_1$. If it fails, replace $p,t_0$ by the new endpoint
and time. Each failure decreases the time by at least $2\eps_1$,
so eventually the shorter curve succeeds. We obtain $p=p(y)$,
$t_0\le R$ and a point $x=x(y)\in J$ regular up to at least
$T_{\rm good}=t_0-3\eps_1$. By continuity from the failed path and
\eqref{eq:unsync-q} on both paths, the two positions of $p_t,x_t$
are each within $c_4\delta$ of $q_t(y)$ for $u\le t\le T_{\rm good}$.

Among the flights of $p$ up to its first singularity there is a last
one of length at least $\eps_0$, counting the initial free flight.
Indeed a string of short gaps between regular collisions has fewer
than $N_0$ such collisions, by Proposition~\ref{prop:isometry-bfk},
and $t_0>(N_0+2)\eps_0$. The final singular hit is counted separately.
If $s$ ends that last long flight then $t_0-s\le N_0\eps_0$. Put
\[
 I=[s-7\eps_0/8,s-\eps_0/8]\subset(u,T_{\rm good}).
\]
Inside $I$ the two regular trajectories of $x,y$ each have at most
$N_0-1$ collisions. Divide it into $2N_0$ equal slots with disjoint
interiors. The closed middle half of some slot is free of all
collisions of all three points, including at its endpoints. On this
interval $[a_y,b_y]$ of length $\Delta_0=3\eps_0/(16N_0)$,
\eqref{eq:ff-tri} gives, with $C_0=c_4\sqrt{1+16/\Delta_0^2}$,
\begin{equation}\label{eq:slot-close}
 \max\{\dist(y_t,p_t),\dist(y_t,x_t)\}\le C_0\delta
 \qquad(a_y\le t\le b_y).
\end{equation}
All slot constants are independent of $c_3,\eps_1$.

\paragraph{Step 4. A collar of small volume.}
Let $\tau_+(w')$ denote the first positive hit time, singular or regular.
In interior phase space take the closure in the compact phase
coordinates of all pairs $(w',\tau)$ for which
\[
 \eps_0/8\le\tau_+(w')\le7\eps_0/8,\qquad
 \tau_+(w')\le\tau\le(N_0+2)\eps_0 ,
\]
where $\tau$ is the first positive singular time and there are at most
$N_0$ intermediate regular collisions. Write $\widehat{\cK}$ for this
closure and $\cK$ for its projection onto the state coordinate.
These sets are compact semialgebraic in finitely many charts: the
bounded travel distance permits only finitely many lifted faces and
the straight flights, first-hit inequalities and reflection equations
are semialgebraic, so projection and closure preserve this property
\cite{BCR1998}. Their dimensions are at most $2d-2$.
Indeed on each regular history one starts at an incoming singular
state and runs backwards for a variable time. For a simple singularity
the parameterization has hypersurface rank by
Proposition~\ref{prop:sing-normal} and subsequent regular transport.
The map back to the singular state is a submersion there. Non-simple
strata have smaller dimension, as do the added frontiers of these
finitely many semialgebraic pieces. In particular off a set of zero
$\mathcal H^{2d-2}$ measure the time is unique and the incoming
state satisfies the backward Ansatz. Such points of $\cK$ have
a sufficient regular segment on their trajectory before the
singularity, and have no earlier singularity. They lie in
$\widetilde M^\#$ up to a surface-null set: an infinite free ray
requires a velocity hyperplane, transverse to these positive-$Q$
cuts when tested on the backward orbit; a last regular hit before
a free ray is impossible by recurrence of free flight. For the
outgoing side of the singularity use the simple continuations and
the analogous outgoing free-ray exclusion on the singular section.
Consequently local ergodicity gives
$\mathcal H^{2d-2}(\cK\cap F)=0$.

Here is the tube estimate used with $K=\cK\cap F$. For a compact
semialgebraic set $S$ of dimension at most $n-1$ in a bounded
$n$-dimensional chart, and any compact $K\subset S$, there exist
neighborhoods $W$ of $K$ such that
\begin{equation}\label{eq:cad-collar}
 \limsup_{\delta\downarrow0}\delta^{-1}
 \tilde\mu(W\cap N_{C_0\delta}(S))
 \le C_S\big(\mathcal H^{n-1}(K)+\eps\big)
\end{equation}
for any $\eps>0$, with $C_S$ independent of $K,\eps$.
To see this, decompose into finitely many smooth semialgebraic graphs
with bounded derivative over open subsets of coordinate planes and
lower-dimensional pieces. For each regular stratum of dimension $l$
choose a largest absolute $l$-minor of an orthonormal tangent frame.
The corresponding projection has bounded inverse differential
by the minor ratios. Split into graphs by semialgebraic cell
decomposition of its finite fibers, and repeat on lower-dimensional
strata \cite{BCR1998}. Each graph frontier has smaller dimension.

For a graph over $D\subset\R^l$ with derivative bounded by $B$,
a point within $\rho$ of the graph is within $(1+B)\rho$ vertically
over its own projection if the straight base segment from the nearby
graph point stays in $D$. Otherwise follow the segment to its first
exit: the graph has a limit in its frontier within $(2+B)\rho$ of
the point. This first proves by dimension induction the tube bound
$O(\rho^{n-l})$ for the closure of an $l$-dimensional piece, using
Fubini on vertical fibers. Thus all the frontiers and lower pieces
cost $O(\rho^2)$ here. For each top graph cover the projection of
$K$ by an open set of measure at most $\mathcal H^{n-1}(K)+\eps$.
Take $W$ sufficiently small that every corresponding projection
of $W$ lies in its cover. Vertical integration proves
\eqref{eq:cad-collar} with $\rho=C_0\delta$. A finite system of
relatively compact charts only changes the constant.

By \eqref{eq:slot-close}, $p_t\in\cK$ and $x_t\in F$, so
$y_t\in W\cap N_{2C_0\delta}(\cK)$ throughout the selected interval
for all sufficiently small $\delta$, by compactness. Use the
estimate with $2C_0$ in place of $C_0$ and denote this target by
$V_\delta$.

\paragraph{Step 5. Fixed-step recurrence.}
Fix $0<h<\Delta_0$ and a compact positive-area subpatch $J_0$ of
the original wall in the chosen tube. Almost every point of $J_0$
is forward regular since future singular cuts have positive $Q$
and therefore meet it transversely, apart from lower-dimensional
strata. There is a compact subset $K_1$ of positive surface measure
of such points never returning to $J_0$ at a positive integer
multiple of $h$. Here is a proof. Partition the domain of the
$l$-th sampled return by its time $jh$, $j\ge l$. On each such
piece the area Jacobian of the time map on $J$ is
$\|n_{jh}\|\ge\sqrt{2c_1lh}$ by volume preservation and the
growth calculation in Step~2. The images lie in $J_0$ and are
disjoint by uniqueness of the $l$-th preceding visit along a
regular segment. The area formula bounds the domain by
$\mu_1(J_0)/\sqrt{2c_1lh}$. Thus almost every orbit from $J_0$
has a last sampled visit, including time zero. A null set of
possible last visits would have null inverse image for each
fixed regular time by smooth local invertibility. This proves
the compact-subset assertion by inner regularity.

Take $U^\delta$ to be the positive normal shell of heights
$(\delta/2,\delta)$ over $K_1$. In particular
$\tilde\mu(U^\delta)\ge c\delta$ for small $\delta$, with $c>0$
independent of $c_3,\eps_1$, by tubular coordinates. For any fixed
large $c_3$, compactness of $K_1$ gives regularity through
$c_3+\eps_1$ throughout a neighborhood and excludes all sampled
returns to the shell up to $c_3$ for small $\delta$. Indeed only
finitely many time maps are involved; position remains continuous
even at an intermediate regular collision and a boundary image
cannot approach the interior compact set. Thus the initial ball
condition in Step~3 holds as well.

Use the first positive return index $j(y)$ to this Borel shell
under $\widetilde S^h$, finite almost everywhere by recurrence.
With $R=j(y)h$, Steps~2--4 give some $0<i<j(y)$ with $y_{ih}\in
V_\delta$ since $h<\Delta_0$. The sets
$\widetilde S^{ih}\{y\in U^\delta:j(y)>i\}$, $i\ge0$, are
pairwise disjoint modulo zero by the first-return definition.
Consequently
\[
 c\delta\le\tilde\mu(U^\delta)
 \le\int_{U^\delta}\sum_{0\le i<j(y)}\mathbf1_{V_\delta}(y_{ih})
       \,d\tilde\mu(y)
 \le\tilde\mu(V_\delta).
\]
This contradicts \eqref{eq:cad-collar} with $\eps$ sufficiently
small. No measurability of the individual witness paths or their
chosen slots is required.
\end{proof}

\begin{remark}[A wall of forward non-sufficiency]
\label{rem:closed-wall-general}
In a system satisfying the hypotheses of Theorem~\ref{thm:closed-wall}, suppose a smooth locally flow-invariant $J$ with $Q\le-c_1<0$ is locally the entire complement of the open set of points having a regular sufficient forward segment. This too is impossible. The required change is in the collar estimate. A point immediately before a tangency can have no regular sufficient forward segment, so the old null intersection with $\cK$ cannot be assumed.

Write $F^+$ for the complement, including the boundary for compactness. This set is null here by almost sure sufficiency and recurrence (use countably many regular charts with finite sufficient windows and translate these windows forward upon return). Membership propagates along regular forward segments by inclusion of neutral spaces. This gives Step~1 and all uses of the wall through Step~3.

Retain the time to the impending singularity in Step~4. Namely let $\widehat{\cK}$ be the compact closure of the pairs $(w',\tau)$ there, with $\tau$ the \emph{first} singular time. Off the lower-dimensional skeleton there is just one such time for each $w'$. For sufficiently large integers $L$, put
\[
 \begin{aligned}
 D_L&=\{(w,\tau):\text{no regular sufficient segment through }w\\[-2pt]
    &\hspace{68pt}\text{lies in }(-L,\tau-1/L)\},\\
 K_L&=\proj_w(\widehat{\cK}\cap D_L).
 \end{aligned}
\]
Use the compact time range of Step~4 and include boundary states in $D_L$. These are decreasing compact sets since witnesses with interior endpoints persist. By the backward Ansatz and the submersion of Step~4, almost every regular $w'$ in $\cK$ admits a regular sufficient segment extending from its past to strictly before the impending singularity, possibly using intermediate impacts \emph{after} $w'$. Thus
$\mathcal H^{2d-2}(K_L)\to0$
by continuity from above and finiteness of the surface measure. This argument does not require sufficiency after deleting those intermediate impacts.

Choose the patch, slot constants, $h$, $K_1$ and the lower bound
$c$ of Step~5 first. Choose $\eps>0$ so that $2C_{\cK}\eps<c$ in
\eqref{eq:cad-collar} for the tube with radius $2C_0\delta$.
Fix $L$ with $\mathcal H^{2d-2}(K_L)<\eps$. Apply the estimate
with $S=\cK$, $K=K_L$. Take $3\eps_1<1/L$ as well as the previous
upper bounds, then take $c_3$ above the preceding thresholds and
$L+(N_0+2)\eps_0$. Finally let $\delta\downarrow0$.

At each selected time $t$ put $\tau=t_0-t$. Then $t>L$ and $t+\tau-1/L<T_{\rm good}$. Thus
$(\widetilde S^t x(y),\tau)\in D_L$
since the regular segment of $x(y)\in J$ through $T_{\rm good}$ is non-sufficient, while $(\widetilde S^t p(y),\tau)\in\widehat{\cK}$. By \eqref{eq:slot-close} their first coordinates are within $2C_0\delta$ of one another. Compactness in the space of pairs now places $\widetilde S^t y$ in the fixed neighborhood of $K_L$ for all sufficiently small $\delta$, uniformly in the selected slots (otherwise take a convergent subsequence). The same collar and sojourn estimates give the contradiction.
\end{remark}

\subsection{Completion of the induction}
\begin{theorem}[Induction step]\label{thm:complete-induction}
Assume (H) and $\mathrm{IH}(N,k)$, with $(N,k)\ne(2,0)$.
The unfolded flow is completely hyperbolic, ergodic, $K$ and Bernoulli.
The same conclusions hold for the physical flow.
\end{theorem}
\begin{proof}
\textbf{Open components.}
Work in $\intr\widetilde M$. Outside $\cP_0$ and the slim set of
Theorem~\ref{thm:master-slim} there is a regular rich window on at
least one side. We can use countably many regular charts and windows
with rational ends. In each, failure of sufficiency on the specified
window is a proper analytic rank condition by
Corollary~\ref{cor:rich-suff}. Off the resulting null sets almost every
orbit is sufficient and thus completely hyperbolic by the sufficiency
criterion for semidispersing billiards \cite{SCh1987,BChSzT2002,Sim2002}.
With Theorem~\ref{thm:box-ansatz}, the local ergodicity theorem
\cite{SCh1987,BChSzT2002,Sim2009} gives a neighborhood belonging
modulo zero to a single ergodic component at each sufficient point in
$M_0\cup M_1$, the regular and simple one-singularity classes in
$\widetilde M^\#$, with the required sufficiency on the branches.
In the chamber argument we retain the finite singular flow-outs on
the exceptional list.

Let $C_j$ be the union of all open subsets belonging modulo zero to
the same component of positive measure. A countable base ensures
that each such union still belongs to the component modulo zero.
They are disjoint and countable, and their union has full measure.
Every regular local time map between interior charts preserves the
component labels, and hence the closed relative complement $F$ as
well, by applying the map and its inverse.

\medskip
\noindent\textbf{A chamber cannot split.}
Let $D$ be an open chamber in the velocity sphere cut out by
$\cP_0$. The product $U=\intr\widetilde Q\times D$ is connected
by Lemma~\ref{lem:connectedness}. Suppose it meets two distinct
$C_j$. The relatively closed set $F\cap U$ has empty interior.
Every small connected ball in $U$ centered on it meets at least two
components, by full measure and maximality. In particular no nonempty
relatively open part of $F\cap U$ can be contained in a relatively
closed set of topological codimension at least two, by
\cite[Property~2.14]{Sim2009}.

The exceptional list covering $F\cap U$ consists of the slim envelope
above, regular pieces of finite singular flow-outs and the analytic
rank loci, including their lower-dimensional strata. Use countably
many compact pieces in smooth strata and closed pieces of the slim
envelope. Baire's theorem gives a ball in which the nonempty part
of $F$ lies in one smooth hypersurface. Shrink to a two-sided chart.
Each open half belongs to a single component by connectedness, and
their labels differ by maximality. No point on the middle hypersurface
can be in an open component. Thus the entire middle hypersurface is
exactly the wall $J=F$ locally. Invariance under short flights makes
it locally flow-invariant.

A strict sign of $Q$ at any point of any regular time image of $J$
is impossible. Restrict to a smaller regular chart around that point,
transport both open halves, and bound the normalized quadratic form
away from zero there. For the negative sign use
Theorem~\ref{thm:closed-wall}, and for the positive sign use its
time reverse. In particular $J$ cannot contain an open piece of any
simple singular flow-out, by Proposition~\ref{prop:sing-normal}
and conormal monotonicity going away from the event.

Suppose then that $Q$ is identically zero under all regular transports.
Every free interval forces the spatial conormal to vanish by
Lemma~\ref{lem:Q-mono}(1). Locally its conormal has the form $(0,w)$ with $w\ne0$.
Any regular finite window based at such a point inherits the
zero-kick condition.

The rank locus containing $J$ may be chosen on a regular rich
window by repeating the Baire argument with the singular pieces
discarded. In this chart $J$ lies in the actual rank-deficiency
set of that word. Shrink on a smooth top-dimensional stratum so
that the rank-deficiency set coincides locally with $J$. This
uses the frontier property of analytic stratification and the
fact that a relatively open patch of $J$ has full hypersurface
dimension. Transport $w$ from the observation time to both ends of
this window. At every hit it undergoes just orthogonal reflection,
and the vanishing kick means precisely that its relative projection
is parallel to the relative velocity. Thus $w$ is neutral for the
window. Replacing $v$ by the normalization of $v+s w$ at fixed
position preserves the rank: the first relative ray keeps its
direction, hence the same contact normal, and the change of position
at the old collision time after reflection is a scalar multiple
of the transported $w$. Induction across the word in both directions
gives the same reflection normals and the same relative direction
lines at every hit. More explicitly, using unnormalized speed at an
observation time set to zero, on flight $j$ the perturbed affine extension of the straight
line is $q(t)+st w_j$, with $w_j$ the transported vector on that
flight. At the shifted hit the incoming and outgoing formulas agree
because the changed relative displacement in the collision space
vanishes there and the reflections fix the generator. Normalizing
only rescales time. The linear equations defining the neutral space
are therefore unchanged. This puts $(0,w)$ in $TJ$, contradicting
the conormal $(0,w)$. Thus $U$ lies in a single $C_j$.

\medskip
\noindent\textbf{Crossing a facet.}
Let a relatively open facet have velocity equation $w^\perp$.
The full collection of $L_e$ spans $\cZ$ by Theorem~\ref{thm:onsp},
so choose $e$ with $P_{L_e}w\ne0$. Use the exposed patch of
Lemma~\ref{lem:forbidden-open}. As its normal $n$ varies,
$R_n w=w-2\langle w,n\rangle n$ has constant length and is
nonconstant on every open patch since $\dim L_e\ge2$. Choose
$n$ not parallel to $w$ such that $R_nw$ is not parallel to any
of the finitely many exceptional normals. Then $R_n(w^\perp)$
is contained in none of the exceptional planes. There is a velocity
$v$ in the facet transverse to the contact with $R_nv$ outside
the arrangement: exclude just the finitely many proper sections.
Place the initial point slightly before the hit if incoming,
slightly after it if outgoing, and flow across the hit in the
appropriate direction. A whole neighborhood straddling the facet
maps into one velocity chamber. Thus both adjacent chambers have
the same label. Paths perturbed off intersections of distinct
hyperplanes show that the chamber adjacency graph is connected.
The exceptional planes themselves have zero volume, proving ergodicity.

\medskip
\noindent\textbf{Flow properties and descent.}
We use Sinai's $K$-property implication for ergodic completely
hyperbolic semidispersing billiard flows
\cite{Sin1970,Sin1979,Sim2009} (see also
\cite[Remark~3.4]{Sim2015}). For the Bernoulli conclusion apply
the \emph{flow} theorem \cite[Theorem~2.2]{CH1996}. To check the
section assumptions there, add transparent flat sections subdividing
a lattice fundamental cell into bounded boxes, counting crossings
without reflection. The roof is bounded and smooth on regular
one-step charts. Use a disjoint union of smooth extensions of the finitely many faces
times velocity spheres, cutting the extensions off in compact smooth
charts. Put edges and inactive regions into the closed exceptional
set with zero flux there. The sections are compact up to faces and corners,
with bounded flux densities. Only finitely many lifted obstacles
are encountered in a bounded flight. The one-step forward and
backward maps on the cut sections are piecewise semialgebraic with
a lower-dimensional singular set (edges, tangencies and chart
boundaries) within the active domain. Treat the two directions
separately. Within the active domain, tubes of these boundary strata
have volume $O(\rho)$ by the graph argument in
Theorem~\ref{thm:closed-wall}. The tube of the entire exceptional
set has flux $O(\rho)$ since the inactive region has zero flux.
On the complement of
its $\rho$-tube the suprema of the first and second derivatives are
bounded by a power of $\rho^{-1}$ by semialgebraic growth
\cite{BCR1998}. This gives (1)--(3) of \cite{CH1996}, including
logarithmic integrability by summing on dyadic annuli. The section
exponents transverse to flow are nonzero by complete hyperbolicity:
passing to the section projects along flow with inverse-angle cost
having integrable logarithm by the flux density, hence subexponential
along almost every orbit. The positive integrable return time has
positive mean. This verifies the suspension hypotheses.

Finally Proposition~\ref{prop:isometry-bfk} gives the physical flow
as a measure-preserving factor by a local isometry at regular interior
points off the folds. The derivative cocycles there agree up to
isometries, so the nonzero exponents descend. Ergodicity and $K$
descend to factors. For each fixed nonzero time the physical map
is a factor of a Bernoulli automorphism and is Bernoulli by
\cite{Orn1970}. This is the Bernoulli flow property. Together with
Theorem~\ref{thm:box-ansatz} and Lemma~\ref{lem:Q-mono} for the
unfolded model this completes the induction from $(2,0)$ and
proves Theorem~\ref{thm:main}.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}